\documentclass{amsart}
\usepackage{amsmath,amssymb,mathtools,microtype}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\Mod}{\operatorname{Mod}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\Var}{\operatorname{Var}}
\newcommand{\E}{\mathbb E}
\newcommand{\PP}{\mathbb P}
\newcommand{\Id}{\operatorname{Id}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\SU}{\operatorname{SU}}
\newcommand{\U}{\operatorname{U}}
\newcommand{\SL}{\operatorname{SL}}
\newcommand{\Sp}{\operatorname{Sp}}
\newcommand{\Sym}{\operatorname{Sym}}
\newcommand{\cA}{\mathcal A}
\newcommand{\cK}{\mathcal K}
\newcommand{\symdiff}{\mathbin{\triangle}}
\numberwithin{equation}{section}

\newcommand{\RR}{\mathbb R}
\newcommand{\CC}{\mathbb C}
\newcommand{\spLie}{\mathfrak{sp}}
\DeclareMathOperator{\Ad}{Ad}
\DeclareMathOperator{\Gr}{Gr}

\newcommand{\ZZ}{\mathbb Z}
\newcommand{\TT}{\mathbb T}
\newcommand{\fg}{\mathfrak g}
\newcommand{\fh}{\mathfrak h}
\title[Ergodicity and spectral gaps]{Ergodicity, algebraic hulls and spectral gaps \newline on $\mathrm{SU}_2$ character varieties}
\author{Ilyas Bayramov}
\address[Ilyas Bayramov]{Higher School of Economics, Moscow, Russia}
\author{Nikolay Bogachev}
\address[Nikolay Bogachev]{University of Toronto Scarborough, Toronto, ON, Canada}
\date{September 26, 2026; revised December 23, 2026}
\hypersetup{pdfauthor={Ilyas Bayramov and Nikolay Bogachev},pdftitle={Ergodicity, algebraic hulls and spectral gaps on SU2 character varieties}}
\begin{document}
\begin{abstract}
We prove that the derivative cocycle of the mapping class group action on the irreducible $\SU_2$ character variety of a closed surface of genus $g\ge2$ has full symplectic algebraic hull $\Sp_{6g-6}(\RR)$. We also show that the tangent action and its projectivization are ergodic in the smooth measure class. These results settle two long-standing problems posed by Goldman in 1997. For every normal subgroup not contained in the center, we prove ergodicity on all finite diagonal powers of the symplectic frame bundle and strong ergodicity on the corresponding powers of the character variety. For the full mapping class group we prove a stable spectral gap. In particular, all finite diagonal powers and the countable diagonal power have a common spectral gap. We give an example showing that the spectral gap need not persist upon restriction to a noncentral normal subgroup.
\end{abstract}
\maketitle

\section{Introduction}\label{sec:intro}

Let $\Sigma_g$ be a closed connected oriented surface of genus $g\ge2$, and let $\Gamma_g=\Mod(\Sigma_g)$ be its orientation-preserving mapping class group. Goldman proved that the action of $\Gamma_g$ on the character variety
$$
 X_g=\Hom(\pi_1\Sigma_g,\SU_2)/\SU_2
$$
is ergodic with respect to the symplectic measure \cite{Goldman97}. Thus a measurable function of a character which is independent of the marking of the surface is almost everywhere constant. Does the same hold if we specify, in addition to the character, an infinitesimal deformation of it?

To make this question precise, let $M_g\subset X_g$ be the locus of irreducible characters. It is a connected real-analytic manifold of dimension $2n=6g-6$, endowed with the Goldman symplectic form $\omega$. We normalize the symplectic volume to a probability measure $\mu_g$ and extend it by zero to the reducible locus $R_g=X_g\setminus M_g$. At $x=[\rho]\in M_g$ we have
$$
 T_xM_g\cong H^1(\Sigma_g;(\mathfrak{su}_2)_{\Ad\rho}).
$$
A change of marking acts both on the representation and on this cohomology group. The resulting linear maps between the cohomology groups form the derivative cocycle.

In \cite[Section~1.5]{Goldman97}, Goldman conjectured that this cocycle has full symplectic algebraic hull and asked whether the action on the tangent bundle is ergodic. We give affirmative answers to both questions.

\subsection*{The derivative action}
The algebraic hull is the smallest real algebraic subgroup of $\Sp_{2n}(\RR)$, up to conjugacy, in which the cocycle takes values after a measurable choice of symplectic frames.

\begin{theorem}\label{thm:hull}
The derivative cocycle of $\Gamma_g\curvearrowright(M_g,\mu_g)$ has full symplectic algebraic hull $\Sp_{6g-6}(\mathbb R)$.
\end{theorem}

In particular, there is no invariant measurable proper nonzero subbundle of $TM_g$, no invariant measurable Lagrangian distribution and no invariant measurable almost complex structure.

Let $\lambda_x$ be Lebesgue measure on $T_xM_g$ defined by its symplectic form. The tangent action preserves the infinite measure
$$
 d\widehat\mu_g(x,v)=d\lambda_x(v)\,d\mu_g(x).
$$
On the real projective tangent bundle we use the smooth measure class.

\begin{theorem}\label{thm:tangent}
The derivative action of $\Gamma_g$ on $(TM_g,\widehat\mu_g)$ is ergodic. The induced action on $\PP(TM_g)$ is ergodic in the smooth measure class.
\end{theorem}

The second assertion follows from the first by taking the cone over a measurable set in $\PP(TM_g)$. In contrast, there is no invariant Borel probability measure on $\PP(TM_g)$, even if we allow its projection to $M_g$ to be singular with respect to $\mu_g$ (Proposition~\ref{prop:projective}).

The distinction between the two theorems can already be seen for a single Dehn twist $T_\gamma$. Suppose that $\rho(\gamma)$ is noncentral and put $I_\gamma(x)=\arccos(\tr\rho(\gamma)/2)$. The twist acts by following the periodic Hamiltonian flow $\Phi^\gamma$ of $I_\gamma$ for time $c_\gamma I_\gamma(x)$, where $c_\gamma\ne0$. Differentiating the $k$-th iterate gives
$$
 D_xT_\gamma^k
 =D_x\Phi^\gamma_{k c_\gamma I_\gamma(x)}
   \bigl(\Id+kN_\gamma(x)\bigr),\qquad N_\gamma(x)^2=0,
$$
where the time in the first factor is held fixed and $N_\gamma(x)v=c_\gamma\,dI_\gamma(v)Y_\gamma(x)$, with $Y_\gamma$ the Hamiltonian vector field of $I_\gamma$. Along a sequence of times returning to zero modulo the period, the first factor tends to the identity in local coordinates. The second factor is unbounded whenever $N_\gamma(x)\ne0$ and $|k|\to\infty$.

This growth forces every measurable algebraic reduction to contain the one-parameter group $\Id+tN_\gamma(x)$ almost everywhere. For an arbitrary measurable function on $TM_g$, a return of the base point with an unbounded derivative gives no such invariance. We shall construct piecewise returns with bounded derivatives which approximate nontrivial shears on sets of uniformly positive measure. This is the additional ingredient in Theorem~\ref{thm:tangent}.

\subsection*{Several characters on the same surface}
A change of marking acts on an $m$-tuple of characters by the same mapping class in each coordinate. The derivative of this diagonal action preserves the splitting
$$
 T(M_g^m)=\bigoplus_{i=1}^m\operatorname{pr}_i^*TM_g.
$$
Even when each factor has full hull, one must rule out algebraic relations between the factors. We do this by comparing the Killing form evaluated on the shears of two curves meeting once. Its value has an atomless distribution, whereas an identification of two factors would force their values to agree.

\begin{theorem}\label{thm:hull-product}
For every integer $m\ge1$, the derivative cocycle of the diagonal action on $(M_g^m,\mu_g^{\otimes m})$ has algebraic hull $\Sp_{6g-6}(\mathbb R)^m$, acting block diagonally on the tangent bundle.
\end{theorem}

Write $\omega_i=\operatorname{pr}_i^*\omega$ and let $\Omega_{\mathrm{meas}}^\bullet(M_g^m)$ denote the graded algebra of real measurable differential forms modulo equality almost everywhere.

\begin{corollary}\label{cor:invariant-forms}
The invariant measurable differential forms on $M_g^m$ are precisely the constant-coefficient polynomials in $\omega_1,\ldots,\omega_m$. Thus
$$
 \bigl(\Omega_{\mathrm{meas}}^\bullet(M_g^m)\bigr)^{\Gamma_g}
 \cong
 \mathbb R[t_1,\ldots,t_m]/(t_1^{n+1},\ldots,t_m^{n+1}),
 \qquad t_i\longmapsto\omega_i,
$$
where each $t_i$ has degree two. For $m=1$, every invariant form of degree $2r$ is $c\omega^r$, and every invariant form of odd degree is zero.
\end{corollary}

\begin{corollary}\label{cor:differential-operators}
Every smooth finite-order linear differential operator on scalar functions on $M_g^m$ which commutes with the diagonal $\Gamma_g$-action is a constant multiple of the identity.
\end{corollary}

For $m=1$ these are the closed-surface $\SU_2$ cases of Goldman's conjecture on invariant forms and Andersen's conjecture on commuting differential operators, respectively; see \cite[Section~2.1]{GoldmanSurvey}. Both statements concern the smooth irreducible locus.

\subsection*{Normal subgroups}
Let $P_g\to M_g$ be the bundle of symplectic frames $p:\RR^{2n}\to T_xM_g$. We equip it with the measure given in local trivializations by $\mu_g$ and left Haar measure on $G=\Sp_{2n}(\RR)$. The transition maps act by left translations on the fibers. The action on $P_g$ is given by $p\mapsto D_xh\circ p$. We call a subgroup of $\Gamma_g$ \emph{noncentral} if it is not contained in the center of $\Gamma_g$.

\begin{theorem}\label{thm:frames}
Let $H$ be a noncentral normal subgroup of $\Gamma_g$. For every $m\ge1$, the diagonal action of $H$ on $P_g^m$ is ergodic.
\end{theorem}

In particular, the conclusion holds for $\Gamma_g$ itself. Taking quotients of the frame bundle gives the following generalization of Theorem~\ref{thm:tangent}.

\begin{corollary}\label{cor:quotients}
Let $H$ be as in Theorem~\ref{thm:frames}. For every closed subgroup $L<G^m$, the action of $H$ on $P_g^m/L$ is ergodic in the smooth measure class. In particular, this holds on $(TM_g)^m$ and on $(\PP(TM_g))^m$. The derivative cocycle over $M_g^m$ admits no measurable reduction to a proper closed subgroup of $G^m$.
\end{corollary}

Thus Theorem~\ref{thm:hull-product} and Corollaries~\ref{cor:invariant-forms} and~\ref{cor:differential-operators} also hold for $H$. The base characters in these statements vary independently. Over a single character, two tangent vectors $v,w$ already give a nonconstant invariant $\omega_x(v,w)$.

\begin{theorem}\label{thm:strong}
For every noncentral normal subgroup $H$ of $\Gamma_g$ and every $m\ge1$, the diagonal action of $H$ on $(X_g^m,\mu_g^{\otimes m})$ is strongly ergodic.
\end{theorem}

Explicitly, fix $m$ and put $\nu=\mu_g^{\otimes m}$. If $A_j\subset X_g^m$ are measurable and $\nu(hA_j\symdiff A_j)\to0$ for every $h\in H$, then $\nu(A_j)(1-\nu(A_j))\to0$.

Funar and March\'e \cite[Theorems~1.1 and~1.2]{FM} proved ergodicity of the Johnson kernel on all finite diagonal powers. Bouilly \cite[Theorems~B and~C]{Bouilly} proved ergodicity and weak mixing results for the Torelli group and asked about the subsequent terms of the Johnson filtration. March\'e and Wolff \cite[Theorem~1]{MW} proved that almost every orbit of any noncentral normal subgroup is dense in $X_g$. In Section~\ref{sec:base} we obtain ergodicity on every finite power by comparing two twist orbits. In particular, this gives almost sure density for $\SU_2\times\SU_2$, one of the cases raised in \cite{MW}.

\begin{corollary}\label{cor:johnson}
Theorems~\ref{thm:frames} and~\ref{thm:strong} hold for every term of the Johnson filtration of $\Gamma_g$.
\end{corollary}
\begin{proof}
The kernels of the outer actions on the successive nilpotent quotients of $\pi_1\Sigma_g$ are normal. Each contains a pseudo-Anosov element by \cite[Theorem~1.2]{FLM}, whereas the center of $\Gamma_g$ is finite.
\end{proof}

This answers Question~1 of \cite{Bouilly} for $\SU_2$.

\subsection*{A stable spectral gap}
The action of $\Gamma_g$ on $(X_g,\mu_g)$ induces a unitary representation on $L^2(X_g,\mu_g)$, called the \emph{Koopman representation}, given by
$$
 \kappa_g(h)f(x)=f(h^{-1}x).
$$
We denote by $\pi_g$ its restriction to $L^2_0(X_g,\mu_g)$, the orthogonal complement of the constants. Goldman's ergodicity theorem is equivalent to the absence of nonzero invariant vectors in $\pi_g$. We prove the following stronger result.

\begin{theorem}\label{thm:gap}
For every $g\ge2$, the representation $\pi_g$ has a stable spectral gap. More precisely, for any finite generating set $S$ of $\Gamma_g$ there is $\delta=\delta(g,S)>0$ such that
$$
 \sum_{s\in S}\|(\pi_g\otimes\sigma)(s)\xi-\xi\|^2
 \ge\delta\|\xi\|^2
$$
for every unitary representation $\sigma$ of $\Gamma_g$ and every vector $\xi$ in the tensor product.
\end{theorem}

\begin{corollary}\label{cor:countable}
For each $g\ge2$, all finite diagonal powers of $(X_g,\mu_g)$ and the countable diagonal power $(X_g^{\mathbb N},\mu_g^{\otimes\mathbb N})$ have a common spectral gap for $\Gamma_g$. In particular, the countable power is strongly ergodic.
\end{corollary}

For the action of $\operatorname{Out}(F_r)$ on compact group character varieties of a free group of rank $r>3$, a related spectral gap was conjectured by Fisher \cite[Conjecture~4.1]{Fisher}. Here the defining relation of the surface group enters the proof through its linearization at a reducible representation. We also obtain exponential estimates for random walks and closedness of the space of coboundaries with coefficients in $\pi_g\otimes\sigma$; see Section~\ref{sec:stable}.

\begin{theorem}\label{thm:nogap}
For every $g\ge2$ there is a noncentral normal subgroup $H$ of $\Gamma_g$ whose action on $(X_g,\mu_g)$ has no spectral gap. Its diagonal action on the countable power is not strongly ergodic.
\end{theorem}

The same subgroup acts strongly ergodically on every finite power by Theorem~\ref{thm:strong}. We construct it by requiring the derivative to be trivial at each point of a finite orbit of irreducible characters.

\subsection*{Property \texorpdfstring{$(T)$}{(T)}}
One of our original motivations was to test Kazhdan's property~$(T)$ for $\Gamma_g$ on character varieties. By the theorem of Connes and Weiss \cite{ConnesWeiss}, a countable discrete group has property~$(T)$ if and only if every ergodic probability-measure-preserving action of the group is strongly ergodic. Thus to disprove property~$(T)$ it would suffice to find, in a single ergodic action, a sequence of asymptotically invariant sets whose measures stay bounded away from zero and one.

Theorems~\ref{thm:strong} and~\ref{thm:gap} rule out this approach using the $\SU_2$ character variety, even if one allows countably many independent characters.

The question of property~$(T)$ for mapping class groups already appears as Problem~8 in Ivanov's 1994 list \cite{IvanovProblems}. Since the first version of this paper, Yang \cite[Corollary~D]{Yang} has announced that, for closed surfaces of positive genus, $\Gamma_g$ has property~$(T)$ precisely when $g\ge5$. Andersen \cite[Theorem~1.2]{Andersen} has given a different argument for the failure of property~$(T)$ in genera one through four. In genera $g\ge5$ the announced positive result would imply a spectral gap for every ergodic probability-measure-preserving action of $\Gamma_g$, hence on the diagonal square by Goldman's theorem. This suffices for Theorem~\ref{thm:gap}, as we explain in Section~\ref{sec:stable}. Our argument works for all $g\ge2$ and does not use these results on property~$(T)$.

For comparison, let $N<\Gamma_4$ be the kernel of the linear part of Yang's affine representation. Yang \cite[Theorem~B]{Yang} proved that $N$ has finite index and $b_1(N)\ge162$; Bayramov--Bogachev \cite{BayramovBogachev} proved equality. Since $N$ is finitely generated, it admits an epimorphism onto $\mathbb Z$. Let $\mathbb Z$ act on $\RR/\mathbb Z$ by an irrational rotation through $\alpha$. Via this epimorphism we obtain an action of $N$. Inducing it to $\Gamma_4$ gives an ergodic action on a finite union of circles: the group permutes the circles transitively and the stabilizer of one circle acts ergodically on it. We use normalized Lebesgue measure on each circle and give all circles equal weight.

Choose coset representatives to identify the circles with $\RR/\mathbb Z$. If $q_j$ are positive integers with $q_j\alpha\to0$ modulo one, take on each circle the set
$$
 \{x\in\RR/\mathbb Z:\sin(2\pi q_j x)>0\}.
$$
The union over the circles has measure $1/2$ and is asymptotically invariant, since each fixed mapping class acts between the circles by finitely many rotations through integer multiples of $\alpha$. By Corollary~\ref{cor:countable}, no such sequence exists even on the countable power of the character variety.

\subsection*{Line of argument and organization}
After the preliminaries in Section~\ref{sec:prelim}, we recall the trace functions and twist flows of Goldman and Goldman--Xia in Section~\ref{sec:goldman} \cite{Goldman97,GX}. The cohomological interpretation of the derivative also arises in the work of Forni--Goldman--Lawton--Matheus \cite{FGLM2026}, who study the action of certain Veech groups at special characters. Here the character varies with respect to Goldman measure and the acting group can be any noncentral normal subgroup of the mapping class group.

For the hull calculation in Section~\ref{sec:hull}, we apply the twist formula in rational representations of the symplectic group. Chevalley's theorem allows us to describe a reduction by an equivariant measurable field of lines. Polynomial growth under iteration and finiteness of the base measure force each line to be fixed by the entire shear group. A connected spanning family of Hamiltonian vector fields then gives the full symplectic group. Section~\ref{sec:rootshear} relates the shear to the square-root construction in \cite{BogachevTraceGap}.

For tangent ergodicity, we construct iterated commutators of two handle twists near an irreducible quaternionic representation (Sections~\ref{sec:geometry}--\ref{sec:analytic-commutators}). The commutators tend to the identity on a fixed open set. An explicit Taylor coefficient gives a lower bound for a transverse derivative on sets of uniformly positive measure. Conjugating by suitable powers of a twist amplifies this derivative while the base maps still tend to the identity. The powers depend on the base point, and we choose them so that the resulting maps have multiplicity at most two (Section~\ref{returns:section}). This bound allows us to pass to the limit for merely measurable invariant functions. Their infinitesimal symmetries along the fibers form an equivariant field of subspaces of the symplectic Lie algebra. The returns show that this field is nonzero on a set of positive measure. The full hull and simplicity of the Lie algebra force it to be the whole Lie algebra (Section~\ref{returns:measurablesection}). Theorem~\ref{returns:criterion} gives a criterion for ergodicity on frames.

For a normal subgroup, we need the returns to lie in the subgroup and to act in just one tangent factor in the limit. In Section~\ref{sec:frames} we use a second neighborhood on which the same commutators converge to the identity at a faster rate. Ergodicity on the square allows us to choose a single element of the subgroup with which to form one more commutator.

Finally, an almost-invariant sequence on the diagonal square would give an invariant measure on the projective cotangent bundle unless its mass escaped to the reducible locus (Sections~\ref{sec:analytic} and~\ref{sec:proofs}). For the full group the first possibility is excluded directly in Section~\ref{sec:projective}. To exclude the second, we lift measures to tuples of matrices and study limiting normal directions, first at central and then at noncentral abelian representations (Section~\ref{sec:boundary}). This proof of spectral gap is independent of the construction of returns. In Section~\ref{sec:example} we construct the subgroup in Theorem~\ref{thm:nogap}.

\subsection*{Acknowledgements}
We developed many of the main ideas of this paper during the first author's visit to the second author at the University of Toronto in July~2025. We thank the University of Toronto and the Fields Institute for their hospitality and the stimulating atmosphere they provided.

A preliminary version containing the results on algebraic hulls, tangent ergodicity and strong ergodicity for the full mapping class group was was almost finished in August--September 2026, a few months before the present revision. The proofs combine our own ideas with ideas suggested by large language models. We also used these models in drafting and revising the manuscript.

\section{Preliminaries}\label{sec:prelim}
\subsection{Surfaces and character varieties}\label{prelim:characters}
Throughout, $\Sigma_g$ is a closed connected oriented surface of genus $g\ge2$. Its mapping class group $\Gamma_g=\Mod(\Sigma_g)$ consists of orientation-preserving diffeomorphisms modulo isotopy. A simple closed curve means an essential embedded circle, considered up to isotopy; it is \emph{nonseparating} if its complement is connected. We write $T_\gamma$ for a Dehn twist about $\gamma$, obtained by making one full twist in an annular neighborhood. The choice of twist direction only changes a sign in the flow formulas below. We write $i(\gamma,\delta)$ for the minimum number of transverse intersections among representatives of their isotopy classes. For oriented curves meeting transversely at $p$, the local sign $\epsilon_p$ is $+1$ or $-1$ according as their ordered tangent vectors agree or disagree with the surface orientation.

Choose a basepoint and the usual presentation
$$
\pi=\pi_1(\Sigma_g)=\left\langle a_1,b_1,\ldots,a_g,b_g\ \middle|\ \prod_{j=1}^g[a_j,b_j]=1\right\rangle,
\qquad [a,b]=aba^{-1}b^{-1}.
$$
We use $\SU_2=\{A\in\operatorname{Mat}_{2\times2}(\mathbb C):A^*A=\Id,\ \det A=1\}$ and its complexification $\SL_2(\mathbb C)=\{A:\det A=1\}$. A representation $\rho:\pi\to\SU_2$ is determined by $2g$ matrices satisfying the surface relation. The character variety $X_g=\Hom(\pi,\SU_2)/\SU_2$ is the quotient by simultaneous conjugation; we denote a conjugacy class by $[\rho]$. It is compact. A mapping class acts by precomposition with the inverse of its induced outer automorphism of $\pi$. Inner automorphisms only change $\rho$ by conjugation, so this action is well defined without a chosen basepoint.

A representation is \emph{reducible} if its image preserves a complex line in $\mathbb C^2$, and \emph{irreducible} otherwise. For $\SU_2$, preservation of one line also preserves its orthogonal complement; thus reducibility is equivalent to the image being conjugate into the diagonal maximal torus. Write $R_g$ for the reducible locus and $M_g=X_g\setminus R_g$. The stabilizer of an irreducible representation under conjugation is the center $\{\pm\Id\}$. The locus $M_g$ is a connected real-analytic manifold of dimension $6g-6$; it is the smooth locus used throughout this paper \cite{Goldman97,GX}.

At $x=[\rho]\in M_g$, the tangent space has the standard description
$$
T_xM_g\cong H^1(\Sigma_g;(\mathfrak{su}_2)_{\operatorname{Ad}\rho}).
$$
Here $\mathfrak{su}_2$ is the real Lie algebra of traceless skew-Hermitian matrices, and the subscript $\operatorname{Ad}\rho$ denotes the local system with monodromy $P\mapsto\rho(a)P\rho(a)^{-1}$. Equivalently, this first cohomology is the quotient of the space of maps $u:\pi\to\mathfrak{su}_2$ satisfying
$$
u(ab)=u(a)+\operatorname{Ad}_{\rho(a)}u(b)
$$
by the maps $u(a)=P-\operatorname{Ad}_{\rho(a)}P$. These are respectively the infinitesimal deformations of $\rho$ and the infinitesimal changes by conjugation. This description also identifies the complexification of $T_xM_g$ with the tangent space at $[\rho]$ of the $\SL_2(\mathbb C)$-character variety.

For an affine algebraic variety $Z$ over $\mathbb C$, its coordinate ring $\mathbb C[Z]$ is the ring of regular functions. Zariski-closed sets are common zero sets of polynomial equations, and a subset is Zariski dense if it is contained in no proper such closed set. The complex character variety is the affine quotient
$$
\Hom(\pi,\SL_2(\mathbb C))\mathbin{/\!/}\SL_2(\mathbb C),
$$
whose coordinate ring is the ring of conjugation-invariant regular functions on the representation variety. The group $\SL_2(\mathbb C)$ is reductive: it has no nontrivial connected normal unipotent algebraic subgroup. We use the characteristic-zero consequence that taking invariants is exact; in particular, invariant coordinate functions restrict surjectively to an invariant closed subvariety. This is the algebraic input in Lemma~\ref{lem:traces}; see \cite{Milne,GX}.

\subsection{The Goldman form and trace functions}\label{prelim:symplectic}
Let $B_0(P,Q)=-\tfrac12\tr(PQ)$ be the invariant inner product on $\mathfrak{su}_2$. We use the invariant bilinear form $B=c_0B_0$, where $c_0\ne0$ is fixed once and for all by the normalization \eqref{eq:geom-poisson}. Goldman's symplectic form is
$$
\omega_x(u,v)=\left\langle B(u\smile v),[\Sigma_g]\right\rangle,
\qquad u,v\in H^1(\Sigma_g;(\mathfrak{su}_2)_{\operatorname{Ad}\rho}),
$$
where $[\Sigma_g]$ is the oriented fundamental class. A nonzero constant rescaling changes neither the symplectic structure group nor the normalized volume measure. The form is closed and nondegenerate, and the mapping class group preserves it. Put $n=3g-3$. Its Liouville measure is the volume measure defined by $\omega^n/n!$, with the symplectic orientation. This measure has finite positive mass on $M_g$; its normalization is $\mu_g$. We extend $\mu_g$ to $X_g$ by assigning zero mass to $R_g$. On $M_g$ it has a strictly positive smooth density, so a statement holding outside a real-analytic set of positive codimension holds almost everywhere \cite{Goldman97,GX}.

For a smooth real function $f$ on a symplectic manifold, our Hamiltonian convention is
$$
\omega(X_f,\cdot)=df,
\qquad
\{f,h\}=\omega(X_f,X_h).
$$
The vector field $X_f$ is called the \emph{Hamiltonian vector field} of $f$, and its flow preserves both $f$ and the symplectic form. The displayed convention gives $X_h(f)=\{f,h\}$. Nondegeneracy identifies tangent and cotangent spaces by $v\mapsto\omega(v,\cdot)$; in particular, a family of differentials spans the cotangent space exactly when its Hamiltonian vectors span the tangent space.

For a simple closed curve $\gamma$, its \emph{holonomy} is the matrix $\rho(\gamma)$, defined up to conjugacy and inversion. Its trace is independent of these choices. We write
$$
\begin{gathered}
f_\gamma([\rho])=\tr\rho(\gamma),
\qquad U_\gamma=\{x\in M_g:|f_\gamma(x)|<2\},\\
I_\gamma=\arccos(f_\gamma/2):U_\gamma\longrightarrow(0,\pi).
\end{gathered}
$$
The trace is real analytic on $M_g$ and takes values in $[-2,2]$. The eigenvalues of the holonomy are $e^{\pm iI_\gamma}$. The angle is real analytic on $U_\gamma$, which excludes the central holonomies $\pm\Id$; at those endpoint levels we use the trace itself. We set $Y_\gamma=X_{I_\gamma}$ on $U_\gamma$ and denote its Hamiltonian flow by $\Phi_t^\gamma$. Its periodicity and its relation to $T_\gamma$ are proved in Lemma~\ref{lem:twist}.

\subsection{Tangent, cotangent, and projective actions}\label{prelim:bundles}
If a group acts on a smooth manifold $M$ by diffeomorphisms, its tangent action is $(x,v)\mapsto(hx,D_xh(v))$. The cotangent action is
$$
(x,\xi)\longmapsto\bigl(hx,(D_xh)^{-\mathsf T}\xi\bigr),
\qquad
(D_xh)^{-\mathsf T}\xi=\xi\circ(D_xh)^{-1}.
$$
For a symplectic action the identification $v\mapsto\omega(v,\cdot)$ intertwines these two actions. On $M_g^m$, the tangent bundle has the natural splitting $\bigoplus_{i=1}^m\operatorname{pr}_i^*TM_g$, where $\operatorname{pr}_i$ is the projection onto the $i$th factor; the diagonal action preserves this splitting and every form $\omega_i=\operatorname{pr}_i^*\omega$.

All projectivizations in this paper are real. If $E\to M$ is a real vector bundle, $\PP(E)$ is the bundle of one-dimensional real subspaces of its fibers: $[v]=[av]$ for every nonzero real $a$. A linear action on $E$ induces one on $\PP(E)$. An auxiliary Riemannian metric identifies the quotient $(T^*M\setminus0)/\mathbb R_{>0}$ by \emph{positive} rescaling with the unit cosphere bundle $S^*M$. This is a double cover of $\PP(T^*M)$, with antipodal fibers. The action on $S^*M$ is obtained by normalizing the cotangent image to length one. The quotient by positive rescaling is intrinsic, although its unit-covector realization depends on the metric.

A measurable subbundle of $TM$ means a measurable assignment of a subspace $E_x\subset T_xM$ of fixed dimension, defined almost everywhere; invariance means $D_xh(E_x)=E_{hx}$ almost everywhere. A \emph{Lagrangian distribution} is such an assignment with $\dim E_x=\tfrac12\dim M$ and $\omega_x|_{E_x}=0$. By a measurable almost complex structure on $TM$ we mean a measurable field of real endomorphisms $J_x$ with $J_x^2=-\Id$; no integrability condition is imposed. Its invariance means $D_xh\circ J_x=J_{hx}\circ D_xh$. These are examples of measurable geometric structures to which the algebraic-hull argument applies.

On a symplectic manifold $(M,\omega)$ of dimension $2n$, let $\lambda_p$ be the translation-invariant measure on $T_pM$ defined by $\omega_p^n/n!$, with its symplectic orientation. If $\mu$ is normalized symplectic volume, the natural tangent measure is
$$
 \int_{TM}F\,d\widehat\mu
 =\int_M\int_{T_pM}F(p,v)\,d\lambda_p(v)\,d\mu(p)
$$
for nonnegative measurable $F$. A symplectomorphism preserves $\mu$ and sends $\lambda_p$ to $\lambda_{hp}$, so its tangent lift preserves $\widehat\mu$. On $M_g$ this is the measure $\widehat\mu_g$ of Theorem~\ref{thm:tangent}. It has infinite mass; ergodicity means that every invariant measurable set is null or conull. On compact coordinate patches and bounded fiber sets it has a positive smooth density bounded above and below.

An auxiliary Riemannian metric defines a smooth measure class on $\PP(TM)$. Different choices give the same null sets, and the derivative action preserves this class. Ergodicity in this class again means that every invariant measurable set is null or conull; no invariant probability measure in the class is assumed.

\subsection{Ergodic properties and product actions}\label{sec:ergodic-properties}
Let $H$ be a countable group acting by measure-preserving transformations on a standard probability space $(Y,\mu)$. Invariance is understood modulo null sets.

\begin{definition}\label{def:ergodicity}
The action is \emph{ergodic} if every invariant measurable set has measure zero or one. A sequence of measurable sets $A_j\subset Y$ is \emph{asymptotically invariant} if
$$
 \mu(hA_j\symdiff A_j)\longrightarrow0\qquad\text{for every }h\in H.
$$
The action is \emph{strongly ergodic} if every such sequence satisfies $\mu(A_j)(1-\mu(A_j))\to0$.
\end{definition}

If $H$ is finitely generated, it suffices to test asymptotic invariance on a finite generating set $S$, by the triangle inequality. We say that the action has a \emph{spectral gap} if for some finite subset $S\subset H$ there exists $\delta>0$ such that
\begin{equation}\label{eq:spectral-gap}
\sum_{s\in S}\|\kappa(s)f-f\|_2^2\ge\delta\|f\|_2^2
\qquad(f\in L^2_0(Y,\mu)),
\end{equation}
where $\kappa(h)f=f\circ h^{-1}$. A spectral gap implies strong ergodicity: for $f=\mathbf 1_A-\mu(A)$ the left hand side is $\sum_{s\in S}\mu(sA\symdiff A)$ and $\|f\|_2^2=\mu(A)(1-\mu(A))$. The converse fails in general \cite{Schmidt}.

For a finitely generated group, a gap for some finite set gives one for every finite generating set, by writing each element as a word and applying the triangle inequality. The same definition applies to a unitary representation in place of $\kappa|_{L^2_0}$.  Following Popa \cite{Popa}, we say that a unitary representation $\pi$ has a \emph{stable spectral gap} if $\pi\otimes\overline{\pi}$ has a spectral gap. We recall the equivalent formulation of Theorem~\ref{thm:gap} in Section~\ref{sec:stable}.

The diagonal action on $Y^m$ is given by $h(x_1,\ldots,x_m)=(hx_1,\ldots,hx_m)$. Ergodicity of the diagonal square is equivalent to \emph{weak mixing}, hence to ergodicity of all finite diagonal powers. In our setting the diagonal action corresponds to a single change of marking of the surface for all $m$ characters.

Even ergodicity of all these powers does not imply strong ergodicity on $Y$. For example, all finite diagonal powers of the shift $T$ on $\{-1,1\}^{\mathbb Z}$ with fair product measure are Bernoulli shifts, hence mixing \cite[Exercise~3]{TaoMixing}. On the other hand, the sets $A_j=\{x:\sum_{k=0}^{2j}x_k>0\}$ have measure $1/2$, and
$$
 \mu(TA_j\symdiff A_j)=\frac{\binom{2j}{j}}{2^{2j+1}}\longrightarrow0,
$$
since the two majorities differ precisely when the $2j$ common signs sum to zero and the two remaining signs differ. Conversely, a transitive action on a finite set with more than one point is strongly ergodic, but the diagonal in the square is a nontrivial invariant set.

\subsection{Symplectic linear algebra}\label{prelim:symplectic-algebra}
Let $(V,\omega)$ be a real symplectic vector space of dimension $2n$. Its symplectic group and symplectic Lie algebra are
$$
\begin{aligned}
\Sp(V,\omega)&=\{A\in\operatorname{GL}(V):\omega(Au,Av)=\omega(u,v)\},\\
\mathfrak{sp}(V,\omega)&=\{N\in\operatorname{End}(V):\omega(Nu,v)+\omega(u,Nv)=0\}.
\end{aligned}
$$
The Lie bracket is $[A,B]=AB-BA$. A symplectic basis identifies these objects with $\Sp_{2n}(\mathbb R)$ and $\mathfrak{sp}_{2n}(\mathbb R)$. The identification $V\cong V^*$ given by $\omega$ also identifies $\mathfrak{sp}(V)$ with $\Sym^2V$.

An endomorphism $N$ is \emph{nilpotent} if $N^k=0$ for some $k$, and an invertible endomorphism $U$ is \emph{unipotent} if $U-\Id$ is nilpotent. The exponential of a nilpotent endomorphism is a finite sum. In particular, for $v\in V$, put
$$
Q_v(w)=\omega(v,w)v.
$$
Then $Q_v\in\mathfrak{sp}(V)$, $Q_v^2=0$, and $\exp(tQ_v)=\Id+tQ_v$. If $v\ne0$, these maps form the one-parameter group of \emph{symplectic transvections} in the direction $v$: they fix the hyperplane $v^{\perp_\omega}=\{w:\omega(v,w)=0\}$ pointwise and differ from the identity by a map of rank one when $t\ne0$.

For a finite-dimensional Lie algebra $\mathfrak g$, its \emph{Killing form} is $B_{\mathfrak g}(A,C)=\tr(\operatorname{ad}A\circ\operatorname{ad}C)$, where $\operatorname{ad}A(Z)=[A,Z]$. Every Lie algebra isomorphism preserves this form. For $\mathfrak g=\mathfrak{sp}_{2n}(\mathbb R)$, one has $B_{\mathfrak g}(A,C)=2(n+1)\tr(AC)$. This form is distinct from the invariant inner product on $\mathfrak{su}_2$ used to define $\omega$.

A Lie algebra is \emph{simple} if it is nonabelian and has no nonzero proper ideals. Its \emph{solvable radical} is its largest solvable ideal; solvability means that repeated passage to the commutator algebra eventually gives zero. A finite-dimensional real Lie algebra is \emph{semisimple} if its radical is zero, in which case it is a direct sum of simple ideals. A subalgebra $\mathfrak h\subset\mathfrak g_1\oplus\cdots\oplus\mathfrak g_m$ is \emph{subdirect} if every coordinate projection is surjective. The product argument in Section~\ref{sec:hull} uses this notion with the simple real Lie algebras $\mathfrak g_i=\mathfrak{sp}(T_{x_i}M_g)$.

\subsection{Frames, cocycles, and algebraic reductions}\label{prelim:hulls}
For a symplectic manifold $(M,\omega)$ of dimension $2n$, a \emph{symplectic frame} at $x$ is a symplectic linear isomorphism $p:\mathbb R^{2n}\to T_xM$. The set $P\to M$ of such frames is a principal $G$-bundle, where $G=\Sp_{2n}(\mathbb R)$ acts on the right by $p\cdot r=p\circ r$. Thus the right $G$-action is free and transitive on each fiber. A symplectic diffeomorphism $h$ acts on frames by $p\mapsto D_xh\circ p$.

Choose a measurable frame $p_x$ almost everywhere. In these frames the derivative action of a countable group $\Gamma$ is represented by
$$
\alpha(h,x)=p_{hx}^{-1}D_xh\,p_x\in G,
\qquad
\alpha(hk,x)=\alpha(h,kx)\alpha(k,x).
$$
A measurable map satisfying the latter identity is a \emph{cocycle}. Replacing $p_x$ by $p_xb(x)$, for a measurable $b:M\to G$, replaces it by the cohomologous cocycle
$$
\alpha'(h,x)=b(hx)^{-1}\alpha(h,x)b(x).
$$
The identities are understood for every group element and almost every base point; countability permits a common invariant set of full measure.

A \emph{real algebraic subgroup} $H\subset G$ is a subgroup defined by polynomial equations in matrix entries. A \emph{measurable reduction} of the cocycle to $H$ is a measurable choice of frames for which $\alpha(h,x)\in H$ almost everywhere. Equivalently, it is an invariant measurable section of $P/H\to M$, or an invariant measurable principal $H$-subbundle of $P$. In such a frame its fiberwise realization is $H(x)=p_xHp_x^{-1}\subset\Sp(T_xM)$. For an ergodic action, a minimal real algebraic subgroup admitting a reduction exists and is unique up to conjugacy in $G$; it is the \emph{algebraic hull} \cite{Zimmer1984}. Full hull means that no proper real algebraic subgroup admits such a reduction.

A finite-dimensional \emph{rational representation} of $G$ is a homomorphism $R:G\to\operatorname{GL}(W)$ which is a regular algebraic map. The associated vector bundle is
$$
E=P\times_G W,
\qquad (p r,w)\sim(p,R(r)w).
$$
An action on $P$ induces one on $E$. A measurable section $s$ is \emph{equivariant}, or invariant under this bundle action, if $s(hx)=h\cdot s(x)$ almost everywhere. The same definition applies to a line field $\ell(x)\subset E_x$, viewed as a section of $\PP(E)$. We write $dR$ for the derivative representation of the Lie algebra.

Chevalley's theorem says that every real algebraic subgroup $H\subset G$ is the stabilizer of a line $\ell_0\subset W$ in some finite-dimensional rational representation \cite[Theorem~4.27]{Milne}. An invariant $H$-reduction therefore gives an equivariant line field in $E$, with values in the fiberwise orbit $G\cdot\ell_0\cong G/H$. Conversely, such a line field gives the reduction. The requirement that the lines lie in this particular orbit is part of the correspondence; no transitivity on all of $\PP(W)$ is assumed.

For $M=M_g^m$, we use the product of the symplectic frame bundles of the factors. Its structure group is $G^m$, rather than $\Sp_{2nm}(\mathbb R)$, because the frames respect the canonical tangent splitting. All the preceding definitions apply to this product bundle. Tensor powers, their duals, and their symmetric and exterior powers give examples of rational associated bundles. In particular, a measurable differential $k$-form is a measurable section of $\Lambda^kT^*M$, modulo equality almost everywhere; we write $\Omega^k_{\mathrm{meas}}(M)$ for this space. A measurable symmetric contravariant tensor of degree $r$ is a measurable section of $\Sym^rTM$. The group actions on these bundles are induced by the derivative on vectors and the inverse transpose on covectors. For differential forms, invariance is equivalently the usual condition $h^*s=s$.

\subsection{Tensor fields and analytic terminology}\label{prelim:analysis}
A smooth scalar differential operator of order at most $r$ has the local form $D=\sum_{|\beta|\le r}a_\beta(x)\partial_x^\beta$, where $\beta=(\beta_1,\ldots,\beta_d)$ is a multi-index, $|\beta|=\sum\beta_i$, and the coefficients are smooth. Its \emph{principal symbol} is the homogeneous polynomial $\sigma_r(D)(x,\xi)=\sum_{|\beta|=r}a_\beta(x)\xi^\beta$ on cotangent fibers; we omit the conventional factor $i^r$. Intrinsically it is a section of $\Sym^rTM$, complexified for complex coefficients. Conjugation by a diffeomorphism transports this tensor by the derivative. Thus an operator commuting with a group action has an invariant principal symbol.

We use $C_c^\infty(M)$ for compactly supported smooth functions and $C_0(M)$ for continuous functions vanishing at infinity. Weak convergence $u_j\rightharpoonup0$ in $L^2(M,\mu)$ means $\langle u_j,v\rangle\to0$ for every $v\in L^2$. Convergence in $\sigma(L^\infty,L^1)$ means convergence of integrals against every $L^1$ function. A compact operator sends bounded sets to relatively compact sets; in particular, it sends a bounded weakly null sequence to a sequence converging to zero in norm. We write $\cK$ for the algebra of compact operators. The \emph{essential norm} of an operator $A$ is $\inf_{K\in\cK}\|A+K\|$.

The analytic argument also uses classical pseudodifferential operators of order zero. In a coordinate chart, such an operator is represented, modulo an operator with smooth kernel, by an oscillatory integral
$$
Au(x)=(2\pi)^{-d}\iint e^{i(x-y)\cdot\xi}a(x,\xi)u(y)\,dy\,d\xi.
$$
Here $a$ has an asymptotic expansion $a\sim a_0+a_{-1}+\cdots$, where $a_{-j}(x,t\xi)=t^{-j}a_{-j}(x,\xi)$ for large $|\xi|$ and $t\ge1$; after the first $k$ terms, the remainder and its $\xi$-derivatives have the corresponding order $-k$ decay, locally uniformly in $x$ and its derivatives. The leading term $a_0$ defines the coordinate-independent principal symbol $\sigma_0(A)$ on nonzero cotangent vectors. Its degree-zero homogeneity allows us to regard it as a function on $S^*M$. We use operators whose Schwartz kernels, that is, their distributional integral kernels, have compact support in $M\times M$. Such operators of order zero are bounded on $L^2$, and those of negative order are compact. The principal symbol of a product is the product of the symbols; adjoints conjugate the symbol. The norm-closure statement needed below is explained in Section~\ref{sec:analytic}; see \cite{Melo}.

A \emph{microlocal defect measure} of a bounded weakly null sequence $u_j$ records its limiting quadratic expectations through these principal symbols: after passage to a subsequence, it satisfies
$$
\lim_j\langle Au_j,u_j\rangle
=\int_{S^*M}\sigma_0(A)\,d\nu
$$
for the compactly supported order-zero operators under consideration. It is a positive measure on cotangent directions, and its projection to $M$ records the local limits of $|u_j|^2\mu$. On a noncompact manifold it need not retain the full $L^2$ mass. We prove the precise existence and invariance statement used here in Lemma~\ref{lem:defect}; the construction originates in \cite{Gerard}. Finally, a half-density is the square root of a density, transforming by the square root of the absolute Jacobian. The identification $f\mapsto f\mu^{1/2}$ is unitary from $L^2(M,\mu)$ to square-integrable half-densities. It lets us use the usual cotangent transformation rule for principal symbols without introducing coordinate-dependent density factors.

\subsection{Notation for the examples}\label{prelim:examples}
A lattice in a Lie group is a discrete subgroup whose quotient has finite invariant volume. Two subgroups are \emph{commensurable} if their intersection has finite index in each. The \emph{commensurator} of $\Lambda<G$ is $\operatorname{Comm}_G(\Lambda)=\{a\in G:\Lambda\text{ and }a\Lambda a^{-1}\text{ are commensurable}\}$. For a matrix group $\Lambda<\SL_2(\mathbb R)$ or $\SL_2(\mathbb C)$, its trace set is $T(\Lambda)=\{\tr A:A\in\Lambda\}$. It has \emph{positive trace gap} if $\inf\{|s-t|:s,t\in T(\Lambda),\ s\ne t\}>0$. For a projective group, one uses its full inverse image in $\SL_2$. This terminology occurs only in the comparison with \cite{BogachevTraceGap} in Section~\ref{sec:rootshear}.

For a compact surface with boundary, a \emph{relative character variety} is obtained by fixing the conjugacy class of the holonomy around each boundary component. For $\SU_2$ this amounts to fixing its trace. These fixed boundary values determine the symplectic pieces of the relative Poisson structure on the smooth locus. In the one-holed-torus example, if $A,B$ are the two generator holonomies, the coordinates are $x=\tr A$, $y=\tr B$, $z=\tr(AB)$, and the fixed boundary trace is $t=\tr[A,B]$. A \emph{pants decomposition} is a collection of disjoint essential simple closed curves whose complementary components are three-holed spheres. On a closed surface it has $3g-3$ curves. Their angle functions give the action coordinates used in Appendix~\ref{app:pairings} on the regular locus.

In Appendix~\ref{app:normal}, $Z_\rho$ denotes the centralizer of the image of $\rho$ in $\SU_2$. The notation $\operatorname{ad}\rho$ means the local system $(\mathfrak{su}_2)_{\operatorname{Ad}\rho}$, also at a reducible representation. The quadratic expression $[\eta,\eta]$ for $\eta\in H^1(\Sigma_g;\operatorname{ad}\rho)$ is the cup product followed by the Lie bracket on the coefficients. More generally, for a Hamiltonian action of a compact Lie group $K$ with Lie algebra $\mathfrak k$, a \emph{moment map} is an equivariant map $\mathbf m:M\to\mathfrak k^*$ satisfying $d\langle\mathbf m,A\rangle=\omega(A_M,\cdot)$, where $A_M$ is the infinitesimal action of $A$. The quotient $\mathbf m^{-1}(0)/K$ is the \emph{symplectic reduction} at zero; it can be singular. The quadratic reductions in Appendix~\ref{app:normal} give local models whose transverse factors describe the normal cones to the reducible strata. The \emph{link} of such a cone is the quotient of the punctured cone by positive radial scaling, equivalently its intersection with a unit sphere in a homogeneous model.

For a character $\psi:\pi\to \U_1$, $\mathbb C_\psi$ is the one-dimensional complex local system with monodromy $\psi$, and a subscript $\mathbb R$ means its underlying real vector space. The Torelli group is the kernel of the action of $\Gamma_g$ on $H_1(\Sigma_g;\mathbb Z)$. When $\psi$ has finite image, twisted cohomology can be realized as a character subspace of the cohomology of the finite cover associated with $\ker\psi$. The resulting actions of lifted mapping classes which preserve this character subspace are referred to as Prym representations. We use this terminology only to interpret the normal model, not as an input to the proofs.

For a probability measure $\nu$, we write $\mathbb E_\nu f=\int f\,d\nu$ and $\operatorname{Var}_\nu(f)=\int|f-\mathbb E_\nu f|^2\,d\nu$. The rising factorial is $(a)_r=a(a+1)\cdots(a+r-1)$ for $r\ge1$, with $(a)_0=1$. These conventions are used for the spherical moments in Appendix~\ref{app:torus}.

If $p:Y\to Z$ is a measurable map between probability spaces, conditional expectation onto $p$ means the orthogonal projection in $L^2(Y)$ onto the closed subspace of functions measurable with respect to $p$. When conditional measures on the fibers are available, it is averaging over those fibers. A Markov kernel $K(z,dw)$ is a measurable family of probability measures, acting by $Kf(z)=\int f(w)K(z,dw)$. A probability measure $\nu$ is stationary if $\int Kf\,d\nu=\int f\,d\nu$ for bounded measurable $f$; Jensen's inequality then makes $K$ a contraction on $L^2(\nu)$. The symmetry $\nu(dz)K(z,dw)=\nu(dw)K(w,dz)$ makes this operator self-adjoint. These are the operators used in Appendix~\ref{app:torus}.

For a bounded self-adjoint operator $A$ and a Borel set $J\subset\mathbb R$, $\mathbf1_J(A)$ denotes the orthogonal spectral projection defined by the spectral theorem. In particular, for a unitary operator $U$, $\mathbf1_{[0,\varepsilon^2]}((U-\Id)^*(U-\Id))$ retains the spectral subspace where the squared displacement by $U$ is at most $\varepsilon^2$. Appendix~\ref{app:pairings} uses these projections to distinguish nearly invariant Fourier modes from the exactly invariant modes retained by circle averaging.

\section{Trace functions and Hamiltonian twist flows}\label{sec:goldman}
We now recall the ergodicity theorem and establish the trace-function facts used below.

\begin{lemma}\label{lem:ergodic}
For every finite $m\ge1$, the diagonal action of $\Gamma_g$ on $(X_g^m,\mu_g^{\otimes m})$ is ergodic.
\end{lemma}
\begin{proof}
There is a natural identification
$$
\Hom(\pi_1\Sigma_g,\SU_2^m)/\SU_2^m\cong X_g^m.
$$
The mapping class group action on the left becomes the diagonal action on the right. Using the sum of the invariant inner products on the Lie algebra factors, the Goldman form becomes the sum of the symplectic forms on the factors. Its normalized Liouville measure is therefore $\mu_g^{\otimes m}$. Goldman's ergodicity theorem applies to $\SU_2^m$ \cite[Theorem~1.5 and Section~1.5]{Goldman97}.
\end{proof}

\begin{lemma}\label{lem:traces}
There is a finite collection $\mathcal C$ of nonseparating simple closed curves such that
$$
\operatorname{span}_{\mathbb R}\{(df_\gamma)_x:\gamma\in\mathcal C\}=T_x^*M_g
\qquad\text{for every }x\in M_g.
$$
\end{lemma}
\begin{proof}
Remove a disk from $\Sigma_g$ and choose the geometric free basis $A_1,\ldots,A_{2g}$ of the resulting fundamental group used by Goldman--Xia. Goldman--Xia construct simple closed curves representing the words $A_{i_1}\cdots A_{i_k}$, where $1\le i_1<\cdots<i_k\le2g$ and $1\le k\le3$, and show that their traces generate the $\SL_2(\mathbb C)$-character ring of this free group \cite[Proposition~2.2 and Section~2.2]{GX}. These curves remain simple after filling the disk. Their homology classes are $[A_{i_1}]+\cdots+[A_{i_k}]$, which are nonzero because $[A_1],\ldots,[A_{2g}]$ form a basis of $H_1(\Sigma_g;\mathbb Z)$. Thus all these curves are nonseparating. Let $\mathcal C$ be this finite collection.

The closed-surface representation variety is an invariant closed subvariety of the free-group representation variety, obtained by imposing the surface relation. Since $\SL_2(\mathbb C)$ is reductive, restriction of invariant coordinate rings is surjective. The same traces therefore generate the closed-surface character ring.

At an irreducible character, the differentials of these algebra generators span the complex cotangent space. The real tangent space of $M_g$ is $H^1(\Sigma_g;(\mathfrak{su}_2)_{\operatorname{Ad}\rho})$, whose complexification is the tangent space of the $\SL_2(\mathbb C)$-character variety. Since the trace functions are real on $M_g$, their real differentials have zero common annihilator in $T_xM_g$. They consequently span $T_x^*M_g$.
\end{proof}

\begin{lemma}\label{lem:twist}
The Hamiltonian flow $\Phi^\gamma_t$ of $I_\gamma$ is defined for all real $t$ on $U_\gamma$ and has a period independent of the point. For a suitable nonzero constant $c_\gamma$, the Dehn twist $T_\gamma$ acts on $U_\gamma$ by
\begin{equation}\label{eq:twist-time}
T_\gamma(x)=\Phi^\gamma_{c_\gamma I_\gamma(x)}(x).
\end{equation}
The flow preserves the irreducible locus.
\end{lemma}
\begin{proof}
These statements follow from the construction of Hamiltonian twist flows \cite[Sections~4--5]{GX}; we recall the construction to clarify the domain and periodicity. For a noncentral matrix $A\in\SU_2$, write
$$
A=\cos I\,\Id+\sin I\,V,
\qquad
V=\frac{A-\cos I\,\Id}{\sin I},
\qquad V^2=-\Id.
$$
The subgroup
$$
z_t(A)=\exp(tV)=\cos t\,\Id+\sin t\,V
$$
centralizes $A$ and has period $2\pi$. With the invariant inner product $B_0(P,Q)=-\tfrac12\tr(PQ)$, the variation of $I$ is $V$: indeed, differentiation along $A\exp(sQ)$ gives
$$
\left.\frac{d}{ds}\right|_{s=0}I(A\exp(sQ))
=-\frac{\tr(AQ)}{2\sin I}=B_0(V,Q).
$$
Thus, up to the fixed sign and scaling convention for the symplectic form, the Hamiltonian flow of $I_\gamma$ inserts $z_t(\rho(\gamma))$ in the gluing along $\gamma$. If $\gamma$ is nonseparating, this multiplies the image of a stable letter; if $\gamma$ is separating, it conjugates the representation on one side. This construction is defined for all $t$ and gives a circle action. We only need a common period, not a minimal period at every point.

A Dehn twist makes the same modification with $\rho(\gamma)$ in place of $z_t(\rho(\gamma))$. Since $z_I(A)=A$, we obtain \eqref{eq:twist-time}, with $c_\gamma\ne0$ accounting for the convention. For completeness, the construction also preserves reducibility. A reducible $\SU_2$-representation has image in a maximal torus. If $A=\rho(\gamma)$ is noncentral, this torus is its unique maximal-torus centralizer, and it contains every $z_t(A)$. Both modifications above leave the image in this torus. Applying the inverse flow shows that an irreducible representation cannot become reducible.
\end{proof}

\begin{lemma}\label{lem:poisson-connected}
There is a finite collection $\mathcal S$ of nonseparating simple closed curves with the following property. For almost every $x\in M_g$, all the functions $I_\gamma$, $\gamma\in\mathcal S$, are defined at $x$, the vectors $Y_\gamma(x)=X_{I_\gamma}(x)$ span $T_xM_g$, and the graph with vertex set $\mathcal S$ and edges
$$
\gamma\sim\delta
\quad\Longleftrightarrow\quad
\omega_x\bigl(Y_\gamma(x),Y_\delta(x)\bigr)\ne0
$$
is connected.
\end{lemma}
\begin{proof}
Consider first the graph whose vertices are isotopy classes of nonseparating simple closed curves and whose edges join curves with geometric intersection number one. This graph is connected. Indeed, the standard Humphries generating curves form a connected configuration for these edges. Let $C$ be the connected component containing this configuration. Each of the corresponding Dehn twists fixes its own curve, and therefore preserves $C$. These twists generate $\Gamma_g$, so $C$ is $\Gamma_g$-invariant. The change-of-coordinates principle implies that $\Gamma_g$ acts transitively on nonseparating curves; hence every vertex belongs to $C$.

Choose the collection $\mathcal C$ of Lemma~\ref{lem:traces}. By adjoining the vertices of finitely many paths in this graph, we obtain a finite collection $\mathcal S\supset\mathcal C$ and a connected graph $\mathcal E$ on $\mathcal S$ such that $i(\gamma,\delta)=1$ for every edge of $\mathcal E$.

Fix an edge $(\gamma,\delta)$ of $\mathcal E$. We claim that the real-analytic function $\{f_\gamma,f_\delta\}$ is not identically zero on $M_g$. A regular neighborhood of $\gamma\cup\delta$ is a one-holed torus. Orient the curves and use their intersection as basepoint, so that their holonomies are $A,B\in\SU_2$. Goldman's bracket formula gives
$$
\{f_\gamma,f_\delta\}([\rho])
=c\left(\tr(AB)-\tfrac12\tr(A)\tr(B)\right),
\qquad c\ne0,
$$
where the sign and scale of $c$ depend only on the orientation and the normalization of the symplectic form. Identify $\SU_2$ with the unit quaternions and take
$$
A=i,
\qquad B=\cos\theta\,i+\sin\theta\,j,
\qquad 0<\theta<\frac\pi2.
$$
Then $\tr(A)=\tr(B)=0$ and $\tr(AB)=-2\cos\theta\ne0$. This representation of the one-holed torus extends to $\Sigma_g$: assign the holonomies $(B,A)$ to the second handle and the identity to all remaining handle generators. The surface relation holds because $[A,B][B,A]=1$. The extended representation is irreducible, since $A$ and $B$ do not commute. Thus the displayed bracket is nonzero at a point of $M_g$.

The smooth irreducible locus $M_g$ is a connected real-analytic manifold, its Goldman form is real analytic, and the Goldman measure has a smooth positive density; see \cite[Introduction and Section~3]{GX}. A real-analytic function on this connected manifold which is not identically zero has a zero set of Goldman measure zero. Hence, for each of the finitely many edges of $\mathcal E$, the bracket $\{f_\gamma,f_\delta\}$ is nonzero outside a null set. We may also exclude the endpoint sets $f_\gamma^{-1}(\{\pm2\})$ for $\gamma\in\mathcal S$. Each has measure zero: the same construction at any incident edge gives an irreducible character with $f_\gamma=0$, so $f_\gamma^2-4$ is not identically zero. Every vertex has an incident edge because $\mathcal E$ is connected and has more than one vertex.

Outside the resulting finite union of null sets, all $I_\gamma$ are defined and
$$
dI_\gamma=-\frac{df_\gamma}{2\sin I_\gamma},
\qquad
\{I_\gamma,I_\delta\}
=\frac{\{f_\gamma,f_\delta\}}{4\sin I_\gamma\sin I_\delta}.
$$
The first identity and Lemma~\ref{lem:traces} show that the Hamiltonian vectors $Y_\gamma(x)$ span $T_xM_g$. The second identity shows that their symplectic-pairing graph contains $\mathcal E$, and is therefore connected.
\end{proof}

\subsection{Normal subgroups on the base}\label{sec:base}
We use the idea of comparing two twist angles from \cite[Observations~5 and~6]{MW}. We shall average the difference of the two translates of a function.

\begin{proposition}\label{prop:base}
For every noncentral normal subgroup $H$ of $\Gamma_g$ and every $m\ge1$, the diagonal action of $H$ on $(M_g^m,\mu_g^{\otimes m})$ is ergodic.
\end{proposition}
\begin{proof}
Fix a nonseparating curve $a$. There is $k\in H$ such that $b=ka$ is not isotopic to $a$. Otherwise, by normality and transitivity, $H$ would fix every nonseparating curve and hence commute with a generating set of twists.

We recall why the law of $(I_a,I_b)$ is absolutely continuous. If $a$ and $b$ intersect essentially, their trace bracket is not identically zero by \cite[Corollary~5.2]{CM}. If they are disjoint, complete them to a pants decomposition. The image of the angle map contains an open box about the point with all angles $\pi/2$. Indeed, two elements with angles $\alpha,\beta$ and axes making an angle $\varphi$ have product with angle $\gamma$ given by
$$
 \cos\gamma=\cos\alpha\cos\beta-\sin\alpha\sin\beta\cos\varphi.
$$
Thus every triple sufficiently near $(\pi/2,\pi/2,\pi/2)$ is realized on a pair of pants by a noncommuting pair. To glue, conjugate successively along a spanning tree of the dual graph and choose the remaining gluing matrices to conjugate the matched boundary elements to one another's inverses. This works also for two cuffs of the same pair of pants. The resulting representation is irreducible. Sard's theorem now gives a point of rank two for $(I_a,I_b)$.

In either case $df_a\wedge df_b$ is a nonzero analytic tensor on the connected manifold $M_g$, and hence is nonvanishing almost everywhere. There the two holonomies are noncentral and the angle map is a submersion. Absolute continuity follows in local coordinates.

Use circle parameters in $\TT=\RR/\ZZ$ with twist times $\alpha_a,\alpha_b$ proportional to the respective angles modulo one, in accordance with Lemma~\ref{lem:twist}. For $p=(p_i)$ the $2m$ times $(\alpha_a(p_i),\alpha_b(p_i))_{i=1}^m$ therefore have absolutely continuous joint law. Their integral multiples are equidistributed in $\TT^{2m}$ for almost every $p$. Let $\Phi_a^s$ act by the $a$-flow with separate times $s_i$ on the factors, and likewise for $b$.

For a bounded continuous $u$, equidistribution at each such $p$ and dominated convergence give
\begin{equation}\label{eq:average}
 \lim_{L\to\infty}\frac1L\sum_{j=1}^L
 \|u\circ T_a^j-u\circ T_b^j\|_2^2
 =
 \int_{\TT^m\times\TT^m}\|u\circ\Phi_a^s-u\circ\Phi_b^t\|_2^2\,ds\,dt.
\end{equation}
The two expressions are squared norms of the images of $u$ under linear operators into the corresponding product $L^2$ spaces. By measure preservation the operator norms are at most two, uniformly in $L$. Thus density extends \eqref{eq:average} to $L^2$. For an $H$-invariant $u$ the summands vanish since $T_b^jT_a^{-j}=kT_a^jk^{-1}T_a^{-j}\in H$. The integrand on the right is continuous in $s,t$ by strong continuity of the flows on $L^2$, first on bounded continuous functions and then by density. It therefore vanishes everywhere. Setting $t=0$ yields invariance under the entire $a$-torus.

To pass back to a variable twist time, replace $u$ by its torus average. This is equal to $u$ almost everywhere, and is constant on almost every torus orbit by translation invariance of Haar measure. The exceptional set and its inverse image under the twist are null. Thus $u\circ T_a=u$ in $L^2$. Now vary $a$ and apply Lemma~\ref{lem:ergodic}.
\end{proof}

In particular, almost every $H$-orbit is dense in $X_g^m$, by a countable basis and full support. Indeed, $M_g$ is dense in $X_g$: at a commuting tuple, perturb two handle pairs so that each pair still commutes but the two pairs have distinct axes. One can move the axis of a noncentral pair by a small conjugation and choose any axis for a perturbation of a central pair.

\section{Invariant measures on projective bundles}\label{sec:projective}
The following elementary observation is the main geometric step.

\begin{lemma}\label{lem:shear}
Let $(M,\omega)$ be a symplectic manifold, and let $I:M\to\mathbb R$ be a smooth function whose Hamiltonian flow $\Phi_t$ is defined for all $t$ and has a common period. Suppose that
$$
T(x)=\Phi_{aI(x)+b}(x),
\qquad a\ne0.
$$
Every finite $T$-invariant Borel measure on $\PP(TM)$ is supported on
$$
\{(x,[v]):dI_x(v)=0\}.
$$
\end{lemma}
\begin{proof}
Let $Y=X_I$ be the Hamiltonian vector field. Average any smooth Riemannian metric over the circle action $\Phi_t$. The resulting metric is smooth and positive definite, and every $\Phi_t$ is an isometry. In particular, the norms of $Y$ and $dI$ are constant along the flow.

Since $I\circ\Phi_t=I$, we have $T^n(x)=\Phi_{n(aI(x)+b)}(x)$. The chain rule gives
\begin{equation}\label{eq:derivative-shear}
D_xT^n(v)
=D_x\Phi_{n(aI(x)+b)}
\bigl(v+na\,dI_x(v)Y_x\bigr).
\end{equation}
Here $D_x\Phi_t$ denotes differentiation in $x$ with $t$ held fixed. The term involving $Y_x$ comes from differentiating the time $n(aI(x)+b)$.

Define a function on $\PP(TM)$ by
$$
r(x,[v])=\frac{|dI_x(v)|}{(1+\|dI_x\|)\|v\|}.
$$
It is independent of the nonzero representative $v$, and $0\le r\le1$. Since $dI_x(Y_x)=0$, equation~\eqref{eq:derivative-shear} and invariance of the metric give
\begin{equation}\label{eq:r-iterate}
r\bigl(T^n(x,[v])\bigr)
=\frac{|dI_x(v)|}
{(1+\|dI_x\|)\|v+na\,dI_x(v)Y_x\|}.
\end{equation}
If $dI_x(v)=0$, this expression is zero. Otherwise $Y_x\ne0$, by nondegeneracy of $\omega$, and
$$
\|v+na\,dI_x(v)Y_x\|
\ge n|a|\,|dI_x(v)|\,\|Y_x\|-\|v\|
\longrightarrow\infty.
$$
It follows that $r\circ T^n\to0$ pointwise. If $\nu$ is a finite invariant measure, bounded convergence yields
$$
\int r\,d\nu=\int r\circ T^n\,d\nu\longrightarrow0.
$$
Thus $r=0$ almost everywhere, as required.
\end{proof}

\begin{proposition}\label{prop:projective}
Neither $\PP(TM_g)$ nor $\PP(T^*M_g)$ admits a $\Gamma_g$-invariant Borel probability measure.
\end{proposition}
\begin{proof}
Suppose that $\nu$ is such a measure on $\PP(TM_g)$, and let $\gamma$ be a simple closed curve. The set $U_\gamma$ is $T_\gamma$-invariant. Restrict $\nu$ to the part of the projective bundle above $U_\gamma$; the restriction is a finite $T_\gamma$-invariant measure, and it is allowed to have mass zero. Lemmas~\ref{lem:twist} and~\ref{lem:shear} imply that
$$
dI_\gamma(v)=0
\quad\text{and hence}\quad
df_\gamma(v)=-2\sin(I_\gamma)\,dI_\gamma(v)=0
$$
almost everywhere above $U_\gamma$. If $x\notin U_\gamma$, then $f_\gamma(x)=2$ or $-2$. Such a point is an extremum of the smooth real function $f_\gamma$ on $M_g$, so $(df_\gamma)_x=0$. Therefore $df_\gamma(v)=0$ for $\nu$-almost every $(x,[v])$ in the whole bundle.

Apply this conclusion to the finite collection $\mathcal C$ in Lemma~\ref{lem:traces}. Outside a single null set, the vector $v$ is annihilated by every cotangent vector at $x$, and must be zero. This contradicts the definition of $\PP(TM_g)$.

Finally, the symplectic form gives a bundle isomorphism
$$
TM_g\longrightarrow T^*M_g,
\qquad
v\longmapsto\omega(v,\cdot).
$$
It is $\Gamma_g$-equivariant for the derivative action on tangent vectors and the inverse-transpose action on covectors. It therefore identifies the two projective bundles equivariantly.
\end{proof}

\begin{corollary}\label{cor:product-projective}
For every finite $m\ge1$, the bundle $\PP(T^*(M_g^m))$ admits no invariant Borel probability measure for the diagonal action.
\end{corollary}
\begin{proof}
A covector at $(x_1,\ldots,x_m)$ is a tuple $(\eta_1,\ldots,\eta_m)$. Suppose that $\nu$ is an invariant probability on the projectivized cotangent bundle, and set
$$
E_r=\{(x_1,\ldots,x_m,[\eta_1,\ldots,\eta_m]):\eta_r\ne0\}.
$$
Each $E_r$ is invariant, because derivatives act separately and invertibly in the factors. Since the finitely many $E_r$ cover the bundle, at least one has positive measure. Restrict $\nu$ to this $E_r$ and normalize. The measurable equivariant map
$$
E_r\longrightarrow\PP(T^*M_g),
\qquad
(x_1,\ldots,x_m,[\eta_1,\ldots,\eta_m])\longmapsto(x_r,[\eta_r])
$$
pushes this restriction to an invariant probability measure, contradicting Proposition~\ref{prop:projective}.
\end{proof}

\section{Algebraic hulls of the derivative actions}\label{sec:hull}
Recall that $2n=6g-6$. We use the symplectic frame bundle on $M_g$ and the product frame bundle on $M_g^m$, with the definitions from Section~\ref{prelim:hulls}. We will exclude reductions to every proper real algebraic subgroup of their respective structure groups.

\subsection{Invariant lines and twist derivatives}
The argument with the shear extends to associated bundles. We state the elementary measure-theoretic step separately, allowing a torus action so that it applies to products.

\begin{lemma}\label{hull:line}
Let $U$ carry a smooth torus action $\Phi_t$, and let $E\to U$ be a finite-dimensional real vector bundle with a smooth linear lift $\widehat\Phi_t$ of this action. Let $L$ be a smooth field of nilpotent endomorphisms of $E$ satisfying
$$
L_{\Phi_t x}\widehat\Phi_t=\widehat\Phi_t L_x.
$$
Suppose that $\theta:U\to\mathbb R^r$ is invariant under the torus action, that $T(x)=\Phi_{\theta(x)}x$ preserves a finite measure $\mu$, and that the lift of $T$ to $E$ is
$$
\widehat T_x=\widehat\Phi_{\theta(x)}\exp(L_x).
$$
If a measurable line field $\ell(x)\subset E_x$ satisfies $\ell(Tx)=\widehat T_x\ell(x)$ almost everywhere, then
$$
\ell(x)\subset\ker L_x
$$
for almost every $x$. In particular, $\exp(tL_x)$ fixes $\ell(x)$ pointwise for every $t\in\mathbb R$.
\end{lemma}
\begin{proof}
Average a smooth bundle metric over the lifted torus action. The maps $\widehat\Phi_t$ are then isometries. They transport $\ker L_x$ to $\ker L_{\Phi_t x}$. If $0\ne e\in\ell(x)$, put
$$
F(x)=\frac{\|P_{(\ker L_x)^\perp}e\|}{\|e\|}.
$$
This does not depend on the choice of $e$, and $0\le F\le1$. The function is measurable: the orthogonal projection onto the kernel of a matrix is a Borel function of its entries, including where the rank changes.

Since $\theta$ is invariant along the torus orbits and $L$ is transported by the lifted action, iteration gives
$$
\widehat T_x^{\,n}=\widehat\Phi_{n\theta(x)}\exp(nL_x).
$$
After discarding a null set, equivariance of $\ell$ holds for all these iterates simultaneously. Hence
$$
F(T^nx)=\frac{\|P_{(\ker L_x)^\perp}\exp(nL_x)e\|}{\|\exp(nL_x)e\|}.
$$
Let $k$ be maximal with $L_x^ke\ne0$. The exponential is a polynomial in $n$, whose highest nonzero term is $n^kL_x^ke/k!$. It follows that
$$
[\exp(nL_x)e]\longrightarrow[L_x^ke]\in\mathbb P(\ker L_x).
$$
Thus $F(T^nx)\to0$. Invariance of the finite measure and bounded convergence give $\int_UF\,d\mu=0$. This proves the assertion.
\end{proof}

For a simple curve $\gamma$, write $Y_\gamma=X_{I_\gamma}$ on $U_\gamma$ and set
$$
N_\gamma(x)=c_\gamma\,Y_\gamma(x)\otimes(dI_\gamma)_x.
$$
The derivative formula \eqref{eq:derivative-shear} becomes
\begin{equation}\label{hull:twist-derivative}
D_xT_\gamma^n=D_x\Phi^\gamma_{nc_\gamma I_\gamma(x)}\exp\bigl(nN_\gamma(x)\bigr).
\end{equation}
Here $N_\gamma^2=0$ because $dI_\gamma(Y_\gamma)=0$. Moreover, $N_\gamma$ belongs to the symplectic Lie algebra and is transported by the twist flow. With the Hamiltonian convention of Section~\ref{prelim:symplectic}, it is the nonzero constant $c_\gamma$ times the endomorphism
$$
Q_{Y_\gamma}(v)=\omega(Y_\gamma,v)Y_\gamma.
$$
In particular, when $Y_\gamma(x)\ne0$, the group $\exp(tN_\gamma(x))$ is the full one-parameter group of symplectic transvections in that direction.

Let $R$ be a finite-dimensional rational representation of the symplectic structure group, and let $E$ be the associated bundle. The twist flow induces a periodic linear action on $E$. The endomorphism $dR(N_\gamma)$ is nilpotent: the restriction of $R$ to the algebraic unipotent group $t\mapsto\exp(tN_\gamma)$ is a rational representation of the additive group, and hence has the form $\exp(t\,dR(N_\gamma))$ with nilpotent infinitesimal generator. Formula~\eqref{hull:twist-derivative} therefore has precisely the form required by Lemma~\ref{hull:line}.

On $M_g^m$, the same statement holds with
\begin{equation}\label{hull:tuple-nilpotent}
N_\gamma(\mathbf x)=\bigl(N_\gamma(x_1),\ldots,N_\gamma(x_m)\bigr),
\qquad \mathbf x=(x_1,\ldots,x_m).
\end{equation}
On $U_\gamma^m$, the independent twist flows form an $m$-torus action. The diagonal twist is its variable-time map with time vector $(c_\gamma I_\gamma(x_i))_{i=1}^m$. The tuple in \eqref{hull:tuple-nilpotent} is transported by this torus action. We may therefore apply Lemma~\ref{hull:line} to every bundle associated to a rational representation of $\Sp_{2n}(\mathbb R)^m$.

\begin{lemma}\label{hull:reduction-shears}
Let $H$ be a measurable algebraic reduction of the symplectic frame bundle of $M_g$, or of the product frame bundle over $M_g^m$. Write $H(x)$, or $H(\mathbf x)$, for its realization in the corresponding tangent-space frame group. Then
$$
\exp(tN_\gamma(x))\in H(x)
\quad\text{or}\quad
\exp(tN_\gamma(\mathbf x))\in H(\mathbf x)
$$
for every real $t$ and almost every point in $U_\gamma$, or $U_\gamma^m$, respectively.
\end{lemma}
\begin{proof}
Let $G$ denote the relevant structure group. By Chevalley's theorem, a real algebraic subgroup $H\subset G$ is the stabilizer of a line $\ell_0$ in a finite-dimensional rational representation $R$ of $G$ \cite[Theorem~4.27]{Milne}. An invariant measurable $H$-reduction consequently determines an equivariant measurable line field in the associated bundle, with fiberwise stabilizer exactly $H(x)$ or $H(\mathbf x)$. Apply Lemma~\ref{hull:line} to the restriction of the Goldman measure, or its product, to the twist domain. This is a finite invariant measure. The resulting line is fixed by the entire group $\exp(t\,dR(N_\gamma))$, so its stabilizer contains $\exp(tN_\gamma)$. Since curve classes form a countable set, the conclusions for all simple curves hold simultaneously after discarding a single null set on their respective domains.
\end{proof}

\subsection{Generation by transvections}
\begin{lemma}\label{hull:transvections}
Let $(V,\omega)$ be a finite-dimensional real symplectic vector space, and let $v_1,\ldots,v_s$ span $V$. Assume that the graph with vertices $1,\ldots,s$ and edges
$$
i\mathbin{-}j\quad\Longleftrightarrow\quad\omega(v_i,v_j)\ne0
$$
is connected. The endomorphisms $Q_{v_i}(w)=\omega(v_i,w)v_i$ generate $\mathfrak{sp}(V)$ as a Lie algebra. Consequently, an algebraic subgroup of $\Sp(V)$ containing all their one-parameter groups is $\Sp(V)$ itself.
\end{lemma}
\begin{proof}
Let $\mathfrak h$ be a Lie subalgebra containing the $Q_{v_i}$, and put
$$
Z=\{v\in V:Q_v\in\mathfrak h\}.
$$
The map $v\mapsto Q_v$ is quadratic, so $Z$ is closed and is preserved by scalar multiplication. If $u,v\in Z$ and $\omega(u,v)\ne0$, their span $P$ is a symplectic plane. The endomorphisms $Q_u,Q_v$ vanish on $P^{\perp_\omega}$ and, on $P$, are nonzero multiples of the two elementary nilpotent matrices generating $\mathfrak{sl}(P)$. Therefore $Q_z\in\mathfrak h$ for every $z\in P$.

Order the spanning family so that every vector after the first has nonzero pairing with some preceding vector. Such an ordering exists by connectedness of the graph. Suppose inductively that the span $W$ of the preceding vectors lies in $Z$, and let $v$ be the next vector. The functional $\omega(v,\cdot)$ does not vanish identically on $W$. For every $w\in W$ outside its kernel, the preceding paragraph gives $v+w\in Z$. These $w$ form a dense subset of $W$, so closedness gives $v+W\subset Z$. Scalar multiplication then gives $\mathbb Rv+W\subset Z$. Starting with the first line and repeating this argument proves $Z=V$.

Under the standard identification $\mathfrak{sp}(V)\cong\operatorname{Sym}^2V$, the endomorphism $Q_v$ corresponds, up to a fixed nonzero factor, to $v^2$. Squares span $\operatorname{Sym}^2V$, so $\mathfrak h=\mathfrak{sp}(V)$. Finally, $\Sp(V)$ is connected. A subgroup with this full Lie algebra therefore contains its identity component and equals $\Sp(V)$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:hull}]
Consider a measurable reduction to a real algebraic subgroup $H\subset\Sp_{2n}(\mathbb R)$. Lemma~\ref{hull:reduction-shears} places every twist transvection group in $H(x)$ on its domain, almost everywhere. By Lemma~\ref{lem:poisson-connected}, there is a finite family of nonseparating curves whose angle Hamiltonian vectors span $T_xM_g$ and whose nonzero symplectic-pairing graph is connected for almost every $x$. Lemma~\ref{hull:transvections} gives $H(x)=\Sp(T_xM_g)$ at such points. Thus $H$ is the whole structure group, proving the theorem.
\end{proof}

\subsection{Square roots of holonomy and of the shear}\label{sec:rootshear}
There is a direct relation between the shear above and the square-root construction used in the positive trace gap argument \cite{BogachevTraceGap}. For a noncentral holonomy $A=\rho(\gamma)=\cos I\,\Id+\sin I\,V\in\SU_2$, where $0<I<\pi$ and $V^2=-\Id$, choose the square root
$$
\mathcal R(A)=\frac{\Id+A}{\sqrt{\tr A+2}}=\cos(I/2)\,\Id+\sin(I/2)\,V=\exp(IV/2).
$$
The denominator is $\sqrt{\tr A+2}=2\cos(I/2)>0$. Replacing the gluing by $A$ in the Dehn twist construction with gluing by $\mathcal R(A)$ gives a square root of the twist on $U_\gamma$. Indeed, the holonomy of $\gamma$ is unchanged by the twist flow. More generally, the maps
$$
F_t(x)=\Phi^\gamma_{tc_\gamma I_\gamma(x)}(x)
\qquad (x\in U_\gamma)
$$
satisfy $F_{s+t}=F_sF_t$ and $F_1=T_\gamma$; in particular, $F_{1/2}^2=T_\gamma$.

The same operation appears in the derivative. Write $P_t(x)=D_x\Phi^\gamma_{tc_\gamma I_\gamma(x)}$, where the time is held fixed when taking this derivative. Then $P_t(x)$ and $D_xF_t$ map $T_xM_g$ to $T_{F_t(x)}M_g$, and formula~\eqref{eq:derivative-shear} gives
$$
U_t(x):=P_t(x)^{-1}D_xF_t=\Id+tN_\gamma(x),
\qquad
U_{1/2}(x)^2=U_1(x).
$$
If $Y_\gamma(x)\ne0$, choose a symplectic two-plane $W\subset T_xM_g$ containing $Y_\gamma(x)$. The shear preserves $W$ and is the identity on $W^\omega$. Its restriction to $W$ has trace $2$, so the same two-by-two matrix formula gives
$$
\mathcal R\bigl(U_1(x)|_W\bigr)
=\frac{\Id_W+U_1(x)|_W}{2}
=U_{1/2}(x)|_W.
$$
Thus taking a square root of the holonomy halves the twist time and, after transport back by the fixed-time flow, halves the shear. The normalization by $P_t(x)$ is essential: the unnormalized derivatives have different target fibers.

The roles of these roots in the two arguments are different. In the trace gap argument, the identity
$$
z\,\tr\bigl(\eta\mathcal R(A)\bigr)=\tr(\eta A)+\tr\eta,
\qquad z=\sqrt{\tr A+2},
$$
relates square roots to trace differences, and the nondensity argument places the resulting projective transformations in the commensurator of the lattice. Here the finite invariant measure and the polynomial growth of $\exp(nN_\gamma)$ force the entire fiberwise shear group into every algebraic reduction. The fractional twists themselves need not be mapping classes, and the existence of $F_{1/2}$ alone does not imply that it preserves a mapping-class-group-invariant measurable structure.

\subsection{Products}
To distinguish different factors, a single pair of intersecting curves suffices. We use the Killing form $B$ on $\mathfrak{sp}_{2n}(\mathbb R)$.

\begin{lemma}\label{hull:bracket-atomless}
Fix nonseparating simple curves $\gamma,\delta$ with geometric intersection one. On $U_\gamma\cap U_\delta$, put
$$
b(x)=B\bigl(N_\gamma(x),N_\delta(x)\bigr).
$$
The complement of this domain has Goldman measure zero, and the distribution of $b$ has no atoms: $\mu_g\{x:b(x)=c\}=0$ for every real $c$.
\end{lemma}
\begin{proof}
For $Q_v(w)=\omega(v,w)v$, one has $\operatorname{tr}(Q_vQ_w)=-\omega(v,w)^2$. Since $B(A,C)=2(n+1)\operatorname{tr}(AC)$ on $\mathfrak{sp}_{2n}(\mathbb R)$, there is a nonzero constant $C_{\gamma,\delta}$ such that
$$
b(x)=C_{\gamma,\delta}\{I_\gamma,I_\delta\}(x)^2
=\frac{C_{\gamma,\delta}\{f_\gamma,f_\delta\}(x)^2}{(4-f_\gamma(x)^2)(4-f_\delta(x)^2)}.
$$
The numerator $p$ and denominator $q$ in the last expression are globally real-analytic on $M_g$.

We check that their ratio is nonconstant. Choose the first handle so that its standard generators represent $\gamma$ and $\delta$, with suitable orientations. Identify $\SU_2$ with the unit quaternions, and set
$$
A=\mathbf i,
\qquad
B_\theta=\cos\theta\,\mathbf i+\sin\theta\,\mathbf j,
\qquad 0<\theta<\frac{\pi}{2}.
$$
Assign $(A,B_\theta)$ to the first handle and $(B_\theta,A)$ to the second, and send the remaining handle generators to the identity. The surface relation holds because $[B_\theta,A]=[A,B_\theta]^{-1}$. These representations are irreducible: $A$ and $B_\theta$ do not commute. Along this family, $f_\gamma=f_\delta=0$, while
$$
\operatorname{tr}(AB_\theta)=-2\cos\theta,
\qquad
\operatorname{tr}(AB_\theta^{-1})=2\cos\theta.
$$
Goldman's bracket formula for a single intersection shows that $\{f_\gamma,f_\delta\}$ is a fixed nonzero multiple of $\cos\theta$. Thus $q=16$ and $b$ is a fixed nonzero multiple of $\cos^2\theta$ along this family.

The smooth irreducible locus $M_g$ is connected. A real-analytic function on it which is not identically zero has a null zero set for its smooth volume measure. The preceding family shows that $q$ is not identically zero, so its zero set is null. For every fixed real $c$, it also shows that $p-cq$ is not identically zero. The level set $b=c$ is contained in the zero set of $p-cq$, and is consequently null. This argument does not require $U_\gamma\cap U_\delta$ to be connected.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:hull-product}]
Let $H\subset\Sp_{2n}(\mathbb R)^m$ admit a measurable reduction, and let $\mathfrak h(\mathbf x)$ be its fiberwise Lie algebra. Lemma~\ref{hull:reduction-shears} gives
$$
\bigl(N_\eta(x_1),\ldots,N_\eta(x_m)\bigr)\in\mathfrak h(\mathbf x)
$$
for almost every tuple on which the angle functions are defined, for all curves $\eta$ in the finite family of Lemma~\ref{lem:poisson-connected} and for the fixed pair $\gamma,\delta$ of Lemma~\ref{hull:bracket-atomless}. Applying Lemma~\ref{hull:transvections} to each coordinate shows that every projection of $\mathfrak h(\mathbf x)$ onto a factor $\mathfrak{sp}(T_{x_i}M_g)$ is surjective.

We recall the elementary structure of such a Lie subalgebra. Let $\mathfrak g$ be real simple and $\mathfrak h\subset\mathfrak g^m$ have surjective coordinate projections. Its solvable radical projects to a solvable ideal of each $\mathfrak g$, hence to zero, and is therefore zero. Decompose $\mathfrak h$ into simple ideals. Each nonzero projection of one of these ideals onto a coordinate is an isomorphism: its image is an ideal in $\mathfrak g$, and its kernel is an ideal in the simple source. Exactly one simple ideal projects nontrivially to each coordinate. Indeed, two such ideals would commute, which is impossible if both images are $\mathfrak g$. If every simple ideal serves only one coordinate, then $\mathfrak h=\mathfrak g^m$. Otherwise, some simple ideal serves two distinct coordinates $i,j$, and there is a Lie algebra isomorphism $\alpha:\mathfrak g_i\to\mathfrak g_j$ such that
$$
Z_j=\alpha(Z_i)
\qquad\text{for every }(Z_1,\ldots,Z_m)\in\mathfrak h.
$$

Apply this observation at $\mathbf x$, with $\mathfrak g=\mathfrak{sp}_{2n}(\mathbb R)$. If $\mathfrak h(\mathbf x)$ is proper, two coordinates are related by such an isomorphism. In particular,
$$
N_\gamma(x_j)=\alpha\bigl(N_\gamma(x_i)\bigr),
\qquad
N_\delta(x_j)=\alpha\bigl(N_\delta(x_i)\bigr).
$$
Every Lie algebra isomorphism preserves the Killing form, so $b(x_i)=b(x_j)$. But Lemma~\ref{hull:bracket-atomless} and Fubini's theorem give
$$
\mu_g^{\otimes m}\{\mathbf x:b(x_i)=b(x_j)\}=0
\qquad(i\ne j).
$$
There are only finitely many pairs of coordinates. Thus $\mathfrak h(\mathbf x)=\mathfrak{sp}_{2n}(\mathbb R)^m$ almost everywhere. Since the product symplectic group is connected, the algebraic subgroup $H$ is the whole product. This proves the theorem.
\end{proof}

\subsection{Invariant tensors and differential operators}
We spell out the tensor argument, since it avoids any assumption about the regularity of a measurable reduction. Let $E$ be associated to a rational representation of $G=\Sp_{2n}(\mathbb R)^m$, and let $s$ be an invariant measurable section of $E$. Its zero set is invariant. By Lemma~\ref{lem:ergodic}, either $s=0$ almost everywhere or $s$ is nonzero almost everywhere. In the latter case, apply Lemma~\ref{hull:line} to the equivariant line field $\mathbb R s$. For every curve used in the proof of Theorem~\ref{thm:hull-product}, we obtain
$$
dR\bigl(N_\gamma(\mathbf x)\bigr)s(\mathbf x)=0
$$
almost everywhere. The point is that a nilpotent endomorphism preserving a line acts as zero on that line. The proof of Theorem~\ref{thm:hull-product} shows that these finitely many $N_\gamma(\mathbf x)$ generate the full product Lie algebra for almost every $\mathbf x$. Thus $s(\mathbf x)$ is fixed by the connected group $G$ in its fiber. This applies in particular to exterior and symmetric tensors, and to their duals.

\begin{proof}[Proof of Corollary~\ref{cor:invariant-forms}]
On a real symplectic vector space $(V,\omega)$ of dimension $2n$, one has
$$
\bigl(\Lambda^kV^*\bigr)^{\Sp(V)}
=\begin{cases}
\mathbb R\omega^r,&k=2r,\quad 0\le r\le n,\\
0,&k\text{ odd}.
\end{cases}
$$
Here is a direct verification. Choose a symplectic basis. Invariance under the diagonal symplectic torus forces every surviving exterior monomial to contain both members of each selected dual basis pair. In particular, its degree is even. Symplectic permutations of the basis pairs then force all coefficients in that degree to agree. The resulting tensor is a multiple of $\omega^r$, which is indeed invariant.

Apply the preceding tensor argument to an invariant measurable form on $M_g^m$. The exterior algebra of a direct sum is the graded tensor product of the exterior algebras of its summands. Since the group acts independently on the factors, the fiberwise invariant forms are precisely the linear combinations of
$$
\omega_1^{r_1}\wedge\cdots\wedge\omega_m^{r_m},
\qquad 0\le r_i\le n.
$$
These monomials are linearly independent and form a smooth frame for the invariant subbundle in each degree. Their measurable coefficients are $\Gamma_g$-invariant because both the form and the frame are invariant. Ergodicity makes each coefficient constant almost everywhere. Finally, the only algebra relations among these generators are $\omega_i^{n+1}=0$. This proves the corollary.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:differential-operators}]
Let $D$ have order at most $r>0$. Its principal symbol is a smooth section of $\Sym^rT(M_g^m)$. Commutation with the mapping class group makes this symbol invariant. The tensor argument therefore makes it fixed almost everywhere by the fiberwise product symplectic group.

There are no such invariant symmetric tensors of positive degree. Indeed, $\Sp(V)$ is transitive on $V\setminus\{0\}$, so an invariant polynomial on $V$ is constant. The same holds for a product acting on a direct sum: it is transitive on the dense set where every component is nonzero. Identifying a symmetric tensor with a polynomial on the dual space gives the assertion.

Thus the principal symbol is zero almost everywhere. It is smooth, and the Goldman measure has full support on the smooth locus, so it vanishes everywhere. The order of $D$ drops. Repeating the argument leaves an operator of order zero, that is, multiplication by a smooth function. This function is invariant and hence constant by ergodicity. The same proof applies to complex coefficients by taking real and imaginary parts.
\end{proof}

\begin{remark}
The algebraic-hull argument controls measurable algebraic reductions. Theorem~\ref{thm:tangent} requires the additional return construction in the following sections, which acts on arbitrary measurable invariants in the tangent bundle. Proposition~\ref{prop:projective} is a separate assertion: it excludes invariant probability measures on the projective bundle even when their projections to the base are singular with respect to Goldman measure.
\end{remark}

\section{Exact twists and a uniformly scaled coordinate chart}
\label{sec:geometry}

For the handle calculations we write $d=6g-6$ and $\mu=\mu_g$. From here through Section~\ref{sec:frames}, $n$ will be a sequence index.

We choose an embedded one-holed torus in the closed surface and based generators $a,b$ for its fundamental group.  We use the presentation
$$
 \pi_1\Sigma_g=
 \left\langle a_1,b_1,\ldots,a_g,b_g\ \middle|\
 \prod_{j=1}^g[a_j,b_j]=1\right\rangle,
 \qquad (a_1,b_1)=(a,b),
$$
where $[A,B]=ABA^{-1}B^{-1}$.  Write
$$
 A=\rho(a),\qquad B=\rho(b),\qquad
 x=\tr A,\quad y=\tr B,\quad z=\tr(AB),\qquad J=(x,y,z).
$$
We choose the directions of two Dehn twists so that their based representatives act by
\begin{equation}
 F:(A,B)\longmapsto(A,BA),\qquad
 G:(A,B)\longmapsto(AB,B).
 \label{eq:geom-based-twists}
\end{equation}
Both substitutions preserve $[A,B]$ exactly.  They therefore define mapping classes supported on the one-holed torus, acting as the identity on all the other handle matrices.  We put
$$
 f=F^4,\qquad q=G^4.
$$
If $x=0$, then $A^2=-1$ and $f$ fixes the full representation.  Likewise, $q$ fixes the full representation whenever $y=0$.  In particular, both maps fix the full locus $x=y=0$ pointwise.  This assertion concerns the closed-surface character variety, rather than only its restriction to the one-holed torus.

\begin{lemma}
\label{geom:submersion}
For every $g\geq2$, the trace origin $J=0$ has a completion $p_0\in M_g$ at which $J:M_g\longrightarrow\RR^3$ is a real-analytic submersion. The representation on the complementary subsurface can be chosen irreducible.  Consequently, a neighborhood of $p_0$ admits real-analytic coordinates $(s,J)$, with $s\in\RR^{6g-9}$, and these coordinates and the maps $f^{\pm1},q^{\pm1}$ have a fixed holomorphic extension to a neighborhood in $\CC^{6g-6}$.
\end{lemma}

\begin{proof}
We identify $\SU_2$ with the unit quaternions and its Lie algebra with the imaginary quaternions.  Take $(A_1,B_1)=(i,j)$ and $(A_2,B_2)=(i,j)$, and take identity matrices on every further handle. The first two commutators are both $-1$, so this is a representation of the closed surface group.  Both the full image and the complementary image contain $i$ and $j$; their centralizers in $\SU_2$ are therefore $\{\pm1\}$.  In particular, both representations are irreducible.

We record the relevant differentials explicitly.  At an anticommuting pair $(A,B)=(i,j)$, vary the pair as
$$
 A(t)=\exp(tu)i,\qquad B(t)=\exp(tv)j,
 \qquad
 u=u_1i+u_2j+u_3k,\quad v=v_1i+v_2j+v_3k.
$$
Since the trace of a quaternion is twice its real part, we obtain
\begin{equation}
 \dot x=-2u_1,\qquad \dot y=-2v_2,
 \qquad \dot z=2(-u_3+v_3).
 \label{eq:geom-trace-differential}
\end{equation}
Thus the three trace differentials are independent.  If $K(A,B)=ABA^{-1}B^{-1}$, its right-trivialized differential is
$$
 \dot K K^{-1}
  =(1-\operatorname{Ad}_B)u+(\operatorname{Ad}_A-1)v
  =2u_1i-2v_2j+2(u_3-v_3)k.
$$
Here we used that $ABA^{-1}=-B$ and that $K=-1$ is central. This differential is surjective onto $\mathfrak{su}_2$.

The same computation applies to the second handle.  An arbitrary first-handle variation can therefore be supplemented by a second-handle variation so that the derivative of the closed-surface relation vanishes.  In particular, every value of the three differentials in \eqref{eq:geom-trace-differential} occurs on the tangent space to the closed representation variety.  The relation map is a submersion here, and simultaneous conjugation is free after dividing by its central kernel.  Its local quotient is consequently a smooth real-analytic manifold of dimension $6g-6$.  The trace functions are conjugation invariant, so their differential remains surjective on this quotient. The real-analytic submersion theorem now gives the stated coordinates. After shrinking the chart, their complexifications and those of the finitely many maps $f^{\pm1},q^{\pm1}$ are defined on fixed complex neighborhoods.
\end{proof}

The trace substitutions associated to \eqref{eq:geom-based-twists} are
$$
 F(x,y,z)=(x,z,xz-y),\qquad
 G(x,y,z)=(z,y,yz-x).
$$
Iteration, or the Cayley--Hamilton identity
$$
 A^4=(x^3-2x)A+(1-x^2)1,
$$
gives
\begin{align}
 f(x,y,z)
 &=\bigl(x,(1-x^2)y+(x^3-2x)z,
             (2x-x^3)y+(1-3x^2+x^4)z\bigr),
 \label{eq:geom-trace-f}\\
 q(x,y,z)
 &=\bigl((1-y^2)x+(y^3-2y)z,y,
             (2y-y^3)x+(1-3y^2+y^4)z\bigr).
 \label{eq:geom-trace-g}
\end{align}
In these equations only the trace components of the full maps are displayed.  They depend on $J$ alone.

\begin{lemma}[Uniform scaling]
\label{geom:scaled}
In the chart of Lemma~\ref{geom:submersion}, set
$$
 \Psi_r(s,j)=(s,rj),\qquad j=(\xi,\eta,\zeta),\qquad 0<r<r_0.
$$
There are fixed nested complex polydiscs and a constant $C$, independent of sufficiently small $r$, such that the conjugated maps
$$
 f_r=\Psi_r^{-1}f\Psi_r,\qquad
 q_r=\Psi_r^{-1}q\Psi_r
$$
and their inverses are defined on the larger polydisc and have displacement at most $Cr$ there.  On any fixed smaller polydisc, the same $O(r)$ estimate holds in each fixed holomorphic derivative norm.
\end{lemma}

\begin{proof}
The full maps $f,q$ fix $J=0$ pointwise.  Their tangential components therefore satisfy $f_s-s=O(J)$ and $q_s-s=O(J)$ on a fixed complex neighborhood.  Equations~\eqref{eq:geom-trace-f} and \eqref{eq:geom-trace-g} give
$$
 f_J-J=O(J^2),\qquad q_J-J=O(J^2).
$$
The same assertions hold for the inverses: they also fix $J=0$ pointwise, and their trace maps have identity linear part at $J=0$. After substituting $J=rj$, the tangential displacement is $O(r)$; dividing the trace displacement by $r$ gives another $O(r)$ term. All constants are uniform on fixed polydiscs.  We choose these polydiscs with positive margins in the original chart and then take $r_0$ sufficiently small to ensure all required maps are defined. The derivative estimates follow from Cauchy's inequalities on a fixed smaller polydisc.
\end{proof}

\section{The twist circle and the controlled nonzero coefficient}
\label{sec:geometry-jets}

We now specify the normalization of the Goldman form chosen in Section~\ref{prelim:symplectic}:
\begin{equation}
 \{x,y\}=z-\frac{xy}{2},\qquad
 \{y,z\}=x-\frac{yz}{2},\qquad
 \{z,x\}=y-\frac{xz}{2}.
 \label{eq:geom-poisson}
\end{equation}
We retain the convention $\iota_{X_u}\omega=du$ and $\{u,v\}=X_v(u)$ from Section~\ref{prelim:symplectic}. The Hamiltonian twist description is standard; see \cite{Goldman97,GX}.  We give the exact normalization used here because its constants enter the derivative calculation.

Put
\begin{equation}
 I=2\arcsin(x/2),\qquad
 \sigma(x)=\sqrt{1-x^2/4},\qquad
 Y=-X_I=-\frac{X_x}{\sigma(x)}.
 \label{eq:geom-I-Y}
\end{equation}
Here $I=\pi-2I_a$, where $I_a=\arccos(x/2)$ is the angle function used earlier. Thus $Y=2X_{I_a}$ and $\iota_Y\omega=-dI$. Near $x=0$ the square root is the analytic branch equal to $1$ at the origin.  If
$$
 K_A=\frac{A-(x/2)1}{\sigma(x)},
$$
then $K_A^2=-1$.  The flow of $Y$ has the based-representation formula
\begin{equation}
 \Phi_Y^t:(A,B)\longmapsto(A,B\exp(tK_A)),
 \label{eq:geom-circle-flow}
\end{equation}
with all complementary handle matrices unchanged. Indeed, cut along $a$, taking $B$ as the stable letter. The two boundary holonomies are represented up to orientation by $A$ and $BAB^{-1}$. The gluing description of the twist flow \cite[Section~4]{GX} fixes the cut-surface representation and multiplies $B$ on the right by a one-parameter subgroup centralizing $A$. To check the speed, the derivative of $y$ for $B\exp(tK_A)$ at zero is $(z-xy/2)/\sigma(x)$. By \eqref{eq:geom-poisson} and \eqref{eq:geom-I-Y} this is $Yy$. Thus the two vector fields agree wherever this derivative is nonzero, and hence everywhere in the chart by continuity. In particular the flow has period $2\pi$.  Since
$$
 A=\exp\bigl(\arccos(x/2)K_A\bigr),\qquad
 4\arccos(x/2)=2\pi-4\arcsin(x/2),
$$
we have the exact identity on full representations
\begin{equation}
 T:=f=\Phi_Y^{-2I}.
 \label{eq:geom-T}
\end{equation}

The circle action is free near the entire orbit of $p_0$.  To see this, we restrict to a neighborhood where the complementary representation remains irreducible.  If \eqref{eq:geom-circle-flow} returns the full character, a conjugating matrix must centralize that complementary representation, and hence must be central.  It follows that $\exp(tK_A)=1$, or $t\in2\pi\mathbb Z$.  This also shows directly that $Y(p_0)\ne0$.  Its three trace components vanish at $J=0$, so its $s$-component is nonzero there.

We may therefore choose a fixed circle tube about the orbit of $p_0$ and coordinates $(I,\theta,w)$ on it, with $\theta$ modulo $2\pi$, such that $Y=\partial_\theta$.  The function $I$ is one of the transverse coordinates, since $dI\ne0$ and $YI=0$.  Equation~\eqref{eq:geom-T} then reads
\begin{equation}
 T(I,\theta,w)=(I,\theta-2I,w).
 \label{eq:geom-shear}
\end{equation}
Here a circle tube means a trivialization of the free circle action over a sufficiently small transverse base.  We use only a local $\theta$-patch for estimates on the small words, while \eqref{eq:geom-shear} holds on the full tube.

\begin{lemma}[Uniform scaled flowboxes]
\label{geom:flowbox}
After shrinking the preceding neighborhoods, the scaled vector fields
$$
 Y_r(s,j)=\bigl(Y_s(s,rj),r^{-1}Y_J(rj)\bigr)
$$
extend real-analytically, with a fixed holomorphic extension, to $r=0$. They are uniformly nonzero near $(s,j)=0$ and admit flowboxes with uniform coordinate and inverse-coordinate bounds.

More precisely, there are constants $a_0,r_0,\eta>0$ with the following property.  For $0<a<a_0$ and $0<r<r_0$, let $Q_a$ be the real cube of radius $a$ in the scaled $(s,j)$ coordinates.  Inside $\Psi_r(Q_a)$ there are two nested local flowbox patches, with the smaller one compactly contained in the larger one, both lying in the fixed physical circle tube above.  The smaller patch has Goldman measure at least $\eta\,\mu(\Psi_r(Q_a))$.  In particular, the relative-volume constant $\eta$ can be fixed before either $r$ or the sufficiently small cube radius $a$ is chosen.
\end{lemma}

\begin{proof}
The trace formulas for $Y$ are
$$
 Yx=0,\qquad
 Yy=\frac{z-xy/2}{\sigma(x)},\qquad
 Yz=\frac{-y+xz/2}{\sigma(x)}.
$$
Thus $Y_J=O(J)$, and $r^{-1}Y_J(rj)$ has an analytic extension to $r=0$.  The tangential component $Y_s(s,rj)$ plainly has such an extension as well.  At $(s,j)=(0,0)$ its value is independent of $r$ and is nonzero.  After a fixed linear change of the $s$ coordinates, we may assume that its first component is bounded away from zero throughout a fixed neighborhood, uniformly for $0\leq r\leq r_0$.

Use the fixed transversal $s_1=0$.  Flowing this transversal by $Y_r$ gives a family of analytic flowbox maps.  Their differentials at the origin are uniformly invertible, and the maps and their derivatives are uniformly bounded on a common neighborhood.  The analytic inverse function theorem therefore gives common domains and uniform bounds for their inverses.  Equivalently, these maps are obtained from the fixed physical flow \eqref{eq:geom-circle-flow} by scaling its trace coordinates.  The circle parameter is the same physical $\theta$ for every $r$.  On the transversal, we can replace $\xi=x/r$ by $I/r$, since
$$
 \frac{2}{r}\arcsin(r\xi/2)=\xi+O(r^2\xi^3)
$$
is an analytic coordinate change with uniformly bounded inverse.

Uniform bounds for these coordinate maps imply that two concentric flowbox boxes of radii comparable to $a$ have images compactly nested inside $Q_a$, after choosing their fixed proportionality constants sufficiently small.  Their volumes are comparable to the volume of $Q_a$, with constants independent of $r$ and $a$.  Finally, the Goldman volume in the physical chart has a positive analytic density $v(s,J)$.  Its pullback by $\Psi_r$ is
$$
 r^3v(s,rj)\,ds\,dj,
$$
and $v(s,rj)$ is bounded above and below by positive constants on the fixed neighborhood.  This proves the asserted uniform comparison for Goldman measure.  Shrinking $a_0$ also places all the patches in the fixed physical circle tube.
\end{proof}

We next construct the words that will supply the transverse derivative.  We continue to use $[u,v]=uvu^{-1}v^{-1}$ and set
\begin{equation}
 A_0=[f,q],\qquad B_0=[f,A_0],\qquad C_0=[q,A_0],
 \label{eq:geom-triple-initial}
\end{equation}
followed by
\begin{equation}
 A_{n+1}=[B_n,C_n],\qquad
 B_{n+1}=[C_n,A_n],\qquad
 C_{n+1}=[A_n,B_n].
 \label{eq:geom-triple-recursion}
\end{equation}
Every word in these formulas fixes $x=y=0$ pointwise on the full character variety.

For such a word $h$, let $\mathcal D h(z)$ denote the $2\times2$ Jacobian of its $(x,y)$ trace components in the $(x,y)$ directions at $(0,0,z)$.  This notation does not denote its full tangent derivative. The trace maps fix the axis, and their full trace Jacobians have the block form $\operatorname{diag}(\mathcal D h(z),1)$ there.  Consequently $\mathcal D$ is multiplicative on the subgroup under consideration. Equations~\eqref{eq:geom-trace-f}--\eqref{eq:geom-trace-g} give
\begin{equation}
 \mathcal D f(z)=
 \begin{pmatrix}1&0\\-2z&1\end{pmatrix},\qquad
 \mathcal D q(z)=
 \begin{pmatrix}1&-2z\\0&1\end{pmatrix}.
 \label{eq:geom-normal-matrices}
\end{equation}

\begin{lemma}[A controlled transverse jet]
\label{geom:jet}
Define
$$
 \nu_n=\frac{8\cdot2^n-2(-1)^n}{3},\qquad
 k_n=\frac{8\cdot2^n+(-1)^n}{3},\qquad
 b_n=4\cdot2^n+\frac{(-1)^n-1}{2},
$$
and select
$$
 h_n=\begin{cases}C_n,&n\text{ even},\\B_n,&n\text{ odd}.
 \end{cases}
$$
Then
\begin{equation}
 \partial_y(x\circ h_n)(0,0,z)
   =-2^{b_n}z^{k_n}+O(z^{k_n+1}).
 \label{eq:geom-off-diagonal}
\end{equation}
For the scalar
\begin{equation}
 \beta_n=Y(I\circ h_n-I)
         =\partial_\theta(h_n^I-I)
 \label{eq:geom-beta-definition}
\end{equation}
we have the exact axis identity
\begin{equation}
 \beta_n(s,0,0,z)
    =z\,\partial_y(x\circ h_n)(0,0,z)
    =-2^{b_n}z^{k_n+1}+O(z^{k_n+2}).
 \label{eq:geom-beta-axis}
\end{equation}
In particular, the coefficient of $\zeta^{k_n+1}$ in $r^{-(k_n+1)}\beta_n(s,0,0,r\zeta)$ is exactly $-2^{b_n}$.
\end{lemma}

\begin{proof}
Write
$$
 E_+=\begin{pmatrix}0&1\\0&0\end{pmatrix},\qquad
 E_-=\begin{pmatrix}0&0\\1&0\end{pmatrix},\qquad
 H=[E_+,E_-]=\begin{pmatrix}1&0\\0&-1\end{pmatrix}.
$$
For matrix germs $P(z)=1+z^pP_0+O(z^{p+1})$ and $Q(z)=1+z^qQ_0+O(z^{q+1})$, with $p,q\geq1$, direct multiplication gives
$$
 [P(z),Q(z)]=1+z^{p+q}[P_0,Q_0]+O(z^{p+q+1}).
$$
Applying this to \eqref{eq:geom-normal-matrices} yields
$$
 \mathcal D A_0=1-4z^2H+O(z^3),\quad
 \mathcal D B_0=1+16z^3E_-+O(z^4),\quad
 \mathcal D C_0=1-16z^3E_++O(z^4).
$$
The identities
$$
 [H,E_+]=2E_+,\qquad [H,E_-]=-2E_-,\qquad [E_+,E_-]=H
$$
show inductively that the leading coefficients never vanish. The leading order of $A_n$ is $\nu_n$, and those of $B_n,C_n$ are $k_n$, because their recurrences are
$$
 \nu_{n+1}=2k_n,\qquad k_{n+1}=\nu_n+k_n,
 \qquad (\nu_0,k_0)=(2,3).
$$
Solving these recurrences gives the displayed formulas for $\nu_n,k_n$.

For completeness, put
$$
 a_n=4\cdot2^n-(-1)^n-1,
$$
and let $E_-^{(n)}=E_-$ for even $n$ and $E_-^{(n)}=E_+$ for odd $n$; define $E_+^{(n)}$ with the opposite parity.  The full leading terms are
\begin{align*}
 \mathcal D A_n
   &=1+(-1)^{n+1}2^{a_n}z^{\nu_n}H+O(z^{\nu_n+1}),\\
 \mathcal D B_n
   &=1+(-1)^n2^{b_n}z^{k_n}E_-^{(n)}+O(z^{k_n+1}),\\
 \mathcal D C_n
   &=1+(-1)^{n+1}2^{b_n}z^{k_n}E_+^{(n)}+O(z^{k_n+1}).
\end{align*}
Indeed, the magnitudes satisfy
$$
 a_{n+1}=2b_n,\qquad b_{n+1}=a_n+b_n+1,
 \qquad (a_0,b_0)=(2,4),
$$
and the bracket identities give the signs and alternating triangular types just stated.  Our choice of $h_n$ always selects the upper triangular leading term with negative coefficient.  This proves \eqref{eq:geom-off-diagonal}.

Finally, $I\circ h_n$ is a function of the three traces alone, because this is true for every word in $f,q$.  On the fixed axis,
$$
 I'(0)=1,\qquad Yx=0,\qquad Yy=z,\qquad Yz=0.
$$
The chain rule therefore gives the first equality in \eqref{eq:geom-beta-axis} exactly.  Although $Y$ has nonzero tangential components in the full character variety, these contribute nothing to a function of $J$ alone.  The remaining assertions follow from \eqref{eq:geom-off-diagonal} and the substitution $z=r\zeta$.
\end{proof}

\section{Analytic bounds and a transverse estimate}
\label{sec:analytic-commutators}

We retain the handle maps and the commutator words of Lemmas~\ref{geom:scaled} and~\ref{geom:jet}. This section supplies uniform domains for those words and converts their nonzero transverse coefficient into a lower bound on a set of fixed positive measure. The constants in the scaled analytic estimates are chosen before the trace scale $r$ is fixed.

\subsection{A commutator estimate with domains}

For $R>0$, let
$$
 D_R=\{z\in\CC^d:\max_j|z_j|<R\}.
$$
We use the maximum norm for vectors. If a holomorphic local diffeomorphism $u$ and its inverse are defined on $D_R$, set
$$
 e_R(u)=\max\left\{
 \sup_{D_R}|u-\Id|,\ \sup_{D_R}|u^{-1}-\Id|
 \right\}.
$$
The inverse here is the specified inverse germ, with the indicated holomorphic representative. All maps used below fix the origin, and the inverse identities hold as identities of germs there. We shall use these identities only on connected inner polydiscs on which the indicated compositions are defined. The identity theorem then applies.

\begin{lemma}\label{analytic:commutator}
There is a constant $C_d$ with the following property. Suppose that $0<\delta\le\min\{1,R\}$, that $u,v$ fix the origin and are holomorphic together with their inverse germs on $D_R$, and that
$$
 a=e_R(u)\le\delta/8,\qquad
 b=e_R(v)\le\delta/8.
$$
Then $[u,v]=uvu^{-1}v^{-1}$ and its inverse are defined on $D_{R-\delta}$, and
\begin{equation}\label{analytic:eq:commutator}
 e_{R-\delta}([u,v])\le C_d\delta^{-1}ab
 \le C_d\delta^{-2}ab.
\end{equation}
\end{lemma}

\begin{proof}
Write $u=\Id+A$ and $v=\Id+B$. On $D_{R-\delta/2}$, the Cauchy estimate in each coordinate gives
$$
 \|DA\|_{\infty\to\infty}\le 2d a/\delta,
 \qquad
 \|DB\|_{\infty\to\infty}\le 2d b/\delta.
$$
If $z\in D_{R-\delta}$, every intermediate point in $uvu^{-1}v^{-1}(z)$ is at distance at most $2(a+b)\le\delta/2$ from $z$. The same estimate applies to $vuu^{-1}v^{-1}$, which therefore agrees with the identity on this polydisc. Put $w=u^{-1}v^{-1}(z)$. Then $w\in D_{R-3\delta/4}$, and the segments from $w$ to $u(w)$ and to $v(w)$ lie in $D_{R-\delta/2}$. Consequently
\begin{align*}
 |u(v(w))-v(u(w))|
 &=|A(w+B(w))-A(w)-B(w+A(w))+B(w)|\\
 &\le 4d\delta^{-1}ab.
\end{align*}
Since $vuu^{-1}v^{-1}(z)=z$, this bounds the displacement of $[u,v]$. Interchanging $u$ and $v$ gives the same bound for $[u,v]^{-1}=[v,u]$. The final inequality uses $\delta\le1$.
\end{proof}

\begin{proposition}\label{analytic:common-domain}
There are a fixed complex polydisc in the scaled coordinates $(s,j)$, constants $L,C>0$, and $r_*>0$ such that the words $A_n,B_n,C_n$, together with their inverses, are defined there for every $n\ge0$ and $0<r<r_*$. Their scaled displacements satisfy
\begin{equation}\label{analytic:eq:scaled-words}
 e(A_n)\le r^{k_A(n)}e^{L2^n},\qquad
 e(B_n),e(C_n)\le r^{k_B(n)}e^{L2^n},
\end{equation}
where
\begin{equation}\label{analytic:eq:orders}
 k_A(n)=\frac{8\cdot2^n-2(-1)^n}{3},\qquad
 k_B(n)=k_C(n)=\frac{8\cdot2^n+(-1)^n}{3}.
\end{equation}
On a smaller fixed scaled polydisc, the selected word $h_n$ of Lemma~\ref{geom:jet} satisfies the physical-coordinate estimate
\begin{equation}\label{analytic:eq:physical-c2}
 \|h_n-\Id\|_{C^2}
 +\|h_n^{-1}-\Id\|_{C^2}
 \le C r^{k_n-2}e^{L2^n},\qquad k_n=k_B(n).
\end{equation}
The constants in these estimates are independent of $r$ and $n$.
\end{proposition}

\begin{proof}
After a fixed change of radii, Lemma~\ref{geom:scaled} supplies representatives of $f_r,q_r$ and their inverses on $D_2$ with displacement at most $C_0r$. Spend a fixed domain margin in each of the three initial commutators. Lemma~\ref{analytic:commutator} then gives, on a common polydisc $D_{R_0}$,
$$
 e_{R_0}(A_0)\le K_*r^2,\qquad
 e_{R_0}(B_0),e_{R_0}(C_0)\le K_*r^3,
$$
where $K_*\ge1$ is independent of $r$. We take $r$ small enough for these finitely many applications of the lemma.

Choose $\delta_*>0$ such that
$$
 \sum_{n\ge0}\delta_n<R_0/4,
 \qquad \delta_n=\frac{\delta_*}{(n+1)^2},
 \qquad \delta_n\le1,
$$
and put $R_{n+1}=R_n-\delta_n$. In particular, $R_\infty=\lim_nR_n>0$. Enlarge $C_d$ if necessary so that $K_n=C_d\delta_n^{-2}\ge1$, and define
$$
 L_0=\log K_*,\qquad L_{n+1}=2L_n+\log K_n.
$$
The convergent series
$$
 L=L_0+\sum_{n\ge0}2^{-n-1}\log K_n
$$
gives $L_n\le L2^n$. The order triples start at $(2,3,3)$ and satisfy
$$
 (k_A(n+1),k_B(n+1),k_C(n+1))
 =(k_B(n)+k_C(n),k_C(n)+k_A(n),k_A(n)+k_B(n)).
$$
Solving this recurrence gives \eqref{analytic:eq:orders}.

For completeness, we arrange the smallness hypotheses before inducting. All three orders are at least $2\cdot2^n$. Thus every proposed bound $r^{k_i(n)}e^{L_n}$ is at most $(r^2e^L)^{2^n}$. Choose $r_*>0$ so small that, for $r<r_*$,
$$
 (r^2e^L)^{2^n}\le\delta_n/8\qquad(n\ge0).
$$
Such a choice exists because
$$
 \inf_{n\ge0}(\delta_n/8)^{1/2^n}>0.
$$
Starting with the initial estimates, the commutator lemma now applies on $D_{R_n}$ at every stage. Its bound is precisely the multiplication of the two inductive majorants followed by multiplication by $K_n$. This proves
$$
 e_{R_n}(A_n)\le r^{k_A(n)}e^{L_n},\qquad
 e_{R_n}(B_n),e_{R_n}(C_n)\le r^{k_B(n)}e^{L_n}.
$$
It also proves that the words and their inverses are defined on the common domain $D_{R_\infty}$. This establishes \eqref{analytic:eq:scaled-words} without an inductive domain assumption left to verify.

Reserve a further fixed margin inside $D_{R_\infty}$. Cauchy's estimate bounds the first two scaled derivatives of each displacement by a constant times its supremum on the larger domain. The coordinate change from scaled to physical variables is
$$
 S_r(s,j)=(s,rj).
$$
Its inverse costs at most $r^{-1}$ per derivative, while $S_r$ itself has bounded operator norm for $r\le1$. Conjugating a displacement by $S_r$ therefore costs at most $r^{-2}$ in $C^2$. This proves \eqref{analytic:eq:physical-c2}. A further fixed analytic change of physical coordinates changes only the multiplicative constant, after another fixed restriction of the domain.
\end{proof}

\subsection{From one coefficient to a set of positive measure}

We give the quantitative statement with its choices of constants. Lebesgue measure on a real cube is denoted by $|\cdot|$; all suprema over measurable sets may be read as essential suprema.

\begin{lemma}\label{analytic:coefficient-measure}
Fix an integer $m\ge1$, constants $K,L\ge1$, and $0<\eta\le1$. There are $a\in(0,1/4)$ and $L'>0$ with the following property. Let $Q\ge1$, and let $G$ be holomorphic on the unit polydisc in $\CC^m$, with
$$
 \sup|G|\le e^{LQ}.
$$
Suppose that one Taylor coefficient $c_\alpha$ at the origin satisfies
$$
 |\alpha|\le KQ,\qquad |c_\alpha|\ge e^{-LQ}.
$$
Put $\mathcal Q_a=[-a,a]^m$. For every measurable $\Omega\subset\mathcal Q_a$ with $|\Omega|\ge\eta|\mathcal Q_a|$, we have
\begin{equation}\label{analytic:eq:coefficient-measure}
 \left|\{x\in\Omega:|G(x)|\ge e^{-L'Q}\}\right|
 \ge\frac12|\Omega|.
\end{equation}
The constants depend only on $m,K,L,\eta$. We may additionally require $a$ to lie below any prescribed positive upper bound; the constants may then depend on that upper bound as well.
\end{lemma}

\begin{proof}
We first record the two polynomial estimates used in the proof. If a polynomial $P$ has total degree at most $D\ge1$, its coefficient $p_\alpha$ satisfies
\begin{equation}\label{analytic:eq:polynomial-coefficient}
 |p_\alpha|a^{|\alpha|}
 \le A_m^D\sup_{\mathcal Q_a}|P|
\end{equation}
for a constant $A_m\ge1$ depending only on $m$. To see this, expand $P(ax)$ in the tensor Chebyshev basis on $[-1,1]^m$. Each Chebyshev coefficient has modulus at most $2^m\sup_{\mathcal Q_a}|P|$. Only multi-indices of total degree at most $D$ occur. The sum of the absolute monomial coefficients of the Chebyshev polynomial $T_j$ is at most $3^j$, as follows inductively from $T_{j+1}=2xT_j-T_{j-1}$. There are at most $(D+1)^m$ tensor terms. Thus each monomial coefficient is at most $2^m(D+1)^m3^D\sup|P|$, which is bounded by $A_m^D\sup|P|$ after choosing $A_m$ once.

We also use the polynomial Remez inequality on a cube: if $E\subset\mathcal Q_a$ has relative measure at least $\lambda>0$, then
\begin{equation}\label{analytic:eq:polynomial-remez}
 \sup_{\mathcal Q_a}|P|
 \le R_m(\lambda)^D\sup_E|P|,
 \qquad R_m(\lambda)=4m/\lambda.
\end{equation}
This is the convex-body polynomial Remez inequality; the displayed constant follows from its Chebyshev form. We use the formulation recorded in \cite[arXiv version, (1.2)]{BrudnyiLocal1999}; see also \cite[(1.4)]{Brudnyi1999} for the corresponding ball formulation. The complex-coefficient version follows from the real one: multiply $P$ by a complex number of modulus one so that its real part attains $\sup_{\mathcal Q_a}|P|$ at a point where $|P|$ is maximal, and apply the real inequality to that real part.

Set $\lambda=\eta/2$ and
$$
 C_*=A_mR_m(\lambda).
$$
We now choose $a$ so small that $a<1/4$ and $\vartheta=2aC_*<1$. Let $B_m\ge1$ be a dimensional constant such that the Taylor tail after total degree $D$ obeys
\begin{equation}\label{analytic:eq:taylor-tail}
 \sup_{\mathcal Q_a}|G-P_D|
 \le B_m e^{LQ}(2a)^D.
\end{equation}
Indeed, Cauchy's estimate bounds every Taylor coefficient by $e^{LQ}$, and the number of monomials of degree $j$ is $\binom{j+m-1}{m-1}\le C_m2^j$; summing the resulting geometric series proves \eqref{analytic:eq:taylor-tail}.

Choose $N\ge K+1$ so large that
\begin{equation}\label{analytic:eq:choice-N}
 N\log(1/\vartheta)
 \ge 2L+K\log(1/a)+\log(4B_m)+1,
\end{equation}
and take $D=\lceil NQ\rceil$. In particular $D\ge|\alpha|$, so $P_D$ has the specified coefficient $c_\alpha$. For every $E\subset\mathcal Q_a$ of relative measure at least $\lambda$, \eqref{analytic:eq:polynomial-coefficient} and \eqref{analytic:eq:polynomial-remez} give
\begin{equation}\label{analytic:eq:polynomial-lower}
 \sup_E|P_D|
 \ge e^{-LQ}a^{KQ}C_*^{-D}=:S_Q.
\end{equation}
The ratio of the upper bound in \eqref{analytic:eq:taylor-tail} to $S_Q$ is at most
$$
 B_m\exp\bigl((2L+K\log(1/a))Q\bigr)\vartheta^D
 \le\frac14,
$$
by \eqref{analytic:eq:choice-N}, since $Q\ge1$. Consequently
$$
 \sup_E|G|\ge\frac34 S_Q.
$$
As $D\le(N+1)Q$, we have $S_Q\ge e^{-C_1Q}$, where
$$
 C_1=L+K\log(1/a)+(N+1)\log C_*.
$$
Fix $L'=C_1+\log4$. We have proved that every such $E$ satisfies
$$
 \sup_E|G|\ge\frac34e^{-C_1Q}>e^{-L'Q}.
$$
If the subset of $\Omega$ on which $|G|<e^{-L'Q}$ had measure at least $|\Omega|/2$, it would be an admissible set $E$ and would contradict this inequality. This proves \eqref{analytic:eq:coefficient-measure}.
\end{proof}

\subsection{Application to the handle words}

Let $I,Y,T$ and the transverse scalar $\beta_n$ be those of Lemma~\ref{geom:jet}. Thus $Y=-X_I$, the twist has the expression
$$
 T(I,\theta,w)=(I,\theta+cI,w),\qquad c\ne0,
$$
and
$$
 \beta_n=Y(I\circ h_n-I)
 =\partial_\theta(h_n^I-I).
$$

\begin{lemma}\label{analytic:transverse-holomorphic}
On a fixed smaller scaled complex domain,
\begin{equation}\label{analytic:eq:beta-upper}
 \sup|\beta_n(s,rj)|\le
 C r^{k_n+1}e^{L2^n}.
\end{equation}
After division by $r^{k_n+1}$, these functions have a Taylor coefficient of order $k_n+1=O(2^n)$ whose modulus is at least $e^{-L_12^n}$, for a constant $L_1$ independent of small $r$.
\end{lemma}

\begin{proof}
The trace components of $h_n$ depend only on $J$. The scaled displacement estimate \eqref{analytic:eq:scaled-words} therefore implies a physical trace displacement of size at most $r^{k_n+1}e^{L2^n}$. Since $I=2\arcsin(x/2)$ has uniformly bounded holomorphic derivatives near the trace origin,
$$
 \sup|(I\circ h_n-I)(s,rj)|
 \le C r^{k_n+1}e^{L2^n}.
$$
This function also depends only on $j$. By Lemma~\ref{geom:flowbox}, the trace components $Y_J$ vanish to first order at $J=0$, so $r^{-1}Y_J(rj)$ is uniformly bounded and holomorphic on the scaled domain. Applying Cauchy's estimate with a fixed remaining margin to the preceding display gives \eqref{analytic:eq:beta-upper}.

The coefficient assertion is exactly the axis computation in Lemma~\ref{geom:jet}:
$$
 \beta_n(s_0,0,0,z)
 =-2^{b_n}z^{k_n+1}+O(z^{k_n+2}).
$$
Replacing $z$ by $rj_z$ and dividing by $r^{k_n+1}$ leaves the coefficient $-2^{b_n}$. A fixed normalization of the complex polydisc changes a coefficient of order $k_n+1$ by a fixed number to that power. Since both $k_n+1$ and $b_n$ are $O(2^n)$, the asserted exponential lower bound is unchanged after such a normalization.
\end{proof}

We make explicit the order of the remaining choices. The uniform flowbox assertion in Lemma~\ref{geom:flowbox} gives a number $\eta>0$ such that a patch of a local circle tube occupies at least an $\eta$ fraction of each sufficiently small scaled real cube under consideration. This fraction is independent of $r$ and of the sufficiently small cube radius. The uniform upper and lower bounds for the physical Goldman density allow us to decrease $\eta$ once and interpret this fraction in scaled Lebesgue measure. One first fixes $\eta$ and the constants in Lemma~\ref{analytic:coefficient-measure}, and then chooses its cube radius $a$ below the fixed geometric radius allowed by Lemma~\ref{geom:flowbox}. In particular, shrinking the cube in that lemma does not require a new Remez fraction. The flowbox assertion follows from the analytic extension of
$$
 \widetilde Y_r(s,j)=
 \bigl(Y_s(s,rj),r^{-1}Y_J(rj)\bigr)
$$
to $r=0$ and its nonzero $s$-component there. Uniform flowbox charts and their inverses have bounded derivatives. This also permits the tube patch to be chosen with its closure inside a slightly larger patch in the common domain of the words.

\begin{proposition}\label{analytic:nonflatness}
There are a fixed local patch $U$ of a free twist circle tube, a compact inner rectangle $U_0\Subset U$, a constant $\delta>0$, and mapping classes $h_n$ such that, in the fixed circle coordinates on $U$, one can choose numbers $\varepsilon_n\to0$ satisfying
\begin{align}
 \|h_n-\Id\|_{C^2(U)}&\le\varepsilon_n,
 \label{analytic:eq:epsilon}\\
 \mu\{p\in U_0:|\partial_\theta(h_n^I-I)(p)|
       \ge10\varepsilon_n^{5/4}\}&\ge\delta
 \qquad\text{for all sufficiently large }n.
 \label{analytic:eq:nonflatness}
\end{align}
The maps and their inverses are defined on a neighborhood of $\overline U$. Moreover, there is an open neighborhood $V^+$ of $p_0$ in the same tube on which
\begin{equation}\label{eq:smaller-scale}
 \|h_n^{\pm1}-\Id\|_{C^2(V^+)}=o(\varepsilon_n^{5/4}).
\end{equation}
\end{proposition}

\begin{proof}
Apply Lemma~\ref{analytic:coefficient-measure} with $Q=2^n$ to
$$
 G_{n,r}(s,j)=r^{-k_n-1}\beta_n(s,rj),
$$
using Lemma~\ref{analytic:transverse-holomorphic}. All constants in the coefficient lemma are independent of small $r$. Let $\Omega_r$ be the tube patch, in the scaled real cube, supplied by the preceding uniform flowbox assertion, using a closed inner rectangle with a margin on each side. The fixed proportions in that assertion can be decreased before applying the coefficient lemma. We obtain a constant $L'>0$ and a subset of at least half the relative volume of $\Omega_r$ on which
\begin{equation}\label{analytic:eq:beta-lower}
 |\beta_n|\ge r^{k_n+1}e^{-L'2^n}.
\end{equation}
The symplectic volume has a positive analytic density in the physical trace chart. That density is bounded above and below on a fixed smaller neighborhood of the completed quaternionic representation. Passing from scaled to physical coordinates multiplies coordinate volume by $r^3$. Thus, for every fixed $r>0$, the sets in \eqref{analytic:eq:beta-lower} have symplectic measure bounded below by a positive constant $\delta_r$ independent of $n$.

On a slightly larger tube patch, Proposition~\ref{analytic:common-domain} and the fixed analytic coordinate changes give
$$
 \|h_n-\Id\|_{C^2}\le
 C_r r^{k_n}e^{L2^n}.
$$
Here $C_r$ is independent of $n$; in physical trace coordinates we may take $C_r=Cr^{-2}$. Define
$$
 \varepsilon_n=C_r r^{k_n}e^{L2^n}.
$$
We have
\begin{equation}\label{analytic:eq:separation}
 \log\frac{r^{k_n+1}e^{-L'2^n}}{\varepsilon_n^{5/4}}
 =(1-k_n/4)\log r
 -(L'+5L/4)2^n-\frac54\log C_r.
\end{equation}
Because $k_n/2^n\to8/3$, we may now fix $0<r<r_*$ so small that
$$
 \frac23|\log r|>L'+\frac54L+1.
$$
With this fixed choice, \eqref{analytic:eq:separation} tends to $+\infty$. The same choice, or a further reduction of $r$, ensures $\varepsilon_n\to0$. It follows that the lower bound in \eqref{analytic:eq:beta-lower} is at least $10\varepsilon_n^{5/4}$ for all sufficiently large $n$. We fix the corresponding physical tube patches as $U_0\Subset U$ and set $\delta=\delta_r$. This proves \eqref{analytic:eq:epsilon} and \eqref{analytic:eq:nonflatness}.

Apply Proposition~\ref{analytic:common-domain} to the same words at a second fixed scale $0<r'<r^{5/4}$. On a neighborhood $V^+$ of $p_0$ in the tube this gives
$$
 \|h_n^{\pm1}-\Id\|_{C^2(V^+)}
 \le C_{r'}(r')^{k_n}e^{L2^n}.
$$
After division by $\varepsilon_n^{5/4}$ the right hand side becomes
$$
 \frac{C_{r'}}{C_r^{5/4}}
 \left(\frac{r'}{r^{5/4}}\right)^{k_n} e^{-L2^n/4},
$$
which tends to zero. This proves \eqref{eq:smaller-scale}.
\end{proof}

\section{Amplification by returns of a twist}
\label{returns:section}

We first isolate the local dynamical argument.  Let $(M,\omega)$ be a second-countable smooth symplectic manifold of dimension $d=2\ell\geq2$, with finite symplectic volume, and let $\mu$ be its normalized symplectic volume.  Let a countable group $\Gamma$ act on $M$ by smooth symplectic diffeomorphisms.  We use the following local configuration.  There is a circle tube
$$
 \mathcal V=J\times(\RR/2\pi\mathbb Z)\times W,
 \qquad p=(I,\theta,w),
$$
where $J\subset\RR$ and $W\subset\RR^{d-2}$ are open, such that $Y=\partial_\theta$ satisfies $\iota_Y\omega=-dI$. We assume that an element $T\in\Gamma$ acts throughout this tube by
\begin{equation}
 T(I,\theta,w)=(I,\theta+cI,w),\qquad c\neq0.
 \label{returns:twist}
\end{equation}
All powers of $T$ therefore preserve $\mathcal V$.  We fix a rectangular coordinate patch $U\subset\mathcal V$ in which $\theta$ has a real lift, and a compact rectangle $U_0\Subset U$ with nonempty interior.  All coordinate norms below refer to this one fixed patch.  The coordinates need not be Darboux coordinates.

Suppose that $h_n\in\Gamma$ and $\varepsilon_n>0$ satisfy
\begin{equation}
 \varepsilon_n\longrightarrow0,
 \qquad \|h_n-\Id\|_{C^2(U)}\leq\varepsilon_n.
 \label{returns:smallmaps}
\end{equation}
For large $n$ the displacement in this formula is defined in the chosen coordinates on a neighborhood of $\overline U$; equivalently, we may start with a slightly larger patch and then restrict to $U$.  Set
\begin{equation}
 \beta_n(p)=\partial_\theta(h_n^I(p)-I(p))
             =Y(I\circ h_n-I)(p).
 \label{returns:beta}
\end{equation}
The quantitative hypothesis needed below is that, for some $\delta>0$ independent of $n$,
\begin{equation}
 \mu\{p\in U_0:|\beta_n(p)|\geq\varepsilon_n^{5/4}\}
 \geq\delta
 \label{returns:nonflatness}
\end{equation}
for all sufficiently large $n$.

In the coordinates of the tube we write
$$
 N=\partial_\theta\otimes dI.
$$
Its coordinate matrix is constant, $N^2=0$, and $N_p\neq0$ at every point of the tube.  Moreover, $N_p\in\spLie(T_pM,\omega_p)$: the Hamiltonian identity for $Y$ gives $\omega_p(N_pu,v)+\omega_p(u,N_pv)=0$.  Consequently $\Id+sN_p$ preserves $\omega_p$ for every $s\in\RR$.

\begin{lemma}[A uniform rotation estimate]
\label{returns:rotation}
Fix $\kappa>0$.  If $\alpha\in\RR$ satisfies
\begin{equation}
 \|q\alpha\|_{\RR/\mathbb Z}\geq\kappa q^{-4/3}
 \quad\text{for every integer }q\geq1,
 \label{returns:diophantine}
\end{equation}
then the largest gap in any block of $L$ consecutive iterates of the rotation by $\alpha$ is at most $C_\kappa L^{-3/4}$.  The constant is independent of the starting iterate and of $\alpha$.
\end{lemma}

\begin{proof}
The hypothesis implies that $\alpha$ is irrational.  Let $p_k/q_k$ be its continued-fraction convergents, and choose $k$ with $q_k\leq L<q_{k+1}$.  The convergent inequality and \eqref{returns:diophantine} give
$$
 \kappa q_k^{-4/3}
 \leq\|q_k\alpha\|_{\RR/\mathbb Z}
 <q_{k+1}^{-1},
 \qquad
 q_k>(\kappa L)^{3/4}.
$$
For $0\leq j<q_k$, the circular distance from $j\alpha$ to $jp_k/q_k$ is at most $1/q_{k+1}\leq1/q_k$.  The latter points form the equally spaced grid of denominator $q_k$, because $p_k$ and $q_k$ are coprime.  It follows that the largest gap among the first $q_k$ iterates is at most $3/q_k$.  Adding points cannot increase this gap, so the first $L$ iterates have largest gap at most $3\kappa^{-3/4}L^{-3/4}$. The finitely small values of $L$ are absorbed by increasing the constant. A block beginning at any other iterate is a translate of this set on the circle and has the same gaps.
\end{proof}

For later use, the set excluded by \eqref{returns:diophantine} has measure tending to zero with $\kappa$ on every bounded interval of $\alpha$. Indeed, on an interval of length $L_0$, the set $\|q\alpha\|<\kappa q^{-4/3}$ has length at most $C\kappa(L_0q^{-4/3}+q^{-7/3})$.  We sum this bound over $q\geq1$. Since $\alpha=cI/(2\pi)$ and the smooth density of $\mu$ is bounded on $U_0$, the corresponding excluded set in $U_0$ also has measure tending to zero with $\kappa$.

For $p\in M$, let $\lambda_p$ denote the Lebesgue measure on $T_pM$ defined by $\omega_p^\ell/\ell!$.  The natural measure on $TM$ is
\begin{equation}
 d\widehat\mu(p,v)=d\lambda_p(v)\,d\mu(p).
 \label{returns:tangentmeasure}
\end{equation}
Every tangent lift of an element of $\Gamma$ preserves $\widehat\mu$.  This statement holds in arbitrary smooth coordinates. For example, if the symplectic volume in a coordinate patch is $a(p)\,dp$, then $d\lambda_p(v)=a(p)\,dv$ and, up to the constant normalizing $\mu$, the tangent measure has density $a(p)^2\,dp\,dv$. The coordinate Jacobian of a tangent lift is the square of the base Jacobian, exactly as required by this density.

\begin{proposition}[Piecewise vertical returns]
\label{returns:amplification}
Assume \eqref{returns:twist}--\eqref{returns:nonflatness}.  There are a compact rectangle $K\Subset U$, containing $U_0$ in its interior, and $\delta_0>0$ with the following property.  For every fixed $0<t\leq1$ and all sufficiently large $n$, there is a measurable map $\tau_{n,t}:M\to M$, equal to the identity outside $K$, with a finite partition into restrictions of elements of $\Gamma$.  Denote its branch derivative by $L_{n,t}(p):T_pM\to T_{\tau_{n,t}p}M$, and its piecewise tangent lift by
$$
 \widehat\tau_{n,t}(p,v)
       =(\tau_{n,t}p,L_{n,t}(p)v).
$$
These maps have the following properties:
\begin{enumerate}
 \item $\tau_{n,t}(K)\subset K$ and $\sup_{p\in K}|\tau_{n,t}p-p|\to0$. \item There is a measurable set $D_{n,t}\subset K$ with $\mu(D_{n,t})\geq\delta_0$.  Outside this set $L_{n,t}=\Id$, while on this set \begin{equation} L_{n,t}(p)=\Id+s_{n,t}(p)N+R_{n,t}(p), \qquad \frac t2\leq|s_{n,t}(p)|\leq2t, \label{returns:shearapproximation} \end{equation} where $\sup_{D_{n,t}}\|R_{n,t}\|\to0$. \item The coordinate matrices $L_{n,t}$ and $L_{n,t}^{-1}$ are uniformly bounded.  Their bounds can be chosen independently of $t\in(0,1]$, after increasing the starting index for each fixed $t$. \item The pushforwards satisfy \begin{equation} (\tau_{n,t})_*\mu\leq2\mu, \qquad (\widehat\tau_{n,t})_*\widehat\mu\leq2\widehat\mu. \label{returns:multiplicity} \end{equation}
\end{enumerate}
The positive constant $\delta_0$ is independent of $t$.
\end{proposition}

\begin{proof}
Fix $t\in(0,1]$.  We suppress $n$ and put
$$
 \varepsilon=\varepsilon_n,
 \qquad b=\varepsilon^{5/4},
 \qquad \rho=\varepsilon^{1/3},
 \qquad a_I=a_0\rho\sqrt b,
$$
where the fixed constant $a_0>0$ will be sufficiently small.  Choose $K$ as in the statement.  All cells meeting $U_0$, together with a fixed small enlargement of each such cell, lie in $K$ for large $n$.

Let $G_n=\{p\in U_0:|\beta_n(p)|\geq b\}$.  Choose $\kappa>0$ once and for all so that the points in $U_0$ whose action coordinate fails \eqref{returns:diophantine}, with $\alpha=cI/(2\pi)$, have measure less than $\delta/4$.  The retained set $G_n'$ therefore has measure at least $3\delta/4$, uniformly in $n$.

Tile the coordinate space by rectangular cells with side length $a_I$ in the $I$ direction and side length $\rho$ in each other direction. The core of a cell is its concentric rectangle with half each side length.  We may translate the grid so that the union of cores meets $G_n'$ in measure at least $2^{-d}\mu(G_n')$.  To see this, average over translations in one grid rectangle.  For each fixed point the proportion of translations that place it in a core is exactly $2^{-d}$; integration with respect to $\mu$ gives the assertion, without any assumption that its coordinate density is constant.

Activate every core whose intersection with $G_n'$ is nonempty, and choose a representative $p_Q$ in that intersection.  There are only finitely many activated cells.  Discarding grid boundaries, which are null sets, the union $D_{n,t}$ of the open activated cores has measure at least
$$
 \delta_0=\frac{3\delta}{2^{d+2}}.
$$
The grid and this lower bound do not depend on $t$.

Fix $\eta=1/4$ and set
$$
 M_Q=\sqrt{\frac{t}{c^2|\beta_n(p_Q)|}}.
$$
The $C^2$ bound gives $|\beta_n|\leq\varepsilon$ and $\|D\beta_n\|\leq C\varepsilon$.  In particular,
\begin{equation}
 \frac{\sqrt t}{|c|\sqrt\varepsilon}
 \leq M_Q\leq\frac{\sqrt t}{|c|\sqrt b}.
 \label{returns:Mbounds}
\end{equation}
We claim that, for any sufficiently small fixed $a_1>0$ and all large $n$, an integer $m_Q$ can be chosen so that
\begin{equation}
 M_Q\leq m_Q\leq(1+\eta)M_Q,
 \qquad
 \|m_QcI(p_Q)\|_{2\pi\mathbb Z}\leq a_1\rho.
 \label{returns:integerchoice}
\end{equation}
Indeed, the indicated integer window contains a block of length at least $\eta M_Q/2$ for large $n$, uniformly in $Q$.  By Lemma~\ref{returns:rotation}, its rotation points have mesh at most
$$
 C_\kappa M_Q^{-3/4}
 \leq C_{\kappa,c,t}\varepsilon^{3/8}
 =o(\rho).
$$
One of these points is therefore within $a_1\rho/(2\pi)$ of zero on $\RR/\mathbb Z$.  This proves the claim.  The required starting index may depend on the fixed value of $t$.

For $p$ in the core of $Q$, the variation of $m_QcI(p)$ from its value at $p_Q$ is at most
$$
 |m_Qc|a_I
 \leq(1+\eta)\sqrt t\,a_0\rho.
$$
Choose $a_1$ and then $a_0$ so that the sum of this bound and $a_1\rho$ is less than $\rho/16$.  The return \eqref{returns:integerchoice} then allows a single local lift of $T^{-m_Q}$ on the core whose angular displacement has absolute value less than $\rho/16$.  Thus $T^{-m_Q}$ carries this core inside the full cell $Q$.  It is immaterial whether intermediate points of the circle orbit leave $U$: the powers of $T$ are defined on the entire tube, and their selected endpoints lie in $U$.

Write $u_n=h_n-\Id$.  On the core of $Q$ use the actual group element
$$
 \tau_{n,t}=T^{m_Q}h_nT^{-m_Q},
$$
and use the identity outside the activated cores.  If $q=T^{-m_Q}p$, the exact displacement in the chosen local lift is
\begin{equation}
 \tau_{n,t}p-p
  =\bigl(u_n^I(q),\ u_n^\theta(q)+m_Qc\,u_n^I(q),\ u_n^w(q)\bigr).
 \label{returns:exactdisplacement}
\end{equation}
In particular it tends uniformly to zero, since $m_Q\varepsilon\leq C\varepsilon/\sqrt b =C\varepsilon^{3/8}$.  More precisely, its $I$ displacement divided by the $I$ margin between a core and its full cell is bounded by
$$
 C\frac{\varepsilon}{\rho\sqrt b}
       =C\varepsilon^{1/24},
$$
and its angular displacement divided by the angular margin satisfies the same bound.  The remaining displacement divided by its margin is at most $C\varepsilon/\rho$.  All these ratios tend to zero. Consequently every activated core is mapped into its own full cell. In particular $\tau_{n,t}(K)\subset K$.

The full cells are pairwise disjoint and each branch is injective. Every target point has at most one preimage from an activated branch and at most one from the identity branch.  Since each branch preserves $\mu$, this proves the first inequality in \eqref{returns:multiplicity}.  The tangent lift of a branch maps the entire tangent bundle over its core bijectively onto the tangent bundle over its image.  Disjointness of the base images therefore gives the same multiplicity bound on $TM$.  Each tangent branch preserves $\widehat\mu$, as observed in \eqref{returns:tangentmeasure}, proving the second inequality.  The boundaries of the finitely many cores are null.  Away from these boundaries the branch derivative is also the ordinary derivative of the piecewise map; no derivative of an integer selector is used.

It remains to compute this derivative.  Let $B_n(p)=Dh_n(T^{-m_Q}p)-\Id$.  Since the coordinate derivative of $T^m$ is $\Id+mcN$, direct multiplication gives
\begin{align}
 L_{n,t}(p)
 &= (\Id+m_QcN)(\Id+B_n(p))(\Id-m_QcN)\notag\\
 &= \Id+B_n(p)+m_Qc(NB_n(p)-B_n(p)N)
       -m_Q^2c^2\beta_n(T^{-m_Q}p)N.
 \label{returns:exactderivative}
\end{align}
Here we used $N^2=0$ and $NB_n(p)N=\beta_n(T^{-m_Q}p)N$.  The first two error terms have norm at most $C\varepsilon(1+m_Q)$, which tends uniformly to zero.

Both $T^{-m_Q}p$ and $p_Q$ lie in $Q$, whose diameter is at most $C\rho$.  It follows that
\begin{equation}
 |\beta_n(T^{-m_Q}p)-\beta_n(p_Q)|
 \leq C\varepsilon\rho
 =C\varepsilon^{4/3}=o(b).
 \label{returns:betavariation}
\end{equation}
This is $o(|\beta_n(p_Q)|)$, uniformly over the activated cores. Set
$$
 s_{n,t}(p)=-m_Q^2c^2\beta_n(T^{-m_Q}p).
$$
The definition of $M_Q$, the window \eqref{returns:integerchoice}, and \eqref{returns:betavariation} imply $t/2\leq|s_{n,t}(p)|\leq2t$ for large $n$.  This proves \eqref{returns:shearapproximation}.  Finally, the matrices $\Id+sN$, $|s|\leq2$, and their inverses $\Id-sN$ are uniformly bounded.  The error in \eqref{returns:shearapproximation} tends uniformly to zero, so $L_{n,t}$ and its inverse have the asserted bounds.  All positive-measure estimates above are independent of $t$.
\end{proof}

\section{Measurable invariants on the frame bundle}\label{returns:measurablesection}
The return maps of Proposition~\ref{returns:amplification} need not preserve the measure. The multiplicity bound allows us to restrict the source and the target to the same compact set of continuity. We use this observation for a countable family of functions.

\begin{lemma}\label{lem:lusin}
Let $K$ be a compact subset of a manifold with a finite Radon measure $\mu$, and let $J$ be a matrix Lie group with left Haar measure. For a function on $K\times J$, write $F_p(u)=F(p,u)$. Let a countable family of bounded measurable functions $F^\ell$ satisfy
$$
 F^\ell_{\tau_{n,t}p}\circ A_{n,t}(p)=F^\ell_p
$$
as fiber functions almost everywhere, for each $t$ in a sequence of strictly positive numbers tending to zero and all sufficiently large $n$ depending on $t$. Here $A_{n,t}(p)\in J$ acts by left translation. Assume $\tau_{n,t}K\subset K$, $(\tau_{n,t})_*(\mu|_K)\le C\mu$ and $\tau_{n,t}\to\Id$ uniformly for fixed $t$. On sets $D_{n,t}\subset K$ of measure at least $\delta_0>0$ suppose
$$
 A_{n,t}(p)=\exp(s_{n,t}(p)N_p)+o(1),\qquad
 t/2\le |s_{n,t}(p)|\le2t,
$$
uniformly for each fixed $t$, with $N_p$ a continuous field in the Lie algebra of $J$. Then on a set of positive measure all $F^\ell_p$ are invariant under the full one-parameter group $\exp(\RR N_p)$.
\end{lemma}

\begin{proof}
The map $p\mapsto(F^\ell_p)_\ell$ is measurable into a countable product of separable $L^1_{\rm loc}$ spaces: on a compact exhaustion the distances to a countable dense family are measurable by Fubini. Left translations act jointly continuously in this topology. Indeed on a fixed compact, nearby substitutions have images in a common compact with uniformly bounded inverse Jacobians. Approximation by continuous functions proves the assertion.

Remove the countable union of exceptional sets for the identities and apply Lusin's theorem to get a compact $C_0\subset K$ of continuity with $\mu(K\setminus C_0)<\delta_0/(2+2C)$. Then
$$
 \mu(D_{n,t}\cap C_0\cap\tau_{n,t}^{-1}C_0)\ge\delta_0/2 .
$$
For fixed $t$ the limsup in $n$ has at least this measure. At any point of it take a subsequence with $s_{n,t}(p)\to s$, $t/2\le |s|\le2t$. Both base points lie in $C_0$ and converge to $p$. Joint continuity gives $F^\ell_p\circ\exp(sN_p)=F^\ell_p$ for every $\ell$. Take the limsup again, this time along the given sequence of $t$'s. For each point in this second limsup, the common stabilizer in $\RR$ is a closed subgroup containing nonzero numbers tending to zero. It is $\RR$, and the second limsup still has measure at least $\delta_0/2$.
\end{proof}

\begin{theorem}\label{returns:criterion}
Let a countable group $\Gamma$ act by symplectic diffeomorphisms on a symplectic manifold of dimension $d$ with normalized finite symplectic volume. Let $P$ be its symplectic frame bundle, $G=\Sp_d(\RR)$ and $\fg=\spLie_d(\RR)$. Fix $m\ge1$ and write $Y$ for the $m$-th power of the manifold with product measure $\nu$. Suppose that
\begin{enumerate}
\item $H\triangleleft\Gamma$ acts ergodically on $Y$;
\item the derivative cocycle of $\Gamma$ over $Y$ has full algebraic hull $G^m$;
\item for each $i$ there are piecewise $H$-maps of $Y$ satisfying the return, multiplicity and matrix estimates of Lemma~\ref{lem:lusin} in smooth local frames. Here $A_{n,t}(p)$ is the matrix of the derivative of the selected $H$-branch from $p$ to $\tau_{n,t}p$, and $N_p\in\fg^m$ is nonzero in factor $i$ and zero in all other factors.
\end{enumerate}
Then $H$ acts ergodically on $P^m$ with respect to base measure and Haar measure.
\end{theorem}

\begin{proof}
Let $F$ be a bounded real-valued measurable $H$-invariant function on $P^m$. We consider the countable family
$$
 F^\gamma=F\circ\widehat\gamma,\qquad\gamma\in\Gamma,
$$
where $\widehat\gamma$ is the action on frames. By normality each $F^\gamma$ is $H$-invariant. In particular, these functions satisfy the identities in Lemma~\ref{lem:lusin} on each branch, since the branches are restrictions of elements of a countable group.

In local frames let $\fh_p\subset\fg^m$ be the Lie algebra of the common stabilizer of the functions $F^\gamma_p$ under left translations in $L^1_{\rm loc}(G^m)$. This stabilizer is closed by continuity of translations. Its Lie algebra is the common kernel of the linear forms
$$
 A\longmapsto\int_{G^m}F^\gamma_p(u)
 \left.\frac{d}{dt}\right|_{t=0}\phi(\exp(tA)u)\,du,
 \qquad\phi\in C_c^\infty(G^m).
$$
Indeed, the vanishing of the forms follows by differentiation. Conversely, testing against translates of $\phi$ by $\exp(tA)$ shows that the corresponding integrals are constant in $t$, giving invariance. By $C^1$ approximation on a compact exhaustion we can use countably many tests. The resulting rows $\ell_j(p)$ in a fixed basis are measurable by Fubini. The orthogonal projection onto their common kernel is
$$
 \lim_{k\to\infty}(\Id+kQ_p)^{-1},
 \qquad Q_p=\sum_{j\ge1}2^{-j}
 \frac{\ell_j(p)^{\mathsf T}\ell_j(p)}{1+\|\ell_j(p)\|^2}.
$$
This proves measurability of the field. A change of frames conjugates this field by the corresponding change of coordinates.

Write $\alpha(\eta,p)$ for the tuple of derivative matrices in measurable frames. Since
$$
 F^\gamma_{\eta p}(\alpha(\eta,p)u)=F^{\gamma\eta}_p(u),
$$
the common Lie algebra is equivariant under the whole group:
\begin{equation}\label{returns:kernelequivariance}
 \fh_{\eta p}=\Ad(\alpha(\eta,p))\fh_p\qquad(\eta\in\Gamma).
\end{equation}
Its dimension $r$ is almost everywhere constant by ergodicity.

Put $J=G^m$. The adjoint action of $J$ on $\Gr_r(\fg^m)$ is algebraic. Its orbits are locally closed, the orbit space is $T_0$, and the map from the homogeneous space onto each orbit is a homeomorphism \cite[Proposition~2.2]{BaderDuchesneLecureux2017}. The quotient has a countable base, obtained by saturating a countable base of the Grassmannian. The inverse images of these open sets under the orbit class of $p\mapsto\fh_p$ are invariant by \eqref{returns:kernelequivariance}, hence null or conull. Since these sets separate orbits, almost all $\fh_p$ belong to a single orbit.

Choose $V_0$ in this orbit and let $L$ be its stabilizer in $J$, a real algebraic subgroup. Local smooth sections of $J\to J/L$ give a Borel section by a countable cover. Thus $\fh_p=\Ad(b(p))V_0$ for a measurable $b:Y\to J$, and
$$
 b(\eta p)^{-1}\alpha(\eta,p)b(p)\in L
 \qquad\text{almost everywhere}.
$$
The full hull for $\Gamma$ implies $L=J$. Hence $\fh_p=V_0$ almost everywhere and $V_0$ is an ideal of $\fg^m$.

For each $i$, Lemma~\ref{lem:lusin} puts a nonzero element supported in factor $i$ in $\fh_p$ on a set of positive measure. This property is independent of frames. Since $\fg$ is simple, the intersection of $V_0$ with that factor is the whole factor. Thus $V_0=\fg^m$. The group $G^m$ is connected, so almost every $F_p$ is invariant under every left translation as an $L^1_{\rm loc}$ function. By Fubini, $F_p(au)=F_p(u)$ for almost all $(a,u)$, and the change of variables $(a,u)\mapsto(au,u)$ gives fiberwise constancy. Averaging over a compact set of positive Haar measure in measurable frames produces a measurable base function. It is $H$-invariant and therefore constant.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:tangent}]
Proposition~\ref{analytic:nonflatness} gives the hypotheses of Proposition~\ref{returns:amplification} for $M_g$ and $T=f$. In a smooth symplectic frame $B(p)$ on the patch, the matrix of a branch is
$$
 B(\tau_{n,t}p)^{-1}L_{n,t}(p)B(p).
$$
By uniform convergence on the base and \eqref{returns:shearapproximation}, on the activated cores this is $\exp(s_{n,t}(p)N_p)+o(1)$, where $N_p=B(p)^{-1}NB(p)$ and $N^2=0$. Indeed $N=\partial_\theta\otimes dI$ is infinitesimally symplectic since $\iota_{\partial_\theta}\omega=-dI$. The multiplicity bound supplies the measure estimate of Lemma~\ref{lem:lusin}. Taking $t=1/j$, we apply Theorem~\ref{returns:criterion} with $H=\Gamma=\Gamma_g$ and $m=1$, using Lemma~\ref{lem:ergodic} and Theorem~\ref{thm:hull}.

The map $p\mapsto p e_1$ from $P_g$ onto the complement of the zero section in $TM_g$ is a smooth surjective submersion, as is its composition with projectivization. In local product coordinates a set is null if and only if its preimage is null. The zero section is null, so both assertions follow from ergodicity on frames.
\end{proof}

\section{Normal subgroups on products of frame bundles}\label{sec:frames}
Fix a noncentral normal subgroup $H$ of $\Gamma_g$. Write $M=M_g$, $\mu=\mu_g$ and $P=P_g$. We first construct words in $H$ with different estimates on two open sets. The words and the two sets will be independent of the number of factors.

\begin{lemma}\label{lem:two}
After passage to a subsequence there are words $w_n\in H$, a fixed pair of twist rectangles $U_1\Subset U_2$ with $U_1$ compact, and an open set $W$ of positive measure relatively compact in the same circle tube, such that, with $e_n=2\varepsilon_n$,
\begin{align*}
 \|w_n-\Id\|_{C^2(U_2)}&\le e_n,\\
 \mu\{p\in U_1:|\partial_\theta(w_n^I-I)(p)|\ge e_n^{5/4}\}
 &\ge c_0>0,\\
 \|w_n-\Id\|_{C^1(W)}&=o(e_n^{5/4}).
\end{align*}
\end{lemma}
\begin{proof}
Let $E_n\subset U_0$ be the set in \eqref{analytic:eq:nonflatness}. We have $\mu(E_n)\ge\delta$ for all large $n$. Choose a nonempty open set $V\Subset V^+$ as in \eqref{eq:smaller-scale}. The diagonal $H$-action on $M^2$ is ergodic by Proposition~\ref{prop:base}. Hence finitely many translates $kV\times kV$, $k\in H$, cover all but a set of measure less than $\delta\mu(V)/2$. Intersecting with $E_n\times V$ and passing to a subsequence, we get a fixed $k\in H$ such that
$$
 \mu(E_n\cap kV)\,\mu(V\cap kV)\ge c_1>0.
$$
Choose a nonempty open $W\Subset V\cap kV$. The compact set $\overline U_0\cap k\overline V$ is contained in $U\cap kV^+$. Cover it by the interiors of finitely many compact rectangles, each contained in an open rectangle with closure in $U\cap kV^+$. After a further passage to a subsequence one such pair $U_1\Subset U_2$ satisfies $\mu(E_n\cap kV\cap U_1)\ge c_0>0$.

Put $v_n=kh_n^{-1}k^{-1}$ and $w_n=h_nv_n=[h_n,k]\in H$. On each of the indicated compact subsets of $kV^+$ the displacement of $v_n$ is $o(\varepsilon_n^{5/4})$ in $C^2$, by smooth fixed coordinate changes. On $U_2$ the chain rule gives
$$
 \|w_n-\Id\|_{C^2}\le(1+o(1))\varepsilon_n+o(\varepsilon_n^{5/4}),\qquad
 \|w_n-h_n\|_{C^1}=o(\varepsilon_n^{5/4}).
$$
For the second estimate use the mean value bound on $Dh_n$; no third derivative of $h_n$ is needed. The margin $10>2^{5/4}$ proves the required lower bound. On $W$ both factors have small displacement on a fixed neighborhood, proving the final estimate.
\end{proof}

\begin{lemma}\label{lem:pure}
For each $m\ge1$ and each coordinate $i$ there are piecewise $H$-returns on $M^m$ satisfying Lemma~\ref{lem:lusin} for the action on frames, with limiting generator zero in all coordinates except $i$, where it is nonzero.
\end{lemma}
\begin{proof}
Take $i=1$. Use the construction of Proposition~\ref{returns:amplification} on the larger patch of Lemma~\ref{lem:two}, with $w_n$ and $e_n$ in place of $h_n$ and $\varepsilon_n$. The twist $T$ need not belong to $H$: each branch $T^{m_Q}w_nT^{-m_Q}$ does by normality. Let $B\Subset W$ be compact of positive measure. For a chosen core $C_Q$ use this same branch diagonally on
$$
 C_Q\times (T^{m_Q}B)^{m-1}
$$
and use the identity elsewhere. The union has measure at least $\delta_0\mu(B)^{m-1}$, independent of $n,t$. The first coordinate of each image lies in the corresponding full cell $Q$. Thus the images of distinct nonidentity branches are disjoint, and there is at most one further preimage from the identity branch. Since the diagonal branches preserve product measure, the pushforward is bounded by twice this measure.

Each other coordinate first returns under $T^{-m_Q}$ to $B$. In the full circle tube the two affine twist derivatives cost at most $O(1+m_Q^2)$ together. The displacement after conjugation is $O(1+|m_Q|)o(e_n^{5/4})$, and the derivative error is
$$
 O(1+m_Q^2)o(e_n^{5/4})=o(1)
$$
by \eqref{returns:Mbounds} and \eqref{returns:integerchoice}, since $b=e_n^{5/4}$. All estimates hold uniformly on the branches for fixed $t$. The other coordinates and their images lie in a fixed compact sub-tube: take a small compact neighborhood of $B$ in the tube and its circle saturation. We may choose $B$ to be a small closed ball. Over the saturation of a sufficiently small neighborhood, transport a smooth symplectic frame on the transverse section by the periodic flow. Its derivative after one period is the identity, so this gives a smooth trivialization. Changing to these frames conjugates the limiting generator at the source, since the base displacements go uniformly to zero. Permute the coordinates to obtain all $i$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:frames}]
The three hypotheses of Theorem~\ref{returns:criterion} follow from Proposition~\ref{prop:base}, Theorem~\ref{thm:hull-product} and Lemma~\ref{lem:pure}, respectively.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:quotients}]
The quotient map $P^m\to P^m/L$ is an equivariant smooth surjective submersion and hence detects null sets in both directions. Choose for $L$ the product of the stabilizers of a vector or a line, discarding the null set where a vector component vanishes. This proves the assertions about tangent and projective bundles.

A measurable reduction would give an equivariant field of cosets and hence an $H$-invariant map $P^m\to G^m/L$ obtained by expressing the coset in the given frame. By ergodicity this map has an almost everywhere constant value $z$. A change of frame by any fixed $a\in G^m$ preserves the measure class and changes the map by $a^{-1}$. Thus $a^{-1}z=z$ for every $a$, which is impossible for a proper $L$.

Likewise an invariant tensor, expressed in a frame, has constant components almost everywhere and this constant tensor is $G^m$-invariant. The calculation of invariant forms and the principal symbol argument in Section~\ref{sec:hull} therefore apply also to $H$.
\end{proof}

\begin{proposition}\label{prop:ac}
There is no $H$-invariant probability measure on $\PP(T^*(M^m))$ whose projection is absolutely continuous with respect to $\mu^{\otimes m}$.
\end{proposition}
\begin{proof}
Suppose there were such a measure. Its projection equals $\mu^{\otimes m}$ by Proposition~\ref{prop:base}. Disintegrate to obtain equivariant fiber probabilities $\nu_p$. Use the symplectic identification with the tangent bundle. For each continuous $\phi$ on $\PP((\RR^d)^m)$ the bounded function on the product of frame bundles
$$
 (p,B)\longmapsto\int\phi(B^{-1}[v])\,d\nu_p([v])
$$
is $H$-invariant. It is constant almost everywhere. For a countable dense collection of tests, continuity in $B$ and full support of Haar measure imply that at almost every $p$ these integrals are independent of \emph{all} frame choices. This would give a $G^m$-invariant probability on the model projective space. A unipotent $\Id+N$ with $N^2=0$ forces support on $\PP(\ker N)$ by recurrence. In each factor take rank-one symplectic shears in a basis of directions. The common kernel is zero by nondegeneracy of the symplectic form, a contradiction.
\end{proof}

\section{Almost-invariant functions and cotangent measures}\label{sec:analytic}
We now give the analytic argument. Let $M$ be a second-countable smooth manifold without boundary, equipped with a strictly positive smooth probability density $\mu$. The manifold need not be compact. Let a countable group $H$ act on $M$ by smooth $\mu$-preserving diffeomorphisms.

Use the unit cosphere realization from Section~\ref{prelim:bundles}. Its normalized cotangent action is
\begin{equation}\label{eq:cotangent-action}
\widehat h(x,\xi)
=\left(hx,\frac{(D_xh)^{-{\mathsf T}}\xi}
{\|(D_xh)^{-{\mathsf T}}\xi\|_{hx}}\right).
\end{equation}
This action depends on the auxiliary metric only through the realization of positive rays as unit covectors. The natural map $S^*M\to\PP(T^*M)$ is equivariant.

\begin{lemma}\label{lem:defect}
Suppose that $u_n\in L^2(M,\mu)$ is bounded, $u_n\rightharpoonup0$, and
$$
\|\kappa(h)u_n-u_n\|_2\longrightarrow0
\qquad\text{for every fixed }h\in H.
$$
After passage to a subsequence, there exists a finite positive Borel measure $\nu$ on $S^*M$, invariant under \eqref{eq:cotangent-action}, such that
\begin{equation}\label{eq:marginal}
\int_{S^*M}a\circ\pi\,d\nu
=\lim_{n\to\infty}\int_M a|u_n|^2\,d\mu
\qquad(a\in C_c^\infty(M)).
\end{equation}
Here $\pi:S^*M\to M$ is the projection, and $\nu(S^*M)\le\sup_n\|u_n\|_2^2$.
\end{lemma}
\begin{proof}
We use classical pseudodifferential operators of order zero, rather than a choice of semiclassical scale. The underlying construction is that of microlocal defect measures \cite{Gerard}. We include the operator-algebra argument to account for the possible noncompactness of $M$.

Let $\cA_0$ be the algebra of classical order-zero pseudodifferential operators whose Schwartz kernels have compact support in $M\times M$, acting on $L^2(M,\mu)$. Its norm closure $\cA$ fits into the principal-symbol exact sequence
\begin{equation}\label{eq:symbol-exact}
0\longrightarrow\cK(L^2(M,\mu))
\longrightarrow\cA
\xrightarrow{\ \sigma_0\ }C_0(S^*M)
\longrightarrow0.
\end{equation}
We recall the facts behind this statement. Localized operators of negative order are compact by the local Rellich theorem. Finite-rank kernels formed from compactly supported smooth vectors belong to $\cA_0$ and are dense in the compact operators. For $A\in\cA_0$, the essential norm is
$$
\inf_{K\in\cK}\|A+K\|=\|\sigma_0(A)\|_\infty.
$$
This is the usual essential-norm formula for classical order-zero operators \cite[Theorem~2 and Corollary~2]{Melo}. To apply it here, choose a relatively compact smooth domain $W\subset M$, possibly disconnected, with $\supp K_A\subset W\times W$, where $K_A$ is the Schwartz kernel of $A$. Extend the density to the compact double of $\overline W$ and extend the kernel by zero. The two operators have the same nonzero block on $L^2(W,\mu)$ and vanish on its orthogonal complement, so their essential norms agree. Every smooth symbol with compact base support has a quantization in $\cA_0$, and these symbols are dense in $C_0(S^*M)$. Taking norm closures proves \eqref{eq:symbol-exact}. In particular, $\cA$ is separable, since its compact ideal and its quotient $C_0(S^*M)$ are separable.

For $A\in\cA$, put $\ell_n(A)=\langle Au_n,u_n\rangle$. These are positive functionals with uniformly bounded norms. By separability, a subsequence converges pointwise on $\cA$ to a positive bounded functional $\ell$. Since $u_n\rightharpoonup0$, every compact operator satisfies $\|Ku_n\|_2\to0$, and hence $\ell(K)=0$. Thus $\ell$ factors through the quotient in \eqref{eq:symbol-exact}. The Riesz representation theorem gives a finite positive measure $\nu$ on $S^*M$ with
\begin{equation}\label{eq:principal-expectation}
\ell(A)=\int_{S^*M}\sigma_0(A)\,d\nu,
\qquad
\nu(S^*M)\le\sup_n\|u_n\|_2^2.
\end{equation}
For $a\in C_c^\infty(M)$, multiplication by $a$ belongs to $\cA_0$ and has principal symbol $a\circ\pi$. Equation~\eqref{eq:marginal} follows.

It remains to check invariance. Conjugation by $\kappa(h)$ preserves $\cA$. Egorov's formula for a diffeomorphism gives, first for $A\in\cA_0$ and then by continuity for $A\in\cA$,
\begin{equation}\label{eq:egorov}
\sigma_0\bigl(\kappa(h)^{-1}A\kappa(h)\bigr)
=\sigma_0(A)\circ\widehat h.
\end{equation}
For a multiplication operator, this formula reads $\kappa(h)^{-1}M_a\kappa(h)=M_{a\circ h}$, which also fixes the direction of the cotangent action. The symbol is homogeneous of degree zero, so normalizing the covector introduces no factor. Likewise there is no density factor in \eqref{eq:egorov}: after the unitary identification $f\mapsto f\mu^{1/2}$, the Koopman action is the natural action on half-densities, and its amplitudes cancel under conjugation. For each fixed $h$,
$$
\begin{aligned}
&\left|\ell_n\bigl(\kappa(h)^{-1}A\kappa(h)\bigr)-\ell_n(A)\right|\\
&\hspace{15mm}\le 2\|A\|\,\|u_n\|_2\,\|\kappa(h)u_n-u_n\|_2
\longrightarrow0.
\end{aligned}
$$
Passing to the limit in this estimate and using \eqref{eq:egorov}, we obtain
$$
\int_{S^*M}b\circ\widehat h\,d\nu=\int_{S^*M}b\,d\nu
\qquad(b\in C_0(S^*M)).
$$
This proves the asserted invariance. The same subsequence works for every fixed $h$, since convergence was obtained on all of $\cA$.
\end{proof}

\begin{remark}\label{rem:mass-loss}
The measure in Lemma~\ref{lem:defect} may be zero even when $\|u_n\|_2=1$. The lemma records mass on compact subsets of $M$, and such mass may disappear if the sequence concentrates near an omitted singular locus. No assertion of tightness is made for a general sequence.
\end{remark}

\begin{proposition}\label{prop:criterion}
Suppose that $H\curvearrowright(M,\mu)$ is ergodic and that $\PP(T^*M)$ admits no $H$-invariant Borel probability measure projecting to $\mu$. Then the action on $(M,\mu)$ is strongly ergodic.
\end{proposition}
\begin{proof}
Suppose that strong ergodicity fails. After taking a subsequence, there are almost-invariant sets $A_n$ and a number $\varepsilon>0$ such that
$$
\varepsilon\le a_n:=\mu(A_n)\le1-\varepsilon.
$$
Define
\begin{equation}\label{eq:centered-indicators}
u_n=\frac{\mathbf1_{A_n}-a_n}{\sqrt{a_n(1-a_n)}}.
\end{equation}
Then $\int u_n\,d\mu=0$, $\|u_n\|_2=1$, and the sequence is uniformly bounded in $L^\infty$. Moreover,
$$
\|\kappa(h)u_n-u_n\|_2^2
=\frac{\mu(hA_n\symdiff A_n)}{a_n(1-a_n)}
\longrightarrow0
$$
for every fixed $h\in H$.

Every weak subsequential limit of $u_n$ is invariant, since $\kappa(h)u_n-u_n\to0$ in norm. It is also orthogonal to constants. Ergodicity therefore makes every such limit zero, so $u_n\rightharpoonup0$ in $L^2$. Uniform boundedness in $L^\infty$ promotes this to convergence against all $L^1$ test functions: approximate an $L^1$ function by bounded functions, which belong to $L^2$ because $\mu(M)=1$.

The elementary identity
\begin{equation}\label{eq:square-identity}
|u_n|^2
=1+\frac{1-2a_n}{\sqrt{a_n(1-a_n)}}\,u_n
\end{equation}
now gives
$$
|u_n|^2\longrightarrow1
\quad\text{in }\sigma(L^\infty,L^1),
$$
because the coefficient in \eqref{eq:square-identity} is bounded. Apply Lemma~\ref{lem:defect}. For every $a\in C_c^\infty(M)$, its measure satisfies
$$
\int a\circ\pi\,d\nu=\int a\,d\mu.
$$
Hence $\pi_*\nu=\mu$. In particular, $\nu(S^*M)=1$. Equivalently, choose compactly supported smooth functions $0\le a_j\le1$ increasing to one and apply monotone convergence to this equality. Thus no mass is lost at infinity for the sequence \eqref{eq:centered-indicators}.

The pushforward of $\nu$ under $S^*M\to\PP(T^*M)$ is an invariant probability measure projecting to $\mu$. This contradicts the hypothesis.
\end{proof}

\section{Strong ergodicity and concentration}\label{sec:proofs}
\begin{proof}[Proof of Theorem~\ref{thm:strong}]
On the conull open set $M_g^m$, the action of $H$ is ergodic by Proposition~\ref{prop:base}. Proposition~\ref{prop:ac} excludes an invariant probability on the projective cotangent bundle with the prescribed marginal. The result follows from Proposition~\ref{prop:criterion}.
\end{proof}

For $\Gamma_g$ the same argument uses only Lemma~\ref{lem:ergodic} and Corollary~\ref{cor:product-projective}, without the construction of returns. In this case the obstruction on the projective cotangent bundle applies to \emph{every} marginal. This distinction is needed when passing from bounded functions to general $L^2$ functions.

\begin{proposition}\label{cor:escape}
Let $m\ge1$ and suppose that $u_j\in L^2_0(X_g^m,\mu_g^{\otimes m})$, $\|u_j\|_2=1$, and
$$
 \|\kappa(h)u_j-u_j\|_2\longrightarrow0
 \qquad\text{for every }h\in\Gamma_g.
$$
Then, for every compact set $K\subset M_g^m$,
$$
 \int_K|u_j|^2\,d\mu_g^{\otimes m}\longrightarrow0.
$$
Equivalently, $|u_j|^2\mu_g^{\otimes m}$ gives mass tending to one to every open neighborhood of $X_g^m\setminus M_g^m$.
\end{proposition}
\begin{proof}
Regard $u_j$ as functions on $M_g^m$. As in the proof of Proposition~\ref{prop:criterion}, ergodicity and the mean-zero assumption imply $u_j\rightharpoonup0$. Suppose that a compact set $K\subset M_g^m$ retains positive mass along a subsequence. Choose $a\in C_c^\infty(M_g^m)$ with $0\le a\le1$ and $a=1$ on $K$. After taking a further subsequence,
$$
\lim_j\int a|u_j|^2\,d\mu_g^{\otimes m}>0.
$$
Lemma~\ref{lem:defect} produces a nonzero finite invariant measure on $S^*(M_g^m)$. Projectivizing and normalizing it contradicts Corollary~\ref{cor:product-projective}. This proves the first assertion.

The space $X_g^m$ is compact. The complement of any open neighborhood of $X_g^m\setminus M_g^m$ is therefore a compact subset of $M_g^m$. The second assertion follows from the first and $\|u_j\|_2=1$. Conversely, the complement of a compact subset of $M_g^m$ is such a neighborhood.
\end{proof}

\begin{remark}\label{rem:singular}
For $m=2$, the set appearing in Proposition~\ref{cor:escape} is
$$
(R_g\times X_g)\cup(X_g\times R_g).
$$
The conclusion does not require both coordinates to approach reducible characters. On a compact smooth manifold, the same proof gives a spectral gap if the action is ergodic and there is no invariant projective cotangent probability with \emph{any} marginal. Indeed, no mass can escape. For $X_g$, the smooth locus is noncompact, and this argument does not exclude concentration near $R_g$.
\end{remark}

\begin{remark}\label{rem:fixed-points}
The existence of fixed points, or of group elements with small displacement near them, does not conflict with Theorem~\ref{thm:strong}. A family of shrinking neighborhoods of a fixed point has measure tending to zero, so it cannot violate the definition of strong ergodicity. To test spectral gap by such neighborhoods one must instead control the displacement of normalized functions under every fixed generator. Proposition~\ref{cor:escape} identifies the reducible locus as the only possible concentration set for these functions.
\end{remark}

\section{Nonconcentration at reducible characters}\label{sec:boundary}
Let $\|\cdot\|_{\rm TV}$ denote the total variation norm of a signed measure. We prove the following statement, which does not require absolute continuity of the measures on $M_g$.

\begin{proposition}\label{prop:boundary}
Let $\nu_j$ be probabilities on $X_g$ with $\nu_j(M_g)=1$ such that
$$
 \|\gamma_*\nu_j-\nu_j\|_{\rm TV}\longrightarrow0
 \qquad\text{for every }\gamma\in\Gamma_g.
$$
Every weak limit of a subsequence gives zero mass to $R_g$.
\end{proposition}

The proof takes place before dividing by conjugation. At a central representation the derivatives of handle twists suffice. At a noncentral abelian representation we use separating twists and cohomology with coefficients in a complex line.

\subsection*{A calculation for separating twists}
Fix a nontrivial character $\alpha:\pi_1\Sigma_g\to\U_1$. Use the convention $z(uv)=z(u)+\alpha(u)z(v)$ and coboundaries $u\mapsto(1-\alpha(u))c$. If $\alpha(\delta)=1$, vanishing of $z(\delta)$ is well defined for an unoriented free homotopy class: conjugation multiplies this value by a unit and inversion changes the sign.

\begin{lemma}\label{lem:sep}
If $z(\delta)=0$ for every separating curve bounding a one-holed torus, then $[z]=0$ in $H^1(\Sigma_g;\CC_\alpha)$.
\end{lemma}
\begin{proof}
Use the usual generating system of handles. Take a standard handle with based simple generators $a,b$ meeting once at $p$, with $\alpha(a)\ne1$ after renumbering and interchanging generators. Moving the base point along a path gives the usual identification of local systems; we work at $p$ for this calculation. Subtracting a coboundary normalizes $z(a)=0$. Since
$$
 z([a,b])=(1-\alpha(b))z(a)+(\alpha(a)-1)z(b),
$$
we get $z(b)=0$.

We specify the paths for a handle slide. Let $D$ be a regular neighborhood of $a\cup b$. Choose $r\in b\setminus\{p\}$ and an embedded arc $\ell$ from $r$ to $q\in\partial D$ whose interior avoids $a\cup b$. Write $b=b_1b_2$ split at $r$ and $h=b_1\ell$. Choose simple loops $c$ based at $q$ in the complementary surface generating its fundamental group, each meeting its boundary only at $q$. For each $c$ take the oriented band sum of $b$ with $c$ along $\ell$. After pushing the two sides of the band apart this is an embedded loop meeting $a$ exactly once, at $p$, and represents
$$
 b'=b_1\ell c^{\pm1}\ell^{-1}b_2=(hch^{-1})^{\pm1} b.
$$
The sign depends on the orientation of the band and is immaterial. The boundary of a regular neighborhood of $a\cup b'$ is again a genus-one separator. Thus $z(b')=0$ and $z(hch^{-1})=0$. Van Kampen with the same $h$ for every $c$ proves the claim.
\end{proof}

\begin{lemma}\label{lem:sep2}
Choose one based lift of each twist about a separating curve bounding a one-holed torus. Their induced actions on $\PP(H^1(\Sigma_g;\CC_\alpha)_{\RR})$ have no common invariant probability measure.
\end{lemma}
\begin{proof}
For a separator $\delta$ choose the base point on the cut and write the two sides as $D,E$. A suitable lift fixes $D$ and conjugates $E$ by $\delta^{\pm1}$. Thus the action is $\Id+N_\delta$ with
$$
 (N_\delta z)|_D=0,\qquad
 (N_\delta z)(u)=\pm(1-\alpha(u))z(\delta)\quad(u\in\pi_1 E).
$$
It descends to cohomology and $N_\delta^2=0$. If $\alpha$ is nontrivial on both sides, a coboundary vanishing on $D$ must be zero. Hence $N_\delta[z]=0$ implies $z(\delta)=0$. If $\alpha$ is trivial on one side, $z$ restricts there to a homomorphism and kills its boundary automatically. Transporting the base point back along a fixed path identifies the two cohomology spaces. Any other based lift differs by an inner automorphism. Since
$$
 z(wuw^{-1})=\alpha(w)z(u)+(1-\alpha(u))z(w),
$$
this change acts in cohomology by a scalar of modulus one. This matters on \emph{real} projective space, but the distance of iterates to $\PP(\ker N_\delta)$ still tends to zero using a Hermitian metric, since the scalar commutes with $N_\delta$. Recurrence forces support in this projective kernel. Intersect over the countably many curves and use Lemma~\ref{lem:sep}.
\end{proof}

\subsection*{Lifting the measures}
\begin{proof}[Proof of Proposition~\ref{prop:boundary}]
Pass to a subsequence with $\nu_j\to\nu$ weakly. In the compact manifold $\mathcal A=\SU_2^{2g}$ let $\mathcal R$ be the inverse image of $\Id$ by the surface relator
$$
 \mathcal W(A_1,B_1,\ldots,A_g,B_g)=\prod_{i=1}^g[A_i,B_i].
$$
Write $Y$ for the commuting tuples and $Z$ for the central tuples. Both lie in $\mathcal R$. Under the quotient map $\mathcal R\to X_g$, the inverse image of $R_g$ is $Y$. Lift each measure to $\mathcal R$ by replacing a character by the unique conjugation-invariant probability on its compact orbit. This is a probability kernel: averaging a continuous function over conjugation gives a continuous function on the quotient. The lift contracts total variation and preserves weak convergence. Thus $\widetilde\nu_j\to\widetilde\nu$ weakly and $\widetilde\nu_j(Y)=0$.

Choose representatives fixing a disk pointwise and use the free generators of the surface with this disk removed. Precomposition by the inverse automorphisms of the free group gives smooth word diffeomorphisms of $\mathcal A$ preserving $\mathcal R,Y,Z$ and commuting with conjugation. They induce the required mapping classes on $X_g$. We work with the countable group generated by the handle substitutions \eqref{eq:geom-based-twists} on each handle and one such lift for every genus-one separating twist. We do not need a splitting of the group of lifts. By equivariance of the kernel, the lifted measures are asymptotically invariant in total variation for every fixed element of this group.

\emph{Central tuples.} Take the real projective blowup of $\mathcal A$ at $Z$. In general, in coordinates $(y,v)$ normal to a smooth closed center $\{v=0\}$, this construction takes the closure of the graph of $(y,v)\mapsto[v]$ for $v\ne0$. The projection is proper and is a diffeomorphism off the center. A diffeomorphism preserving the center extends continuously and acts on the exceptional fibers by the projectivization of its normal derivative, by Taylor expansion. Since $\widetilde\nu_j$ give the center zero mass, their lifts to the blowup are unique and remain asymptotically invariant.

The blowup is compact. A subsequential limit is invariant and projects to $\widetilde\nu$. If a central tuple had positive mass, the restriction to its projective tangent fiber, after normalization, would give a probability invariant under the squares of all the handle twists. Each square fixes every central tuple. In the coordinates $\exp(tu)A,\exp(tv)B$ at a central pair, their derivatives are
$$
 (u,v)\longmapsto(u,v+2u),\qquad
 (u,v)\longmapsto(u+2v,v).
$$
They act trivially in the other slots. Recurrence for each projective shear puts the probability on the projectivization of its fixed space, since the forward iterates of any other line converge to a fixed line. The intersection of the fixed spaces over all handles is zero. Hence $\widetilde\nu(Z)=0$.

\emph{Noncentral commuting tuples.} Return to the original lifted measures on $\mathcal A\setminus Z$. They are tight there: for any tolerance take a closed neighborhood of $Z$ of sufficiently small $\widetilde\nu$-mass, use the weak limit upper bound for closed sets and shrink the neighborhood to deal with the finitely many remaining indices. The locus $Y^*=Y\setminus Z$ is closed and smooth in this open manifold. Locally a noncentral entry selects an oriented axis after a choice of sign, and the entries are parametrized by their angles about that axis. Globally the parametrization is
$$
 \bigl(S^2\times((S^1)^{2g}\setminus\{\pm1\}^{2g})\bigr)
 \big/\bigl((u,t)\sim(-u,t^{-1})\bigr).
$$
Blow up $\mathcal A\setminus Z$ along $Y^*$. By properness the lifted probabilities are tight, so a subsequential limit is invariant and projects to $\widetilde\nu|_{\mathcal A\setminus Z}$. If $\nu(R_g)>0$, its restriction to the exceptional projective normal bundle has mass $\widetilde\nu(Y^*)=\nu(R_g)>0$. Normalize this restriction to a probability $\lambda$.

At $y\in Y^*$ only lines in
\begin{equation}\label{eq:normal}
 \ker D\mathcal W_y/T_yY^*
\end{equation}
can occur in the support of $\lambda$. Indeed the limit is supported on the closure of the lift of $\mathcal R\setminus Y$. For points $(y_j,v_j)\to(y,0)$ along the relation, expand $\log\mathcal W$ at $(y_j,0)$ and divide by $\|v_j\|$. The remainder is $O(\|v_j\|)$ after division, locally uniformly. Any limiting normal line therefore satisfies the linearized relation. We only need this inclusion.

Diagonalize $y$ as $\chi\oplus\chi^{-1}$ and put $\alpha=\chi^2\ne1$. A variation of the free generators defines a crossed homomorphism $z(w)=\dot\rho(w)\rho(w)^{-1}$ by the product rule. Vanishing on the relator is exactly the condition for $z$ to descend to the closed surface group, since the relator acts trivially and then $z$ vanishes on its normal closure. The adjoint module splits into a trivial real line and the real plane underlying $\CC_\alpha$. Varying the angles gives all the cocycles in the trivial summand. Varying the axis by conjugation gives precisely the off-diagonal coboundaries. Thus \eqref{eq:normal} identifies with
$$
 H^1(\Sigma_g;\CC_\alpha)_{\RR}.
$$
This identification intertwines derivatives of word substitutions fixing $y$ with pullback of cocycles, again by the product rule.

Each lifted separating twist fixes $Y^*$ pointwise since it acts trivially on abelianization. Disintegrating $\lambda$ over $Y^*$ therefore gives fiber probabilities invariant under all the chosen separating twists simultaneously, for almost every base tuple. Choosing the other eigenline merely conjugates the complex description. Lemma~\ref{lem:sep2} excludes these probabilities. Thus $\nu(R_g)=0$.
\end{proof}

\section{The stable spectral gap}\label{sec:stable}
\begin{proof}[Proof of Theorem~\ref{thm:gap}]
We first prove a spectral gap on the diagonal square. Otherwise we could choose almost-invariant unit vectors $u_j\in L^2_0(X_g^2,\mu_g^{\otimes2})$. The probabilities $\eta_j=|u_j|^2\mu_g^{\otimes2}$ are asymptotically invariant in total variation, since
$$
 \|\,|\kappa(\gamma)u_j|^2-|u_j|^2\,\|_1
 \le 2\|\kappa(\gamma)u_j-u_j\|_2.
$$
By compactness pass to a subsequence converging weakly to a probability $\eta$. Proposition~\ref{cor:escape} implies that $\eta(M_g^2)=0$, by testing against continuous functions compactly supported in $M_g^2$. On the other hand, each marginal of $\eta_j$ satisfies the hypotheses of Proposition~\ref{prop:boundary}, since taking a marginal contracts total variation. Thus each marginal of $\eta$ gives zero mass to $R_g$. This gives $\eta(M_g^2)=1$, a contradiction.

Complex conjugation identifies $\overline{\pi_g}$ with $\pi_g$. Consequently $\pi_g\otimes\overline{\pi_g}$ is a subrepresentation of the mean-zero representation on the square and has a spectral gap. This proves stable spectral gap. We include the argument giving a common constant for all tensor factors, cf.\ \cite[Lemma~3.2]{Popa}.

Let $\pi=\pi_g$ act on $\mathcal H$ and $\sigma$ on $\mathcal K$. Identify a unit vector $\xi\in\mathcal H\otimes\mathcal K$ with a Hilbert--Schmidt operator $T:\overline{\mathcal K}\to\mathcal H$. The translate by $s$ corresponds to $T_s=\pi(s)T\overline{\sigma(s)}^*$. Put $B=(TT^*)^{1/2}$ and $B_s=\pi(s)B\pi(s)^*$. Then $\|B\|_{\rm HS}=1$ and
$$
 \|B_s-B\|_{\rm HS}^2
 \le\|T_sT_s^*-TT^*\|_1
 \le2\|T_s-T\|_{\rm HS},
$$
where $\|\cdot\|_1$ denotes trace norm. For the first inequality, if $A,B$ are positive Hilbert--Schmidt operators and $D=A-B$, then
\begin{align*}
 \|A^2-B^2\|_1
 &\ge\tr\bigl(\operatorname{sgn}(D)(AD+DB)\bigr)\\
 &=\tr\bigl(|D|(A+B)\bigr)\ge\tr(D^2).
\end{align*}
The last inequality follows in an eigenbasis of $D$ from $A+B\ge\pm D$. The second trace norm bound follows by expanding the difference of the products.

If $\delta_0$ is a gap constant for $\pi\otimes\overline\pi$ on $S$, its realization by conjugation on Hilbert--Schmidt operators gives
$$
 \delta_0\le\sum_{s\in S}\|B_s-B\|_{\rm HS}^2
 \le2|S|^{1/2}\left(\sum_{s\in S}\|T_s-T\|_{\rm HS}^2\right)^{1/2}.
$$
Thus $\delta=\delta_0^2/(4|S|)$ works for every $\sigma$.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:countable}]
Write $H=L^2_0(X_g,\mu_g)$ and $\pi=\pi_g$. Decompose each coordinate space as $\CC\mathbf1\oplus H$. By density of functions depending on finitely many coordinates, the mean-zero representation on the countable product is
$$
 \bigoplus_{\substack{\varnothing\ne F\subset\mathbb N\\ |F|<\infty}}
     \pi^{\otimes |F|}
 \cong
 \pi\otimes\left(
 \bigoplus_{\substack{\varnothing\ne F\subset\mathbb N\\ |F|<\infty}}
     \pi^{\otimes (|F|-1)}\right),
$$
where $\pi^{\otimes0}$ is the trivial one-dimensional representation. Theorem~\ref{thm:gap} applies to this tensor product. The finite powers are subrepresentations, so the same constant works for all of them. Strong ergodicity follows by applying the gap inequality to centered indicators.
\end{proof}

\subsection*{Two consequences}
Fix a finite symmetric generating set $S$ of $\Gamma_g$ and let $\lambda$ give mass $1/2$ to the identity and distribute the remaining mass uniformly on $S$. For $\rho=\pi_g\otimes\sigma$ the operator $\rho(\lambda)$ is a positive contraction and
$$
 \langle(\Id-\rho(\lambda))\xi,\xi\rangle
 =\frac{1}{4|S|}\sum_{s\in S}\|\rho(s)\xi-\xi\|^2.
$$
Hence $\|\rho(\lambda)^k\|\le q^k$ with $q=1-\delta/(4|S|)<1$. This gives exponential convergence in $L^2$ to the mean for the random walk averages on all the powers in Corollary~\ref{cor:countable}. Taking $\sigma=\overline{\pi_g}$ and testing between $f\otimes\bar f$ and $h\otimes\bar h$ gives, for $f,h\in L^2_0(X_g,\mu_g)$,
$$
 \sum_{\gamma\in\Gamma_g}\lambda^{*k}(\gamma)
 |\langle\pi_g(\gamma)f,h\rangle|^2
 \le q^k\|f\|^2\|h\|^2.
$$

There is also a cohomological consequence. Write $Z^1(\Gamma_g,\rho)$ for the space of $1$-cocycles with the topology of pointwise convergence. For a coboundary $b_\xi(\gamma)=\rho(\gamma)\xi-\xi$, Theorem~\ref{thm:gap} gives
$$
 \|\xi\|^2\le\delta^{-1}\sum_{s\in S}\|b_\xi(s)\|^2.
$$
Thus a convergent sequence of coboundaries has Cauchy transfer vectors, so $B^1(\Gamma_g,\rho)$ is closed. In particular,
$$
 H^1(\Gamma_g,\pi_g\otimes\sigma)=
 \overline H^1(\Gamma_g,\pi_g\otimes\sigma).
$$
For the cohomology of mapping class groups with coefficients in functions on moduli spaces, see \cite{AV}. The equality with reduced cohomology does not by itself imply vanishing.

\section{A normal subgroup without a spectral gap}\label{sec:example}
\begin{proof}[Proof of Theorem~\ref{thm:nogap}]
Let $\mathcal O$ be the orbit of the quaternionic character $p_0$ of Lemma~\ref{geom:submersion}. It is finite since all generator images belong to a fixed finite group. Let $\Gamma_0$ be its pointwise stabilizer and set
$$
 K_y=\ker(D_y:\Gamma_0\longrightarrow\Sp(T_yM_g)),
 \qquad H=\bigcap_{y\in\mathcal O}K_y.
$$
The chain rule gives $\gamma K_y\gamma^{-1}=K_{\gamma y}$ for $\gamma\in\Gamma_g$. Thus $H$ is normal in $\Gamma_g$.

We check that $H$ is noncentral. Both handle maps $f=F^4$ and $q=G^4$ of Section~\ref{sec:geometry} fix $p_0$. Their derivatives commute there. Indeed, Cayley--Hamilton gives
$$
 A^4=(x^3-2x)A+(1-x^2)\Id,
$$
so the derivative of $A^4$ at $A=i$ is $-2\,dx\,i$, and similarly for $B=j$. For $f$ the additional variation in $B$ is $-2Bi\,dx$, which has trace zero since $\tr(ji)=0$. For $q$ the additional variation in $A$ is $-2Aj\,dy$, also traceless. Thus the two differences of the derivatives from the identity have zero products in either order, already before passage to the quotient. The commutator $u=[f,q]$ fixes $p_0$ with identity derivative.

On the homology of the first handle the matrix of $u$ is the commutator of opposite elementary shears of magnitude four. Its trace is $2+4^4=258$. Some positive power belongs to $\Gamma_0$ and hence to $K_{p_0}$, still with noncentral homology image. Conjugating gives such an element in each $K_y$.

The homology image of $\Gamma_0$ is Zariski dense in $\Sp_{2g}(\RR)$. Indeed, it contains powers of the transvections in the standard homology basis and their pairwise sums, since these primitive classes have simple representatives and $\Gamma_0$ has finite index. Their Zariski closures contain the corresponding one-parameter groups, and the squares of these vectors span the symmetric square. Each $K_y$ is normal in $\Gamma_0$, so the Zariski closure of its homology image is normal in $\Sp_{2g}(\RR)$. Being noncentral, it is the whole group by simplicity of the Lie algebra and connectedness: a discrete normal subgroup of a connected group is central.

Finite intersections of these kernels still have Zariski dense image. Indeed the intersection of two normal subgroups of $\Gamma_0$ contains all their mutual commutators. If both images are Zariski dense, the closure of the image of the intersection contains all commutators in $\Sp_{2g}(\RR)$ by regularity of the commutator map. This group is perfect. Induction now proves that $H$ has Zariski dense homology image and in particular is noncentral.

In smooth coordinates at $p_0$ let $B_r$ be the ball of radius $r$. For each fixed $h\in H$, Taylor expansion for $h$ and $h^{-1}$ gives
$$
 B_{r-C_hr^2}\subset hB_r\subset B_{r+C_hr^2}
$$
for all sufficiently small $r$. Since the measure has a positive smooth density,
$$
 \frac{\mu_g(hB_r\symdiff B_r)}{\mu_g(B_r)}\longrightarrow0.
$$
The normalized centered indicators therefore give almost-invariant unit vectors. This proves failure of a spectral gap. Notice also that every projective direction above $p_0$ is fixed by $H$, so the absolute continuity hypothesis in Proposition~\ref{prop:ac} cannot be omitted.

Finally write $(X,\mu)=(X_g,\mu_g)$, let $\pi$ denote the mean-zero representation of $H$, and exhaust $H$ by increasing finite sets $S_j$. Choose real-valued mean-zero unit vectors $f_j$ such that
$$
 \max_{s\in S_j}\|\pi(s)f_j-f_j\|_2\le j^{-2}.
$$
Let $\nu=\mu^{\otimes\mathbb N}$ and write $\kappa_\infty$ for the Koopman representation on the countable product. For each fixed $j$, the central limit theorem allows us to choose $N_j\ge j$ so that
$$
 F_j(x)=\frac{1}{\sqrt{N_j}}\sum_{k=1}^{N_j}f_j(x_k)
$$
satisfies $\nu(F_j>0)\to1/2$ and $\nu(|F_j|\le j^{-1})\to0$. Indeed, for each $j$ we approximate the standard Gaussian probabilities of these two intervals to within $1/j$. Independence and centering give
$$
 \|\kappa_\infty(s)F_j-F_j\|_2^2=\|\pi(s)f_j-f_j\|_2^2.
$$
For $A_j=\{F_j>0\}$ and $s\in S_j$ it follows that
$$
 \nu(sA_j\symdiff A_j)
 \le \nu(|F_j|\le j^{-1})+j^2\|\kappa_\infty(s)F_j-F_j\|_2^2
 \longrightarrow0.
$$
Thus $(A_j)$ is asymptotically invariant under $H$, while $\nu(A_j)\to1/2$. This proves the last assertion.
\end{proof}

\appendix
\section{Twists on the one-holed torus}\label{app:torus}
Consider the relative compact $\SU_2$ sphere
$$
X_t=\{(x,y,z)\in[-2,2]^3:x^2+y^2+z^2-xyz-2=t\},\qquad -2<t<2.
$$
The trace coordinates and Poisson tensor are explicit \cite[Section~1.5.2]{GoldmanSurvey}; the rescaled limiting sphere at $t=-2$ is discussed in \cite[Section~4.2]{FGLM}. Up to a harmless common constant, the Poisson tensor is $(2z-xy)\partial_x\wedge\partial_y$ plus cyclic terms. Thus each sheet above the $(x,y)$ plane has area density proportional to $|dx\,dy|/|2z-xy|$.

Put $k=\sqrt{t+2}/2\in(0,1)$ and $x=2ku$, $y=2kv$. The discriminant for solving for $z$ is
$$
D=16k^2(1-u^2-v^2+k^2u^2v^2).
$$
The joint probability law and its marginal are consequently
$$
d\nu_k(u,v)=\frac{\mathbf1_{\Omega_k}(u,v)\,du\,dv}{\pi Z_k\sqrt{1-u^2-v^2+k^2u^2v^2}},
\qquad d\mu_k(u)=\frac{du}{Z_k\sqrt{1-k^2u^2}},
$$
where $\Omega_k$ is the positive-discriminant region inside $(-1,1)^2$ and $Z_k=2\arcsin(k)/k$. Set
$$
R_k(u)=\sqrt{\frac{1-u^2}{1-k^2u^2}},\qquad
K_k(u,dv)=\frac{\mathbf1_{|v|<R_k(u)}\,dv}{\pi\sqrt{R_k(u)^2-v^2}}.
$$
The conditional kernel is specified for $|u|<1$, hence $\mu_k$-almost everywhere, with zero density outside $|v|<R_k(u)$. This conditional-expectation kernel is self-adjoint on $L^2(\mu_k)$.

\begin{proposition}\label{prop:kernel}
For every $0<k<1$ and $|u|<1$,
$$
K_k^2(u,dw)\ge\frac{Z_k}{\pi}\,\mu_k(dw),\qquad
\|K_k\|_{L^2_0(\mu_k)}\le\sqrt{1-\frac{2\arcsin k}{\pi k}}\le\sqrt{1-\frac2\pi}.
$$
If $P_x,P_y$ denote averaging around the two trace-circle fibrations on $X_t$, and $\Pi$ projects onto constants, then
$$
\|P_xP_y-\Pi\|\le\sqrt{1-2/\pi}<0.603.
$$
\end{proposition}
\begin{proof}
Let $a=R_k(u)$ and $b=R_k(w)$. Direct composition gives, for almost every $w$,
$$
\frac{dK_k^2(u,\cdot)}{dw}(w)=\frac{2}{\pi^2\sqrt{1-k^2w^2}}
\int_0^{\min(a,b)}\frac{\sqrt{1-k^2v^2}}{\sqrt{(a^2-v^2)(b^2-v^2)}}\,dv.
$$
The density may be infinite when $a=b$, which does not affect the measure inequality. Write $m=\min(a,b)$, $M=\max(a,b)$ and substitute $v=m\sin\theta$. The integral becomes
$$
\int_0^{\pi/2}\frac{\sqrt{1-k^2m^2\sin^2\theta}}{\sqrt{M^2-m^2\sin^2\theta}}\,d\theta\ge\frac\pi2,
$$
because the numerator squared minus the denominator squared equals $1-M^2+(1-k^2)m^2\sin^2\theta\ge0$. This proves the minorization. Thus $K_k^2=c_k\Pi+(1-c_k)Q_k$, with $c_k=Z_k/\pi$ and $Q_k$ a stationary Markov contraction. Restriction to centered functions and self-adjointness prove the norm estimate. The two conditional-expectation subspaces have overlap operator $K_k$, giving the final assertion.
\end{proof}

In particular $(P_x+P_y)/2$ has a gap at least $(1-\sqrt{1-2/\pi})/2>0.198$. This estimates continuous circle averaging. For the two discrete twists, the corresponding spectral gap cannot be bounded away from zero as $k\downarrow0$.

\begin{proposition}\label{prop:quartic}
With $x=2ku$, $y=2kv$, $z=2kw$, let $q=u^4+v^4+w^4$ and center and normalize $q$ in Goldman probability measure on the rescaled leaf:
$$
h_k=\frac{q-\E_kq}{\sqrt{\Var_k(q)}}.
$$
For the two twists
$$
T_a(u,v,w)=(u,w,2kuw-v),\qquad
T_b^{-1}(u,v,w)=(2kuv-w,v,u),
$$
one has, as $k\downarrow0$,
$$
\|T_ah_k-h_k\|_2^2+\|T_b^{-1}h_k-h_k\|_2^2
=\frac{200}{33}k^2+o(k^2)=\frac{50}{33}(t+2)+o(t+2).
$$
Here $Th=h\circ T$; using inverse Koopman conventions gives the same displacement norms. Including both inverse generators doubles the displayed energy.
\end{proposition}
\begin{proof}
The rescaled compact component is $u^2+v^2+w^2-2kuvw=1$. Near $k=0$ it is a smooth radial perturbation of $S^2$, and its normalized Goldman area converges to uniform spherical area. This also follows by dividing the rescaled Poisson tensor by its common scalar: its coefficients converge smoothly to those of the standard spherical Poisson structure. At $k=0$ the two maps are signed coordinate permutations, and $q$ is invariant and nonconstant.

The spherical moments are
$$
\Var_{S^2}(q)=\frac{16}{525},\qquad
\E_{S^2}(u^2v^6w^2)=\frac1{693}.
$$
They follow from $\E(u^{2a}v^{2b}w^{2c})=(\tfrac12)_a(\tfrac12)_b(\tfrac12)_c/(\tfrac32)_{a+b+c}$. Direct expansion gives, uniformly on the compact component,
$$
q(T_a(u,v,w))-q(u,v,w)=-8kuwv^3+O(k^2).
$$
Consequently the energy of the first twist is $64k^2(1/693)/(16/525)+o(k^2)=(100/33)k^2+o(k^2)$. Permuting variables gives the same answer for the second twist.
\end{proof}

The parameter $t$ varies in this calculation, so the estimate is compatible with a positive spectral gap on each fixed relative character variety. It does not give almost-invariant vectors for a closed surface: a twist crossing the boundary of the embedded one-holed torus can change the boundary trace and the function $h_k$.

\section{Twist pairings and spectral projections}\label{app:pairings}
Wolpert's twist--length pairing \cite{Wolpert} and its Goldman counterpart make the interaction of two curve systems explicit. In a normalized $\SU_2$ convention, write $\rho(\alpha)=\cos I_\alpha\,\Id+\sin I_\alpha\,U_\alpha$, where $U_\alpha^2=-\Id$ and $B_0(U,V)=-\tfrac12\tr(UV)$. The angle bracket is, up to the common symplectic normalization and sign,
$$
\{I_\alpha,I_\beta\}=\sum_{p\in\alpha\cap\beta}\epsilon_p B_0(U_{\alpha,p},U_{\beta,p}).
$$
For two pants systems with action coordinates $I=(I_i)$ and $J=(J_j)$, the matrix $C_{ij}=\{I_i,J_j\}$ controls transversality. Where $\det C\ne0$, the joint Liouville density in $(I,J)$ coordinates is proportional to $|\det C|^{-1}$, summed over local branches. This gives an explicit classical overlap kernel, but does not control discrete high-frequency resonances by itself.

Ablondi gives a de Rham proof of Wolpert's formulas and constructs tangent-space involutions associated with pants decompositions \cite{Ablondi}. These results concern Teichm\"uller space, the space of marked hyperbolic metrics on the surface. They do not give an estimate for the discrete twist action on the compact $\SU_2$-character variety.

To formulate the corresponding operator estimate, let $U_1,\ldots,U_q$ be the generator unitaries on $L^2_0(X_g^2)$ and define resonance projections
$$
E_{i,\varepsilon}=\mathbf1_{[0,\varepsilon^2]}\bigl((U_i-1)^*(U_i-1)\bigr).
$$
If $\|E_{1,\varepsilon}\cdots E_{q,\varepsilon}\|\le1-\delta$ for some $\varepsilon,\delta>0$, then
$$
\sum_i\|(U_i-1)f\|^2\ge\frac{\varepsilon^2\delta^2}{q}\|f\|^2.
$$
Indeed, for a unit $f$, telescoping the product and applying Cauchy--Schwarz gives $\delta\le\sum_i\|(1-E_{i,\varepsilon})f\|\le\sqrt{q\sum_i\|(1-E_{i,\varepsilon})f\|^2}$, and the spectral theorem bounds each displacement energy below by $\varepsilon^2\|(1-E_{i,\varepsilon})f\|^2$. Conversely, almost-invariant vectors force the product norm to be one for every $\varepsilon>0$.

On a twist circle parametrized modulo $2\pi$, with rotation angle $\vartheta(x)$, a Fourier mode of index $n$ has displacement multiplier $4\sin^2(n\vartheta(x)/2)$. The projections above retain high-frequency near-resonances, whereas full circle averaging only retains the zero mode. Proposition~\ref{prop:quartic} demonstrates concretely why this difference matters.

Propositions~\ref{cor:escape} and~\ref{prop:boundary} give a qualitative gap without estimating these projections. In particular, Section~\ref{sec:boundary} uses the action in directions transverse to the abelian stratum as well as the action at central representations.

\section{The normal cone in genus three}\label{app:normal}
The local symplectic slice, with the notation of Section~\ref{prelim:examples}, is the quadratic reduction $\{\eta\in H^1(\Sigma_g;\operatorname{ad}\rho):[\eta,\eta]=0\}/Z_\rho$; see Huebschmann \cite[Theorem~3]{Huebschmann}. At a noncentral abelian representation $\rho=\operatorname{diag}(\chi,\chi^{-1})$, let $\psi=\chi^2\ne1$. The adjoint decomposition gives
$$
H^1(\Sigma_g;\operatorname{ad}\rho)=H^1(\Sigma_g;\mathbb R)\oplus H^1(\Sigma_g;\mathbb C_\psi)_{\mathbb R}.
$$
The first summand is tangent to the abelian stratum. Euler characteristic and twisted Poincar\'e duality give complex dimension $2g-2$ for the second summand. Its Hermitian intersection form has signature $(g-1,g-1)$. Indeed, after choosing a complex structure on the surface, Riemann--Roch gives $g-1$ holomorphic differentials with values in each of the nontrivial degree-zero unitary line bundles corresponding to $\psi$ and $\psi^{-1}$. The two Hodge summands consequently have dimension $g-1$ and opposite signs. The transverse moment equation is the null-cone equation of this form, followed by the scalar circle quotient.

For $g=3$ this gives a real six-dimensional normal cone. Conjugating the coordinates of the negative summand and dividing the stabilizer circle by its ineffective center, we obtain the model
$$
\mathcal C=\{(u,v)\in\mathbb C^2\oplus\mathbb C^2:\|u\|^2=\|v\|^2\}/\U_1,
$$
where $e^{it}(u,v)=(e^{it}u,e^{-it}v)$. The invariant matrix $Z=uv^{\mathsf T}$ identifies its complex-algebraic model with $\{Z\in\operatorname{Mat}_{2\times2}(\mathbb C):\det Z=0\}$, the ordinary quadratic cone. The link is $(S^3\times S^3)/S^1$. The local product also has the six real directions along the abelian stratum. The auxiliary complex structure is not preserved by the entire mapping class group.

The transverse cohomology spaces are therefore $H^1(\Sigma_3;\mathbb C_{\chi^2})$, of complex dimension four, as $\chi$ varies. The Torelli subgroup fixes the base character, so its transverse action can be studied fiberwise; for finite-order characters these spaces occur in the cohomology of finite abelian covers. These spaces are thus related to Prym representations at finite-order characters. In Section~\ref{sec:boundary} we work with projective normal directions before taking the conjugation quotient. It suffices to exclude invariant probabilities on the larger projective space of the linearized relation modulo the tangent space to the commuting tuples.

The $2^6=64$ central representations require a different model: their stabilizer is $\SU_2$, and the quadratic cone is
$$
\left\{(a_1,b_1,a_2,b_2,a_3,b_3)\in\mathfrak{su}_2^6:
\sum_{i=1}^3[a_i,b_i]=0\right\}/\SU_2.
$$
The first blowup in the proof of Proposition~\ref{prop:boundary} avoids the nonlinear quotient at these points.

\bibliographystyle{siam}
\bibliography{Goldman_ergodicity}
\end{document}